\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=28mm]{geometry}
\usepackage[round,authoryear]{natbib}
\usepackage{booktabs,longtable,array,enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/zeta-and-l-functions-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\title{Connes's cutoff trace formula over the rationals\thanks{AI-produced. The original results were found, proved and written by a run of GPT-6 Astra (OpenAI, ChatGPT Pro
mode) and by Claude Opus~5.5 (Anthropic) at effort max. This revision is by GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Fable~5.2 (Anthropic) at effort max rewrote the abstract, the opening and the closing note, which says who did what. No human has checked this text.}}
\author{}
\date{5 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For every primitive Dirichlet character we prove, over $\Q$, the cutoff computation behind Connes's trace formula, which Connes carried out in positive characteristic: on Schwartz frequency tests the defect of his growing prolate projection converges to the sum of the harmonic measures of all nontrivial zeros, counted with multiplicity and with no hypothesis on their location. By Alp\"oge's theorem its trace equals Weil's distribution on the Bruhat algebra of the rational idele class group. Locally the defect converges in trace norm to zero packets: a critical zero of multiplicity $m$ absorbs a line of area asymptotic to $m\pi/\log\Lambda$, the rescaled line and all its derivatives have uniform limits, and conductor and height estimates quantify absorption for moving critical zeros. The harmonic limit also holds for periodic coefficients without an Euler product, including the Davenport--Heilbronn function. GPT-6 Astra (OpenAI), ChatGPT Pro mode, and Claude Opus~5.5 (Anthropic) at effort max and at effort high produced and checked the work; Claude Fable~5.2 (Anthropic) at effort max checked an earlier form and rewrote this abstract and the opening. No human has checked it.
\end{abstract}
\section{Connes's cutoff and the main statements}
\label{sec:introduction}
For every primitive Dirichlet character $\chi$, the trivial one
included, we prove the following. As $\Lambda\to\infty$ the defect
measure \eqref{eq:intro-defect-measure} of Connes's growing prolate
projection converges, on Schwartz tests in the frequency variable, to
the sum over all nontrivial zeros of $L(s,\chi)$ of the harmonic
measures \eqref{eq:intro-harmonic-measure}, each zero counted with its
multiplicity. No hypothesis on the location of the zeros enters: a zero
on the critical line gives a point mass, and a zero off the line gives
the Poisson kernel of its distance to the line.

This is the computation at the heart of Connes's trace formula.
Connes proved the trace formula in positive characteristic in
\citet[Section VIII, Theorem 5, p.~42]{connes1999}; the computation
is Lemma 3, pp.~44--45: without a hypothesis on zero
location, the defect of the simultaneous time and frequency cutoff
converges to the sum of the harmonic measures of all zeros, with
multiplicity. After equation (33), pp.~46--47, Connes specifies the even prolate
selection over $\Q$ and asserts the corresponding zeta analogue.
The purpose here is to prove that growing-projection computation
for every primitive Dirichlet character.

The local form of the theorem, in a fixed frequency window, is
Theorem~\ref{thm:operator-form}; moving critical zeros are in
Proposition~\ref{prop:movingzero}; periodic coefficients without an
Euler product, with the Davenport--Heilbronn function
(Corollary~\ref{cor:davenport-heilbronn}), are in
Section~\ref{sec:periodic}; the numerical comparison is in
Section~\ref{sec:numerics}.

Several characteristic-zero trace formulas are already theorems.
Meyer's nuclear representation gives the explicit formula with
ordinary evaluation at all zeros
\citep[Theorems~5.8 and 5.11, pp.~43, 47]{meyer2005}.
Connes and Consani give an exact fixed-scale Sonin trace identity
and an archimedean positivity estimate for restricted supports
\citep[Theorems~4.7 and 6.11, pp.~27, 48]{cc2020}.
Connes, Consani, and Marcolli give the cohomological trace and the
Weil positivity criterion
\citep[Theorem~6.1, Proposition~6.2, Corollary~6.3,
pp.~28--29]{ccm2007}.
These statements use different spaces or cutoffs. The theorem below
concerns Connes's growing finite prolate selection, its full theta
Gram matrix, every primitive conductor, and the complete Bruhat
test algebra. It gives the harmonic-measure limit before applying
any theorem locating the zeros on the line.

The Gram matrix $G_\Lambda$ is also controlled arithmetically, by two
bounds proved in full below. Proposition~\ref{prop:gram-control} gives
$\|G_\Lambda^{-1}\|\ll_{\chi,B}c(\log c)^{-2B}$ for every fixed $B>0$,
using M\"obius inversion and the classical zero-free region. The Riemann
hypothesis for $\zeta$ and for Dirichlet $L$-functions, now a theorem of
Alp\"oge \citep{alpoge2026}, applied to the standard fixed-character analytic bounds,
strengthens this to
$\|G_\Lambda\|+\|G_\Lambda^{-1}\|\ll_{\chi,\varepsilon}c^\varepsilon$,
with the same subpolynomial bound for the condition number
(Corollary~\ref{cor:gram-subpolynomial}). The main harmonic-measure and
periodic-coefficient cutoff proofs use the leakage estimate
of Theorem~\ref{thm:leakage} and the theta control of
Proposition~\ref{prop:theta-control}.

\subsection{The cutoff, the tests, and the zero measure}
Fix a primitive Dirichlet character $\chi$ of conductor $q$.
The raw space is the parity-$\chi(-1)$ subspace of $L^2(\R,du)$,
with its squared norm divided by two, equivalently the positive-half-line
norm. Use the raw Fourier transform with phase $e^{-2\pi iu\xi}$.
For $\Lambda>1$ let $P_\Lambda$ restrict raw time to
$[-\Lambda,\Lambda]$, and let $B_{\Lambda/q}$ restrict raw
Fourier frequency to $[-\Lambda/q,\Lambda/q]$.
The eigenfunctions of
$P_\Lambda B_{\Lambda/q}P_\Lambda$ are indexed in the full
prolate ordering, beginning at zero. Let $\Pi_{\chi,\Lambda}$
select the required parity among the indices
$n\leq\lfloor4\Lambda^2/q\rfloor$.

Put $L=\log\Lambda$, $I\psi=\int_0^\infty\psi(u)du$,
$\operatorname{ev}_0\psi=\psi(0)$, and
\[
 E_\chi\psi(t)=e^{t/2}\sum_{n\geq1}\chi(n)\psi(ne^t)
                  -\mathbf1_{\chi=1}I\psi\,e^{-t/2}.
\]
For $\chi\ne1$, let $Q_{\chi,\Lambda}$ be the orthogonal
projection in $L^2(\R,dt)$ onto
$E_\chi\operatorname{Ran}\Pi_{\chi,\Lambda}$.
For $\chi=1$ use the constrained raw space
\[
 \mathcal R_\Lambda^0=\operatorname{Ran}\Pi_{1,\Lambda}
                  \cap\ker I\cap\ker\operatorname{ev}_0
\]
to define $Q_{1,\Lambda}$. The full principal space is
$L^2(\R)\oplus\C^2$, with map
$J\psi=(E_1\psi,\psi(0),I\psi)$; its finite projection
$\mathcal Q_{1,\Lambda}$ is onto
$J\operatorname{Ran}\Pi_{1,\Lambda}$.
In nonprincipal sectors put $\mathcal Q_{\chi,\Lambda}=Q_{\chi,\Lambda}$.
All image projections use their full Hilbert-space Gram matrices.

For $a>0$ put $(V(a)f)(t)=f(t-\log a)$ and
$R(a)=V(a)\oplus a^{-1/2}\oplus a^{1/2}$ in the full principal
space. For $h\in C_c^\infty(\R)$, the space of smooth compactly
supported functions, define
\[
 V(h)=\int_\R h(r)V(e^r)dr,\qquad
 R(h)=\int_\R h(r)R(e^r)dr,\qquad
 H(z)=\int_\R h(t)e^{zt}dt.
\]
Thus $V(h)$ is logarithmic convolution and the last two components of
$R(h)$ are $H(-1/2)$ and $H(1/2)$. Our logarithmic Fourier convention
is $\widehat f(\tau)=\int f(t)e^{i\tau t}dt$, with Plancherel
measure $d\tau/(2\pi)$. Write $g^*(t)=\overline{g(-t)}$, so a
convolution square is $g*g^*$. For vectors $\|\cdot\|_2$ is the
$L^2$ norm; for operators it is the Hilbert--Schmidt norm, while
$\|\cdot\|_1$ is the trace norm. If an operator has target Hilbert
space $X$, we also write $\|T\|_{2,X}$ for its Hilbert--Schmidt
norm with that target norm. A nontrivial zero is written
$\rho=\tfrac12+\alpha_\rho+i\gamma_\rho$, with multiplicity
$m_\rho$. Define
\begin{equation}\label{eq:intro-harmonic-measure}
 d\mu_{\alpha,\gamma}(\tau)=
 \begin{cases}
 \displaystyle\frac{|\alpha|}{\pi((\tau-\gamma)^2+\alpha^2)}d\tau,
                                      &\alpha\ne0,\\
 \delta_\gamma(d\tau),&\alpha=0,
 \end{cases}
 \qquad
 \mathfrak B_\chi(h)=\sum_\rho m_\rho
                 \int_\R H(i\tau)d\mu_{\alpha_\rho,\gamma_\rho}(\tau).
\end{equation}
The sum includes every zero in $0<\Re\rho<1$ and converges
absolutely. Its point-evaluation counterpart is
$\mathfrak W_\chi(h)=\sum_\rho m_\rho H(\rho-1/2)$.

For an orthonormal basis $z_1,\ldots,z_d$ of the image defining
$Q_{\chi,\Lambda}$, let $S_L=1_{[-L,L]}$ and define its defect measure by
\begin{equation}\label{eq:intro-defect-measure}
 d\mu_{\chi,\Lambda}(\tau)=
 \left(2L-\sum_{j=1}^d|\widehat{S_Lz_j}(\tau)|^2\right)
                                                    \frac{d\tau}{2\pi}.
\end{equation}
This is independent of the basis. Bessel's inequality makes its density
nonnegative and at most $L/\pi$. When the character is fixed we write
$\mu_\Lambda$ for this measure. A Schwartz test is a smooth function
whose derivatives decrease faster than every inverse polynomial.

\begin{theorem}[The Dirichlet prolate limit, after Connes's Lemma 3]
\label{thm:main-dirichlet}
For every fixed primitive Dirichlet character and every
$h\in C_c^\infty(\R)$,
\begin{equation}\label{eq:main-sector-limit}
 \lim_{\Lambda\to\infty}
 \bigl(2\log\Lambda\,h(0)-\Tr(Q_{\chi,\Lambda}V(h))\bigr)
                  =\mathfrak B_\chi(h).
\end{equation}
There is no hypothesis of RH, simplicity, or separation of zeros.
For the full principal projection,
\begin{equation}\label{eq:main-principal-limit}
 \lim_{\Lambda\to\infty}
 \left(2\log\Lambda\,h(0)
       -\Tr(\mathcal Q_{1,\Lambda}R(h))
       +\int_\R h(t)(e^{-t/2}+e^{t/2})dt\right)
                         =\mathfrak B_1(h),
\end{equation}
with the integrated action defined above.
More strongly, the positive Fourier-diagonal measures of
$S_L-S_LQ_{\chi,\Lambda}S_L$, $S_L=1_{[-L,L]}$, converge to
$\sum_\rho m_\rho\mu_{\alpha_\rho,\gamma_\rho}$ against every
Schwartz frequency test. They have a common polynomial local-mass
bound, with constants allowed to depend on the fixed character.
\end{theorem}

The off-line weight is a probability measure, not evaluation at a
nonreal spectral parameter. The distinction is visible even for
one zero. If $\rho=1/2+\alpha+i\gamma$ with $\alpha\ne0$, the
cutoff reads the boundary average of $H$ with width $|\alpha|$.
When $\alpha=0$ that average becomes $H(i\gamma)$.
Multiplicity multiplies the measure; it does not require simple
zeros or a faithful unitary realization of a nontrivial jet block.

Identify the rational idele class group as
$C_\Q\simeq\widehat\Z^{\times}\times\R_+^{\times}$ and normalize
the first factor to have Haar measure one. Its Bruhat test algebra
consists of finite sums
\[
 h(u,e^t)=\sum_{\chi\in F}h_\chi(t)\overline{\chi(u)},
                  \qquad h_\chi\in C_c^\infty(\R).
\]
The character labels are chosen so that the $\chi$-sector action
is $\chi(u)V(e^t)$. Set
$\mathcal Q_\Lambda=\bigoplus_\chi\mathcal Q_{\chi,\Lambda}$.
Although this direct sum need not have finite rank, its product
with a Bruhat test has only finitely many finite-rank character
blocks. Define
\[
 T_\Lambda(h)=2\log\Lambda\,h(1,1)
       -\Tr(\mathcal Q_\Lambda R(h))
       +\int_\R h_1(t)(e^{-t/2}+e^{t/2})dt.
\]

\begin{corollary}[The rational trace formula]
\label{cor:main-adelic}
For every Bruhat test,
\[
 \lim_{\Lambda\to\infty}T_\Lambda(h)
       =\sum_{\chi\in F}\mathfrak B_\chi(h_\chi)
       =\sum_{\chi\in F}\mathfrak W_\chi(h_\chi).
\]
Thus these projections satisfy Connes's global trace formula over $\Q$.
\end{corollary}
The first equality is the finite-character sum of
Theorem~\ref{thm:main-dirichlet}. The second uses precisely the theorem
that every nontrivial zero of zeta and of every primitive Dirichlet
$L$-function has real part $1/2$ \citep{alpoge2026,grhlean}; the cited
verification records describe its formal checks
\citep{alpogeverification,mitverification}.
Connes's historical equivalence with RH and Dirichlet GRH is recalled
in the proof as an auxiliary statement.
The same critical-line theorem enters the critical-line specialization
of Theorem~\ref{thm:operator-form}, Corollary~\ref{cor:eigenvalues},
the classification in Corollary~\ref{cor:davenport-heilbronn}, and the
Gram estimate of Corollary~\ref{cor:gram-subpolynomial}.
The harmonic-measure proof of Theorem~\ref{thm:main-dirichlet} uses
no critical-line theorem.

\begin{theorem}[Band comparison and the sign correction]
\label{thm:intro-band}
For $h\in C_c^\infty(\R)$ and a zero divisor satisfying
$Z_2=\sum_\rho m_\rho/(1+\gamma_\rho^2)<\infty$ and
$|\alpha_\rho|\leq\delta$, define
\[
 \mathcal N_\delta(h)=|h(0)|+
 \int_\R e^{\delta|t|}
 (|t||h''(t)|+2|h'(t)|+(1+\delta^2)|t||h(t)|)dt.
\]
Then
\[
 |\mathfrak B(h)-\mathfrak W(h)|
 \leq2\mathcal N_\delta(h)
       \sum_\rho\frac{m_\rho|\alpha_\rho|}{1+\gamma_\rho^2}
 \leq2\delta\mathcal N_\delta(h)Z_2.
\]
The distribution $\mathfrak B$ is positive on convolution squares.
Its difference from $\mathfrak W$ has no universal per-pair sign:
the formal contribution of one reflected off-line pair takes both
signs on such squares.
\end{theorem}
Theorem~\ref{thm:band-bound} and Proposition~\ref{prop:sign} prove
these assertions. The correction to the sign statement is substantive:
the converse to the trace formula uses positivity of the harmonic
distribution together with Weil's criterion, not a sign for its
difference from Weil's distribution.

\begin{theorem}[Periodic sequences]\label{thm:intro-periodic}
Let $\omega$ be a function on $\Z$, periodic modulo $q$ and even or odd,
$\widehat\omega(m)=q^{-1/2}\sum_{n\bmod q}\omega(n)e^{2\pi imn/q}$,
$\omega(0)=\widehat\omega(0)=0$ and $\omega(1)\widehat\omega(1)\ne0$. The
assertions of Theorem~\ref{thm:main-dirichlet} on one sector hold for the theta map
$e^{t/2}\sum_{n\geq1}\omega(n)\psi(ne^t)$ with the same raw projections; the sum
runs over all nontrivial zeros of $\sum_{n\geq1}\omega(n)n^{-s}$, wherever they
lie.
\end{theorem}
This is Theorem~\ref{thm:periodic}. There need be no Euler product and no Riemann
hypothesis. The limit is $\sum_\rho m_\rho H(\rho-\frac12)$ for every $h$ if and only
if all these zeros are on the line, and then the series is one Dirichlet $L$-function times a
Dirichlet polynomial, by a theorem of \citet{saiasweingartner2009}; for the function of
\citet{davenportheilbronn1936} the limit exists and is different (Corollary~\ref{cor:davenport-heilbronn}).

The zeros on the critical line are visible in the projections one by one.
\begin{theorem}[Absorption]\label{thm:intro-absorption}
For $\tau\in\R$ put $e_{\tau,L}(t)=(2L)^{-1/2}1_{[-L,L]}(t)e^{-i\tau t}$, $L=\log\Lambda$. For every primitive Dirichlet
character and every real $\tau$,
\[
 \lim_{\Lambda\to\infty}\|Q_{\chi,\Lambda}e_{\tau,L}\|^2=
 \begin{cases}0&\text{if $\tfrac12+i\tau$ is a nontrivial zero of $L(s,\chi)$,}\\1&\text{otherwise.}\end{cases}
\]
At a zero the convergence has the rate $\Lambda^{-2}(\log\Lambda)^{-1}$. Let $\gamma$ be real and $\frac12+i\gamma$ a zero of multiplicity $m$. For every real $x$
\[
 \lim_{\Lambda\to\infty}\|Q_{\chi,\Lambda}e_{\gamma+x/L,L}\|^2=1-\sum_{j=0}^{m-1}(2j+1)\,\mathrm j_j(x)^2,
\]
with the spherical Bessel functions $\mathrm j_j$; for a simple zero the right side is $1-(\sin x/x)^2$.
\end{theorem}
This is Corollary~\ref{cor:absorption}; nothing is assumed about the zeros. It follows from the convergence of the defect
$S_L-S_LQ_{\chi,\Lambda}S_L$ as an operator, after localization in frequency and in trace norm, to the projection onto the window
jets of the zeros on the line, together with the model spaces of the zeros off the line, if there are any, at the two
ends of the window (Theorem~\ref{thm:operator-form}). Connes speaks of the zeros on the line as an absorption spectrum \citep{connes1999}; the zeros label ``the missing spectral lines'' in the picture of
\citet[Chapter~2, Sections~3.1 to~3.3, pp.~352--361]{connesmarcolli2008}, where the cutoff is the span of the $\psi_{2n}$, $2n\leq4\Lambda^2$, as here. Here this is a statement about each frequency. The lines have
a natural width, which depends on the cutoff (pp.~354 and~483 there); by the theorem the width is of the order of $1/\log\Lambda$, and the line of a simple zero has the shape $(\sin x/x)^2$.
The spectral realization of the critical zeros on the cokernel of $E$ in Sobolev spaces, for every number field, is \citet[Theorem~2.47]{connesmarcolli2008}, after Connes; it has no cutoff.
The zeros in an interval are also the limits of the eigenvalues of compressions of the generator of the scaling to the defect (Corollary~\ref{cor:eigenvalues}).
For the zeta function and $\Lambda=8$, with $129$ selected functions, $\|Q_{1,\Lambda}e_{\tau,L}\|^2$ is between $4.1\cdot10^{-5}$ and $4.2\cdot10^{-5}$ at the first
eleven zeros and $0.994$ at $\tau=0$ and $\tau=5$ (Section~\ref{sec:numerics}).

\subsection{Proof overview}
The prolate boundary is a genuine difficulty. Landau's transition
law puts the concentration eigenvalues near $1/2$ at the full
index threshold \citep[pp.~209, 211]{landau1985}. Thus the selected
raw functions cannot be treated as having exact joint time and
frequency support. Their theta images must also be normalized by
a Gram matrix, whose least eigenvalue is not controlled
by concentration alone.

The proof separates these issues. A selected raw function is the
restriction to the window of a band function, and what matters is the
mass of that band function outside the window. Theorem~\ref{thm:leakage}
bounds this leakage by the mass inside, weighted by any power of the
distance to the centre, for every selected function, however much of
its mass lies near the centre. The theta image bounds such a weighted
mass, by the Hardy space of a half-plane and the size of the $L$-function
on a line far to the right. So the theta image controls the leakage
(Proposition~\ref{prop:theta-control}), and no estimate of the Gram matrix
is needed. Exact theta--Poisson
identities then make each finite zero-jet packet asymptotically
orthogonal to the image, with a power saving. The limiting packets at the two endpoints
are Hardy model spaces; their joint Blaschke diagonal is the sum
of the harmonic measures. Same-side packets need not become
individually orthogonal, so a joint Gram calculation is essential.

For the reverse local inequality, divide a compact frequency
multiplier by $L(1/2+i\tau,\chi)$, remove its real pole jets, and approximate the
remaining raw interior by the prolate selection. The two boundary
terms converge in Hilbert--Schmidt norm. Burnol's Hardy closure
identifies precisely the parts of those boundaries that the theta
image absorbs and the zero-model parts that remain.

Passing from one fixed frequency window to all Schwartz tests
requires a further estimate. In a moving window we remove all
nearby zero jets, including off-line ones. Suitable zero-free
vertical strips give a rectangle on which the reciprocal of the $L$-function
is bounded by a fixed power of the height. A single contour
integral controls the combined residue packet, even when individual
residues become large. The zero constraints cancel its long
one-sided tails, leaving a bounded boundary triangle. The removed
packet has only logarithmic rank. This yields the polynomial
local-mass bound without a zero-spacing assumption. Finally a
smoothed omitted-tail estimate returns from the compressed
contraction to the orthogonal projection trace and recovers the
two principal polar characters.

\subsection{Comparison with the known cutoffs}
The following distinctions specify the role of the earlier work.
All page locators refer to the cited arXiv versions unless a printed
page is explicitly named.

\begin{description}[style=nextline,leftmargin=1em,font=\normalfont\bfseries]
\item[Positive characteristic and the semilocal formula.]
Connes's Lemma 3 has only finitely many zeros per character modulo
the imaginary period. The corresponding joint model-space
calculation therefore ends after a finite sum. In characteristic
zero the infinite frequency tail is an extra assertion.
Connes's Theorem 4, p.~31, concerns a fixed finite set of places
and the product $\widehat P_\Lambda P_\Lambda$, generally not an
orthogonal projection. Appendix II, Theorem 6, pp.~77--78, is the
unconditional explicit formula over every global field. It does
not by itself compute a Hilbert projection limit. In his survey of 2026 Connes describes the global formula as a conjecture equivalent to the Riemann hypothesis
for all $L$-functions with Gr\"ossencharakter, of which the semilocal form is proved and from which there are global versions that allow noncritical zeros, with
a reference to \citet{meyer2005} \citep[Section~3.5.1, p.~18]{connes2026}. The formula proved here is the one of 1999, with the projections $Q_\Lambda$.

\item[The archimedean Sonin identity.]
Theorem 4.7 of \citet{cc2020} uses the even Sonin space at fixed
scale one and an explicit prolate correction distribution. Their
Theorem 6.11 restricts the support of the test to
$[2^{-1/2},2^{1/2}]$ and includes specified Mellin conditions and
an explicit correction. Appendix C, Proposition C.1, p.~51,
permits finitely many further Mellin zeros in Weil's criterion,
while still allowing arbitrary compact supports. Neither assertion
allows the global criterion to be replaced by one short interval.

\item[Hardy closure and nuclear realizations.]
Burnol's Theorem 3.2, pp.~14--15, identifies the one-sided closure
with an inner multiple of a Hardy space \citep{burnol2000}.
That theorem supplies the limiting boundary space, not a finite
prolate approximation rate. Meyer's Theorems 5.8 and 5.11 give a
summable virtual representation with the ordinary zero and pole
divisor \citep{meyer2005}. Ordinary evaluation at off-line zeros
and their positive harmonic boundary measures are different
functionals.

\item[The subsequent prolate and semilocal constructions.]
The cycle correspondence of \citet[Theorems~1.1 and 6.4,
pp.~4, 52--53]{cc2021} detects critical-line ordinates.
The self-adjoint prolate construction of
\citet[Theorems~2.6 and 6.1, pp.~7, 13]{cm2021} gives a spectral
counting asymptotic, not identification of every eigenvalue.
Theorem 4.6 of \citet[p.~23]{ccm2023} gives a bounded invertible
map between fixed-semilocal Sonin spaces. Its metric depends on
the set of places; it is not a uniform statement for a growing
set. The later ground-state constructions
\citep[Theorem~5.10, p.~23]{ccm2025} and the conditional
positivity estimate of \citet[Theorem~8.14, p.~47]{acl2026}
have hypotheses of their own, on the lowest eigenvector in the first
case. A trace limit for fixed tests
does not supply their missing quantitative ground-vector estimate.

\item[Interpolation from zero jets.]
\citet[Theorem~1.1, p.~408; Theorems~5.1--5.2, pp.~440, 442]{bondarenko2023}
construct interpolation bases for zeta and primitive Dirichlet
functions from zero jets and logarithmic integer samples, for analytic
functions in specified strips with decay or integrability conditions.
Their Section~5.3.1, pp.~443--444, sketches quadratic and modular
extensions. These interpolation identities do not identify the growing
orthogonal theta projection or its harmonic-measure limit.

\item[Other Hilbert-space trace constructions.]
Li works with a finite set $S$ of places. In \citep[Theorem~1.3, p.~382]{li2012} the
difference of two semilocal cutoffs, composed with the action of a test, is of trace
class, and its trace is Weil's distribution up to $o(1)$ as the cutoff tends to
infinity; Theorems~1.5, 1.7 and~1.11 there describe the orthogonal projection onto a
Sonine type space and, by prolate functions, a base of a space complementary to it.
The global case is left open (p.~393). In
\citep[Theorems~1.1--1.6]{li2024}, where $S$ contains every prime below a bound
given by the support of the test, a positive operator $T$ is given at a fixed cutoff for
which $V(h)T$ is of trace class with nonnegative eigenvalues, and its trace is Weil's
distribution plus two explicit integrals; see also \citep{li2015}. The global theta
image, its Gram matrix and the individual zeros do not occur in these constructions.
\end{description}

\section{Harmonic measures and the finite-zero calculation}
\label{sec:harmonic}
This section proves the zero-side statements independently of an
arithmetic cutoff. Put $\mathcal D= C_c^\infty(\R)$ and let
$\mathcal S(\R)$ be the Schwartz space, defined by the seminorms
$\sup_t(1+|t|)^j|f^{(k)}(t)|$ for all nonnegative integers $j,k$.
We use logarithmic Haar measure $dt=dx/x$ on $\R_+^\times$,
convolution $(f*g)(t)=\int f(u)g(t-u)du$, and
$f^*(t)=\overline{f(-t)}$. The transform
$\widehat f(\tau)=\int f(t)e^{i\tau t}dt$ is unitary from
$L^2(\R,dt)$ to $L^2(\R,d\tau/(2\pi))$.
For a bounded measurable $a$, let $C_a$ denote its Fourier multiplier.
For $h\in\mathcal D$ put $H(z)=\int h(t)e^{zt}dt$.

A zero divisor here is a locally finite multiset
$\mathcal Z=\{(a_\rho,\gamma_\rho,m_\rho)\}$, where
$|a_\rho|\leq d$ for a fixed $d$, the ordinates are real, and the
positive integer $m_\rho$ is a multiplicity. We assume
\begin{equation}\label{eq:weighted-count}
 Z_2:=\sum_{\rho\in\mathcal Z}\frac{m_\rho}{1+\gamma_\rho^2}<\infty.
\end{equation}
The usual $O(T\log(T+2))$ zero count for a fixed primitive Dirichlet
$L$-function implies this condition by partial summation.
Define
\[
 d\mu_{a,\gamma}(\tau)=
 \begin{cases}
 \displaystyle\frac{|a|}{\pi((\tau-\gamma)^2+a^2)}\,d\tau,&a\ne0,\\
 \delta_\gamma(d\tau),&a=0.
 \end{cases}
\]
Its Fourier transform is $e^{-|a||t|}e^{i\gamma t}$.

\begin{proposition}\label{prop:summability}
The measure $\mathfrak b=\sum_\rho m_\rho\mu_{a_\rho,\gamma_\rho}$
is locally finite and integrates the absolute value of every Schwartz
function. Both $\mathfrak B(h)=\int H(i\tau)d\mathfrak b(\tau)$ and
$\mathfrak W(h)=\sum_\rho m_\rho H(a_\rho+i\gamma_\rho)$ converge
absolutely for $h\in\mathcal D$. Moreover
$\mathfrak B(g*g^*)\geq0$ for $g\in\mathcal D$.
\end{proposition}
\begin{proof}
For $\phi\in\mathcal S$, uniformly in $0<b\leq d$,
\[
 \int |\phi(\tau)|\frac{b\,d\tau}{\pi((\tau-\gamma)^2+b^2)}
 \leq \frac{C_{d,\phi}}{1+\gamma^2}.
\]
For $|\gamma|\geq2$, split the integral into
$|\tau-\gamma|\leq|\gamma|/2$ and its complement. In the first
part, rapid decrease gives $|\phi(\tau)|\leq C/\gamma^2$ and the
Poisson mass is at most one. In the second, the density is at most
$4d/(\pi\gamma^2)$ and $\phi$ is integrable. For bounded $\gamma$
use its supremum. The same estimate holds for a Dirac mass.
It proves the claimed summability by \eqref{eq:weighted-count} and,
using a Schwartz function bounded below on a chosen compact interval,
also proves local finiteness. Integration by parts twice in $H$
gives a bound $C_h/(1+\gamma^2)$ uniformly for $|a|\leq d$.
Finally $\widehat{g*g^*}(\tau)=|\widehat g(\tau)|^2$.
\end{proof}

\begin{theorem}[The finite-packet formula]\label{thm:finite-packet}
Let $F$ be a finite set of distinct numbers $z=a+i\gamma$, with
assigned multiplicities $m_z$.
In $L^2(\R)$ let $V_L$ be the span of
\[
 1_{[-L,L]}(t)t^j e^{\overline zt},\qquad z\in F,\quad 0\leq j<m_z,
\]
and let $P_{F,L}$ be its orthogonal projection. For every bounded
continuous $\phi:\R\to\C$,
\begin{equation}\label{eq:packet-limit}
 \lim_{L\to\infty}\Tr(P_{F,L}C_\phi)
       =\sum_{z\in F}m_z\int_\R\phi(\tau)d\mu_{a,\gamma}(\tau).
\end{equation}
There is no zero-location or simplicity assumption.
\end{theorem}
\begin{proof}
Replacing $t^j$ by $(t-L)^j$ or $(t+L)^j$ does not change the
span at a fixed $z$. For $a>0$, translate the upper endpoint to
zero and remove the scalar exponential and phase. The resulting
vectors are
$1_{[-2L,0]}(u)u^j e^{au-i\gamma u}$, which converge in $L^2$
to $1_{(-\infty,0]}(u)u^j e^{au-i\gamma u}$.
For $a<0$, the analogous lower-endpoint vectors converge to
$1_{[0,\infty)}(u)u^j e^{-|a|u-i\gamma u}$.
Each finite limiting family is linearly independent: an exponential
polynomial that vanishes on an interval vanishes identically, and
successive application of the differential factors annihilating all
but one exponent proves each coefficient zero. Its Gram matrix is
therefore positive definite.

For $a=0$ use the scaled vectors
$(2L)^{-1/2}1_{[-L,L]}(t)((t+L)/(2L))^j e^{-i\gamma t}$.
For one ordinate their Gram matrix is
$(1/(j+k+1))_{j,k}$, which is positive definite because it is the
Gram matrix of monomials in $L^2(0,1)$. Between distinct ordinates
the entries tend to zero by integration by parts after scaling.
The scalar Fourier measures of these vectors concentrate at
$\gamma$: scaling writes the transformed profile as a fixed
$L^2$ function evaluated at $2L(\tau-\gamma)$.
Consequently $(C_\phi-\phi(\gamma))v_{j,L}\to0$ in $L^2$,
first by continuity near $\gamma$ and then by the small Fourier
tail of the fixed profile. Thus this block contributes
$m_z\phi(\gamma)$.

The inner products of an endpoint vector with a line vector are
$O(L^{-1/2})$, by the exponential integrability of every endpoint
polynomial. Opposite endpoint families have vanishing inner
products, by translating one of two fixed $L^2$ functions a
distance $2L$ and approximating them by compactly supported functions.
Therefore the Gram matrix of all normalized vectors tends to the
block diagonal matrix of the two endpoint families and the separate
line families. Its inverse square root converges. Orthonormalizing
with this inverse square root changes the trace by $o(1)$ relative
to the sum of the block traces, since the dimension is fixed and
$\|C_\phi\|\leq\|\phi\|_\infty$.

It remains to compute one endpoint trace. For the upper endpoint
the transforms span the rational functions
$(a+i(\tau-\gamma))^{-j-1}$. Set $\lambda=a+i\gamma$ in the
right half-plane and
\[
 b_\lambda(w)=\frac{w-\lambda}{w+\overline\lambda},\qquad
 k_\lambda(w)=\frac{\sqrt{2a}}{w+\overline\lambda}.
\]
List the zeros with repetitions as $\lambda_1,\ldots,\lambda_n$.
An orthonormal basis is
\[
 e_j(w)=k_{\lambda_j}(w)\prod_{r<j}b_{\lambda_r}(w).
\]
Here is the finite-dimensional justification. The kernel
$k_\lambda$ has norm one by direct integration on $w=i\tau$.
It reproduces evaluation at $\lambda$, up to the factor
$\sqrt{2a}$, by Cauchy's integral formula. Multiplication by
$b_\lambda$ is an isometry on boundary values. Its range consists
of the analytic functions vanishing at $\lambda$: division removes
the zero and preserves the boundary norm. Induction gives the
orthogonal decomposition by the displayed $e_j$. Partial fractions
show that its finite-dimensional complement is exactly the span of
the stated poles, including the repeated orders. This also proves
the asserted basis without assuming distinct ordinates.

Since $|b_\lambda(i\tau)|=1$, its diagonal density is
\[
 \sum_{j=1}^n |e_j(i\tau)|^2\frac{d\tau}{2\pi}
 =\sum_{j=1}^n\frac{a_j\,d\tau}
               {\pi(a_j^2+(\tau-\gamma_j)^2)}.
\]
The trace against $C_\phi$ is its integral against $\phi$.
Reflection proves the same formula for the lower endpoint, with
$a$ replaced by $|a|$. Combining the blocks proves
\eqref{eq:packet-limit}.
\end{proof}

\begin{remark}\label{rem:nonorthogonal}
For two simple upper-endpoint zeros with the same ordinate and
positive real parts $a,b$, their individually normalized vectors
have limiting inner product $2\sqrt{ab}/(a+b)$. It is nonzero.
The finite Blaschke computation is what permits the trace to be
additive despite this nonorthogonality. This supplies the needed
Gram calculation in the auxiliary computation following Connes's
Lemma 3, where asymptotic orthogonality is stated too broadly.
\end{remark}

\section{The discrepancy and a zero-free half-plane}
This section states exactly what zero location controls on the zero
side of the formula. It does not assume an identification with a
prolate trace.

\begin{proposition}[There is no per-pair sign]\label{prop:sign}
For $a>0$ and $\gamma\in\R$, let $\mathfrak B_{a,\gamma}$ and
$\mathfrak W_{a,\gamma}$ be the contributions of the reflected
pair $a+i\gamma,-a+i\gamma$, each with multiplicity one.
Then
\begin{equation}\label{eq:pair-discrepancy}
 (\mathfrak B_{a,\gamma}-\mathfrak W_{a,\gamma})(h)
       =-2\int_\R h(t)\sinh(a|t|)e^{i\gamma t}\,dt.
\end{equation}
This functional takes both positive and negative values on tests
$h=g*g^*$ with $g\in\mathcal D$.
\end{proposition}
\begin{proof}
The Poisson identity gives the pair kernel $2e^{-a|t|}e^{i\gamma t}$.
The two Weil evaluations give $2\cosh(at)e^{i\gamma t}$.
Subtracting proves \eqref{eq:pair-discrepancy}.
Choose a real nonnegative smooth bump $\eta$ of integral one and
compact support, put $\eta_\varepsilon(t)=\varepsilon^{-1}
\eta(t/\varepsilon)$, and fix $d>0$. For
\[
 g_\varepsilon^\pm(t)=e^{-i\gamma t}
       (\eta_\varepsilon(t)\mathbin\pm\eta_\varepsilon(t-d)),
\]
the double-integral form of \eqref{eq:pair-discrepancy} and
continuity of $\sinh(a|t-s|)$ show that its values tend respectively
to $-4\sinh(ad)$ and $4\sinh(ad)$. The two diagonal bump terms
tend to zero and the two cross terms give these limits. For small
positive $\varepsilon$ the signs are therefore opposite.
\end{proof}

\begin{theorem}[Quantitative band estimate]\label{thm:band-bound}
Assume \eqref{eq:weighted-count} and $|a_\rho|\leq\delta$.
For $h\in\mathcal D$ define
\[
 \mathcal N_\delta(h)=|h(0)|+
  \int_\R e^{\delta|t|}
  \bigl(|t||h''(t)|+2|h'(t)|+(1+\delta^2)|t||h(t)|\bigr)dt.
\]
Then
\begin{equation}\label{eq:band-bound}
 |\mathfrak B(h)-\mathfrak W(h)|
 \leq 2\mathcal N_\delta(h)
          \sum_\rho\frac{m_\rho|a_\rho|}{1+\gamma_\rho^2}
 \leq2\delta\mathcal N_\delta(h)Z_2.
\end{equation}
The estimate assumes the stated band and no RH. For the usual
functional-equation-symmetric zero divisor, a zero-free half-plane
$\Re s>\theta$ gives $\delta=\theta-1/2$.
\end{theorem}
\begin{proof}
For one zero put
$e_a(t)=h(t)(e^{-|a||t|}-e^{at})$. For $a>0$ this is
$-2h(t)\sinh(at)1_{t>0}$; for $a<0$ it is
$2h(t)\sinh(|a|t)1_{t<0}$. It is continuous at zero. Its
first derivative has jump $-2|a|h(0)$, so its distributional
second derivative contains $-2|a|h(0)\delta_0$.
On the open half-line where it is nonzero, differentiation twice
and the inequalities
$\sinh(|a||t|)\leq|a||t|e^{\delta|t|}$ and
$\cosh(|a|t)\leq e^{\delta|t|}$ give
\[
 \|e_a\|_1+\|e_a''\|_{\mathrm{TV}}
      \leq2|a|\mathcal N_\delta(h).
\]
Because the Fourier transform of $e_a-e_a''$ is
$(1+\gamma^2)\widehat e_a(\gamma)$, this proves
$|\widehat e_a(\gamma)|\leq
2|a|\mathcal N_\delta(h)/(1+\gamma^2)$.
Summing the absolutely convergent estimates proves the theorem.
The functional equation reflects $a$ to $-a$ with the same
ordinate in a fixed unitary sector (or, equivalently, after
combining conjugation with the dual-character equation).
\end{proof}

\section{The arithmetic cutoff comparison}
This section distinguishes the zero-side calculation from
the estimates required for the arithmetic prolate image. The full
cutoff limit requires the frequency-tightness estimate stated below.
For a fixed primitive Dirichlet character, let $Q_\Lambda$ be the
orthogonal projection onto its selected theta images, normalized by
their full Gram matrix, and let $S_L=1_{[-L,L]}$, $L=\log\Lambda$.
The compressed defect $D_L=S_L-S_LQ_\Lambda S_L$ is positive.
To identify its trace on every compact smooth logarithmic test,
one needs local convergence of its Fourier-diagonal measure and a
uniform weighted tail estimate. Positivity and a finite-packet lower
bound alone do not provide the latter estimate.

The unconditional one-sided closure is known: Burnol's
Theorem 3.2 identifies it with a Hardy space multiplied by the
Blaschke product of zeros in the right half-plane
\citep[pp.~14--15]{burnol2000}. This theorem concerns a one-sided
closure, not a finite prolate selection. The principal sector also
requires its mean and evaluation constraints and the two polar
coordinates. The following sections prove these comparisons for
this same cutoff, including its transition eigenfunctions.

\section{Concentration, leakage, and the theta images}
\label{sec:cutoff-estimates}
This section establishes the cutoff estimates needed for the finite-packet
argument. All conductors are fixed before the cutoff tends to infinity.
The raw parity space is identified with $L^2((0,\infty),du)$ by even
or odd extension, with the positive-half-line norm. The raw Fourier
transform is the restriction of the transform with phase
$e^{-2\pi iu\xi}$ to that parity space; it is unitary in this norm.
Let $P_\Lambda$ be raw time restriction and let $B_R$ be raw band
restriction after Fourier transformation, where $R=\Lambda/q$.
Write $c=\Lambda R$.

For raw functions put $(Uf)(t)=e^{t/2}f(e^t)$ and
$\mathcal Mf(s)=\int_0^\infty f(u)u^{s-1}du$ wherever the integral
converges. Then $\mathcal Mf(1/2+i\tau)=\widehat{Uf}(\tau)$.
The map $U$ is unitary to $L^2(\R,dt)$.
We use $H_D^s=U^{-1}H^s(\R)$, where
\[
 H^s(\R)=\left\{g:\int_\R(1+\tau^2)^s
                     |\widehat g(\tau)|^2\frac{d\tau}{2\pi}<\infty\right\},
\]
with the norm given by this integral's square root. For negative $s$
the definition is understood in tempered distributions; only
nonnegative $s$ are needed below.

The projection $\Pi_\Lambda$ in this section always means the
\emph{unconstrained} parity selection of the time-supported eigenvectors
of $P_\Lambda B_RP_\Lambda$ with full prolate indices $n\leq4c$.
In the principal sector the raw column space used for the theta image
is instead $\mathcal R_\Lambda^0=\operatorname{Ran}\Pi_\Lambda
\cap\ker I\cap\ker\operatorname{ev}_0$.
Projection onto this smaller space is denoted $\Pi_\Lambda^0$.
The distinction is necessary: the interior prolate approximation
applies first to $\Pi_\Lambda$, before the two constraints are restored.

\begin{lemma}\label{lem:raw-estimates}
For sufficiently large $\Lambda$, the selected concentration eigenvalues
are at least $1/4$, and the first omitted eigenvalue is at most $3/4$.
There are constants $C_s$, independent of $\Lambda$, such that
every $\psi\in\operatorname{Ran}\Pi_\Lambda$ satisfies
\[
 \|U\psi\|_{H^s}\leq C_s(1+c)^s\|\psi\|_2
 \quad(0<s<1/2),
\]
where $(U\psi)(t)=e^{t/2}\psi(e^t)$ and all time-supported functions
are extended by zero. The conclusions pass to the constrained space.
\end{lemma}
\begin{proof}
Landau's transition formula at angular bandwidth $\pi$ is
\[
 \nu_{\lfloor2T+b\log T\rfloor}\longrightarrow
                    (1+e^{\pi^2b})^{-1}.
\]
See \citet[pp.~209, 211]{landau1985}; the underlying distribution
theorem is \citet{landauwidom1980}. Scaling gives $T=2c$.
Monotonicity and a squeeze with $b=\pm\varepsilon$ show that the
eigenvalue at $\lfloor4c\rfloor$, and at each bounded offset from it,
tends to $1/2$. This includes the next index of the selected parity.
The stated bounds follow.

Put $A=P_\Lambda B_RP_\Lambda$ on the selected finite space and
$w=B_RA^{-1}\psi$. Then $P_\Lambda w=\psi$ and
$\|w\|_2^2=\langle\psi,A^{-1}\psi\rangle\leq4\|\psi\|_2^2$.
Band support and Plancherel give
$\|w'\|_2\leq C R\|\psi\|_2$.

Let $f=U\psi$, considered first on $(-\infty,L)$,
$L=\log\Lambda$. Its interior derivative has norm
\[
 \|f'\|_{L^2(-\infty,L)}
 \leq\tfrac12\|\psi\|_2+\Lambda\|w'\|_2
 \leq C(1+c)\|\psi\|_2.
\]
Its value tends to zero at the lower end. The fundamental theorem
of calculus and Cauchy--Schwarz imply
$|f(L-)|^2\leq2\|f\|_2\|f'\|_2$.
The Fourier transform of the zero extension obeys the distributional
identity $-i\tau\widehat f(\tau)=\widehat{f'1_{t<L}}(\tau)
-f(L-)e^{i\tau L}$. For $M\geq1$, its contribution on $|\tau|>M$
to the squared $H^s$ norm is therefore at most
\[
 C_s\left(M^{2s-2}\|f'\|_2^2+
                    M^{2s-1}|f(L-)|^2\right).
\]
The boundary integral converges because $s<1/2$.
The contribution on $|\tau|\leq M$ is at most
$C M^{2s}\|f\|_2^2$. Taking $M=1+c$ proves the Sobolev estimate,
including the sharp endpoint jump.
\end{proof}

\begin{lemma}\label{lem:theta-identities}
When a positive argument $x$ is used, $E_\chi\psi(x)$ denotes
the logarithmic function $(E_\chi\psi)(\log x)$.
On smooth compact raw functions of the required parity, the centered
theta map has Mellin multiplier $L(1/2+i\tau,\chi)$ and
\[
 \|E_\chi\psi\|_{H^{1/16}(dt)}
      \leq C_\chi\|U\psi\|_{H^{3/8}(dt)}.
\]
For nonprincipal primitive $\chi$, with Gauss sum $\tau(\chi)$,
\[
 E_\chi\psi(x)=\frac{\tau(\chi)}{\sqrt q}
     E_{\bar\chi}\widehat\psi\bigl((qx)^{-1}\bigr).
\]
For the principal character the corrected map
$E_1\psi(x)=\sqrt x\sum_{n\geq1}\psi(nx)-x^{-1/2}I\psi$
satisfies $E_1\psi(x)=E_1\widehat\psi(x^{-1})$.
These identities extend to the graph domains and the finite selected
spaces used below.
\end{lemma}
\begin{proof}
For the uncorrected theta sum in an absolute-convergence half-plane,
the change of variables $u=nx$ in the Mellin integral gives
$L(s,\chi)\mathcal M\psi(s)$.
For nonprincipal $\chi$, bounded character partial sums and Abel
summation continue this identity to $\Re s>0$ where the integral
converges. In the principal case split the uncorrected Mellin
integral at $x=1$, subtract its mean term on $(0,1)$, and continue
that term as $I\psi/(s-1)$. The upper-tail integral of the
corrected map gives the same expression on $0<\Re s<1$.
Euler summation justifies the remaining integral there. A bounded
variation compact raw function has corrected theta sum $O(\sqrt x)$
as $x\downarrow0$; its upper tail is zero in a nonprincipal sector
and is $-I\psi\,x^{-1/2}$ in the principal sector. Differentiated
Mellin integrals therefore converge on $0<\Re s<1$.

The Euler product on $\Re s=1+\varepsilon$, the functional equation,
Stirling's formula, and the Phragm\'en--Lindel\"of principle in the
strip $-\varepsilon\leq\Re s\leq1+\varepsilon$ give
$|L(1/2+i\tau,\chi)|\leq C_\chi(2+|\tau|)^{5/16}$.
For example use $\varepsilon=1/8$; the left boundary has exponent
$1/2+\varepsilon$ and interpolation at the midpoint halves it.
For zeta first cancel its pole by a rational factor bounded above
and below on the critical line. Bounded heights are absorbed in
the constant. Multiplication by this bound and Plancherel give the
displayed estimate, since $5/16+1/16=3/8$.

For Poisson summation, expand the periodic character on residue
classes modulo $q$. Its finite Fourier coefficients are
$\tau(\chi)\overline\chi(m)$. Applying the ordinary Poisson formula
on each class yields
\[
 \sum_{n\in\Z}\chi(n)\psi(nx)=
    \frac{\tau(\chi)}{qx}\sum_{m\in\Z}
                \overline\chi(m)\widehat\psi(m/(qx)).
\]
The parity condition makes each side twice its positive-index sum.
Multiplication by $\sqrt x$ gives the assertion.
In the principal even case the zero terms in the ordinary Poisson
formula are $\psi(0)$ and $\widehat\psi(0)=2I\psi$;
also $I\widehat\psi=\psi(0)/2$. Substitution proves the corrected
identity. Smooth approximation in $H_D^{5/16}$, followed by the
multiplier estimate, extends the identities whenever the specified
support or finite constraints are preserved. The raw Fourier
transform reverses the self-adjoint dilation generator and thus
preserves $H_D^s$, proving graph convergence on both sides. On a band space,
evaluation at zero is continuous by Fourier Cauchy--Schwarz.
\end{proof}

What is needed of the theta images is not a lower bound for their Gram
matrix, but a bound for the mass which the band extension of a selected
function has outside the window. It comes from an inequality in which no
theta function occurs. Let $B$ be the projection of the even,
or of the odd, functions of $L^2(\R,dx)$ onto the subspace
$\mathcal{PW}_c$ of those whose Fourier transform, with phase
$e^{-2\pi ixy}$, is supported in $[-c,c]$, and let $P$ be restriction
to $[-1,1]$. The compact quadratic form $\|Pw\|^2$ on $\mathcal{PW}_c$
has the eigenvalues of $PBP$; its eigenfunctions are the band extensions
of the prolate functions.

\begin{theorem}[Leakage is controlled by weighted mass]
\label{thm:leakage}
Let $0<\nu\leq1/2$ and $\kappa\geq0$. There are constants $C$ and
$c_0$, depending only on $\nu$ and $\kappa$, such that the following
holds for $c\geq c_0$. Let $\mathcal N\subset\mathcal{PW}_c$ be spanned
by eigenfunctions of the quadratic form $\|Pw\|^2$, with eigenvalues at least
$\nu$ on $\mathcal N$ and at most $1-\nu$ on its orthogonal complement
in $\mathcal{PW}_c$. Then
\begin{equation}\label{eq:leakage}
 \int_{|x|>1}|w|^2dx\leq C\int_{|x|<1}|w|^2|x|^\kappa dx
                        \qquad(w\in\mathcal N).
\end{equation}
\end{theorem}
\begin{proof}
Fix an integer $k\geq0$ with $2k>\kappa-1$, and write
\[
 \lambda=\|(1-P)w\|,\qquad
 m=\Bigl(\int_{|x|<1}|w|^2|x|^\kappa dx\Bigr)^{1/2}.
\]
Let $\Pi_{\mathcal N}$ be the orthogonal projection of
$\mathcal{PW}_c$ onto $\mathcal N$. Since the eigenfunctions are
orthogonal for both forms $\|Pw\|^2$ and $\|(1-P)w\|^2$,
\begin{equation}\label{eq:leakage-facts}
 \|(1-P)n\|^2\leq(\nu^{-1}-1)\|Pn\|^2\quad(n\in\mathcal N),
 \qquad
 \|v-\Pi_{\mathcal N}v\|^2\leq\nu^{-1}\|(1-P)v\|^2
                              \quad(v\in\mathcal{PW}_c).
\end{equation}
Let $0<\rho\leq1/16$, to be fixed later. Choose smooth even functions
$\eta,\eta_a$ with values in $[0,1]$, such that $\eta=1$ on
$|x|\leq\rho$, $\eta=0$ on $|x|\geq2\rho$, $\eta_a=1$ on
$|x|\leq\rho/4$ and $\eta_a=0$ on $|x|\geq\rho/2$.

\emph{Step 1: what leaks is what a cutoff near zero spoils.} Put
$r=(1-B)(\eta w)$, $w_1=B(\eta w)$ and $w_2=w-w_1$. The support of
$\eta w$ lies inside $[-1,1]$, so $(1-P)w_1=-(1-P)r$, and
\eqref{eq:leakage-facts} gives
$\|w_1-\Pi_{\mathcal N}w_1\|\leq\nu^{-1/2}\|r\|$. As
$w\in\mathcal N$, the vectors $w_2-\Pi_{\mathcal N}w_2$ and
$w_1-\Pi_{\mathcal N}w_1$ are opposite. Put
$n=\Pi_{\mathcal N}w_2$. Since $w_2=(1-\eta)w+r$,
\[
 \|Pn\|\leq\|P(1-\eta)w\|+(1+\nu^{-1/2})\|r\|.
\]
With $A_1=(\nu^{-1}-1)^{1/2}$ and $A_2=(A_1+1)(1+\nu^{-1/2})$, which
depend on $\nu$ alone, the first inequality of \eqref{eq:leakage-facts} and
$(1-P)w=(1-P)w_1+(1-P)n+(1-P)(w_2-n)$ give
\begin{equation}\label{eq:leakage-step1}
 \lambda\leq A_1\|P(1-\eta)w\|+A_2\|r\|,\qquad
 \|P(1-\eta)w\|\leq\rho^{-\kappa/2}m.
\end{equation}

\emph{Step 2: the spoiling is a far field.} Since $Bw=w$, we have
$r=\eta Bw-B\eta w=[\eta,B]w$. Write $w=\eta_aw+y_0+y_1$ with
$y_0=1_{|x|\leq1}(1-\eta_a)w$ and $y_1=1_{|x|>1}w$, so that
$\|y_0\|\leq(\rho/4)^{-\kappa/2}m$ and $\|y_1\|=\lambda$.
The kernel of $B$ is $\sin(2\pi c(x-x'))/(\pi(x-x'))$. As
$\eta y_1=0$, $[\eta,B]y_1=\eta By_1$, and
\[
 \|\eta B1_{|x'|>1}\|_2^2\leq\int_{|x|\leq2\rho}\int_{|x'|>1}
       \frac{dx'\,dx}{\pi^2(x-x')^2}\leq\rho .
\]
As $\eta\eta_a=\eta_a$,
$[\eta,B]\eta_aw=\eta B\eta_aw-B\eta_aw=-(1-\eta)B\eta_aw$. Hence
\begin{equation}\label{eq:leakage-step2}
 \|r\|\leq\rho^{1/2}\lambda+2(\rho/4)^{-\kappa/2}m
              +\|(1-\eta)B\eta_aw\|.
\end{equation}
For $|x|\geq\rho$ and $|x'|\leq\rho/2$ use
$(x-x')^{-1}=\sum_{j<k}x'^jx^{-j-1}+x'^kx^{-k}(x-x')^{-1}$. With
\[
 M_j^{\pm}=\int e^{\mp2\pi icx'}x'^j\eta_a(x')w(x')dx',
\]
the remainder is at most
\[
 2|x|^{-k-1}\int_{|x'|<1}|x'|^k|w|dx'\leq C|x|^{-k-1}m,
\]
because $\int_{|x'|<1}|x'|^{2k-\kappa}dx'<\infty$. So, for $|x|\geq\rho$,
\begin{equation}\label{eq:leakage-farfield}
 B\eta_aw(x)=\frac1{2\pi i}\sum_{\pm}\pm e^{\pm2\pi icx}
   \sum_{j<k}M_j^{\pm}x^{-j-1}+O\bigl(m|x|^{-k-1}\bigr),
\end{equation}
and $\|(1-\eta)B\eta_aw\|\leq C_\rho\bigl(\sum_{j,\pm}|M_j^\pm|+m\bigr)$.
The constants of this step depend on $\rho$, $k$ and $\kappa$ only; $\kappa$ enters
through $\rho^{-\kappa/2}$ and through the last integral.

\emph{Step 3: the moments $M_j^\pm$ are small.} On
$\rho\leq|x|\leq2\rho$ we have $w=Bw=B\eta_aw+By_0+By_1$. Here
$\|w\|\leq\rho^{-\kappa/2}m$ on this set, $\|By_0\|\leq C_\rho m$, and
\[
 By_1(x)=\frac1{2\pi i}\sum_\pm\pm e^{\pm2\pi icx}b_\pm(x),\qquad
 b_\pm(x)=\int_{|x'|>1}\frac{e^{\mp2\pi icx'}w(x')}{x-x'}dx'
           =\sum_{i\geq0}b_{\pm,i}x^i ,
\]
where $|b_{\pm,i}|\leq\lambda(2\int_1^\infty x'^{-2i-2}dx')^{1/2}
\leq\sqrt2\,\lambda$. For an integer $J\geq1$ put
$\Phi_\pm(x)=\sum_{j<k}M_j^\pm x^{-j-1}+\sum_{i<J}b_{\pm,i}x^i$.
Together with \eqref{eq:leakage-farfield},
\begin{equation}\label{eq:leakage-step3}
 \Bigl\|\sum_\pm\pm e^{\pm2\pi icx}\Phi_\pm\Bigr\|_{L^2(\rho\leq|x|\leq2\rho)}
   \leq C_\rho m+C\rho^{1/2}(2\rho)^J\lambda .
\end{equation}
The functions $\Phi_\pm$ lie in the finite-dimensional space of Laurent
polynomials with exponents from $-k$ to $J-1$. One integration by parts
shows that $\int_{\rho\leq|x|\leq2\rho}e^{4\pi icx}\Phi_+\overline{\Phi_-}\,dx$
is at most $C_{\rho,J}c^{-1}$ times the product of their $L^2$ norms
there. Hence for $c\geq c_0(\rho,J)$ each $\Phi_\pm$ separately obeys the
bound \eqref{eq:leakage-step3} with twice the right side. With
$x=\rho t$, the polynomial $t^k\Phi_\pm(\rho t)$ of degree less than
$J+k$ has the coefficient $M_j^\pm\rho^{-j-1}$ at $t^{k-j-1}$. The
coefficients of a polynomial $p$ of degree $d$ are at most $25^d\|p\|_{L^2(1,2)}$. Indeed, expand $p$ in the orthonormal
shifted Legendre basis $\sqrt{2j+1}P_j(2t-3)$, $j\leq d$. All roots of $P_j(2t-3)$ lie in $(1,2)$, so its coefficients alternate in
sign, and the sum of their absolute values is $|P_j(-5)|=P_j(5)\leq(5+\sqrt{24})^j<10^j$, by Laplace's integral
$P_j(x)=\pi^{-1}\int_0^\pi(x+\sqrt{x^2-1}\cos\theta)^j\,d\theta$, $x>1$. By the Cauchy--Schwarz inequality every coefficient of $p$
is at most $(\sum_{j\leq d}(2j+1)100^j)^{1/2}\|p\|_{L^2(1,2)}\leq(d+1)10^d\|p\|_{L^2(1,2)}\leq20^d\|p\|_{L^2(1,2)}$ for $d\geq1$; degree zero
is immediate. Hence
\[
 |M_j^\pm|\leq C_{\rho,J}m+C_k\,\rho\,(50\rho)^J\lambda ,
\]
where $C_k$ depends on $k$ only. Choose $\rho$ so small that
$A_2\rho^{1/2}\leq1/4$ and $50\rho\leq1/2$, then $J$ so large that the total
contribution of the terms $C_k\rho(50\rho)^J\lambda$ to $A_2\|r\|$ through
\eqref{eq:leakage-step2} is at most $\lambda/4$, and then $c_0$. Then
\eqref{eq:leakage-step1} reads $\lambda\leq Cm+\lambda/2$, which is
\eqref{eq:leakage}.
\end{proof}

\begin{remark}\label{rem:leakage}
Only the two bounds $\nu$ and $1-\nu$ on the two sides of the selection
are used, so the index threshold may be moved by a fixed multiple of
$\log\Lambda$. The weight may vanish to any order at the centre of the
window, although a selected function can have almost all its mass there:
for $c=64$ and $\kappa=3.8$ the odd function with the largest quotient of the two
sides of \eqref{eq:leakage}, normalized to leakage $1$, has weighted mass
$0.55$ and mass $2.5\cdot10^5$ inside the window, all but $0.00014$ of it
within $|x|<1/10$. The largest quotients are given in
Section~\ref{sec:numerics}. The proof applies to the
Hankel transforms $w\mapsto\int_0^\infty\sqrt{xy}J_\alpha(xy)w(x)dx$ of
every order $\alpha\geq-1/2$, of which the two parities are the orders
$\mp1/2$: with $u(x)=\sqrt xJ_\alpha(x)$ and $v(x)=\sqrt xJ_{\alpha+1}(x)$ the
kernel of the band projection is
$(x\,v(cx)u(cx')-x'u(cx)v(cx'))/(x^2-x'^2)$, at most $C/|x-x'|$; its far
field is a finite sum of $v(cx)x^{-2j-1}$ and $u(cx)x^{-2j-2}$; and for
large argument $u$ and $v$ are $\sqrt{2/\pi}$ times the cosine and the sine
of one phase. This is the form needed at a complex place and for
holomorphic newforms.
\end{remark}

\begin{remark}\label{rem:moebius}
The original manuscript used M\"obius inversion and
\citet[Lemma~3.9(ii), pp.~46--47]{mstt2023} to prove
$\|G_\Lambda^{-1}\|\ll_{\chi,B}c(\log c)^{-2B}$ for every fixed $B>0$.
Proposition~\ref{prop:gram-control} below supplies that complete operator
proof, including the fixed-character uniformity. This is the actual rate;
it is not a bound by a power of $\log c$ alone. The argument uses the
classical zero-free region through the cited lemma, without assuming RH
or GRH. Corollary~\ref{cor:gram-subpolynomial} gives the stronger consequence
of the now-proved critical-line theorem. The main cutoff proof retains
Theorem~\ref{thm:leakage} and Proposition~\ref{prop:theta-control}, which
supply its stated power rates without this arithmetic inverse.
\end{remark}

\begin{proposition}[Theta control]\label{prop:theta-control}
There are absolute constants $C$ and $c_0$ such that, for every primitive
character $\chi$ of conductor $q$, for $\Lambda^2/q\geq c_0$ and every $\psi$ in
$\operatorname{Ran}\Pi_\Lambda$, in the principal sector in
$\mathcal R_\Lambda^0$,
\begin{equation}\label{eq:theta-control}
 \|(1-P_\Lambda)W\psi\|\leq C\|E_\chi\psi\|,\qquad
 W\psi=B_R(P_\Lambda B_RP_\Lambda)^{-1}\psi .
\end{equation}
\end{proposition}
\begin{proof}
The function $E_\chi\psi$ belongs to $L^2(\R,dt)$ by
Lemma~\ref{lem:theta-identities} and vanishes for $t>L$; in the principal
sector this uses $I\psi=0$. Put
$F(s)=\int E_\chi\psi(t)e^{(s-1/2)t}dt$ for $\Re s\geq1/2$. By Plancherel,
for $\sigma>1/2$,
\[
 \int_\R|F(\sigma+i\tau)|^2\frac{d\tau}{2\pi}
   =\int|E_\chi\psi(t)|^2e^{(2\sigma-1)t}dt
   \leq\Lambda^{2\sigma-1}\|E_\chi\psi\|^2 .
\]
For $\Re s>1$ absolute convergence gives $F(s)=L(s,\chi)\mathcal M\psi(s)$,
and $|L(2+i\tau,\chi)|\geq\zeta(4)/\zeta(2)$. By Plancherel again
$\int|\mathcal M\psi(2+i\tau)|^2d\tau/(2\pi)=\int_0^\Lambda|\psi|^2u^3du$.
So
\[
 \Bigl(\frac{\zeta(4)}{\zeta(2)}\Bigr)^2
 \int_0^\Lambda|\psi(u)|^2\Bigl(\frac u\Lambda\Bigr)^3du
                  \leq\|E_\chi\psi\|^2 .
\]
The dilation $u=\Lambda x$ carries $P_\Lambda,B_R$ to $P,B$ with
$c=\Lambda R=\Lambda^2/q$, and the functions $W\psi$ to the space
$\mathcal N$ of Theorem~\ref{thm:leakage} with $\nu=1/4$, by
Lemma~\ref{lem:raw-estimates}; inside the window $W\psi=\psi$. The
theorem with $\kappa=3$ bounds $\|(1-P_\Lambda)W\psi\|^2$ by a constant
times the last integral.
\end{proof}

The following two statements retain the original arithmetic route and
record its strengthened consequence after the critical-line theorem.
They are supplementary to the leakage proof used below.

\begin{proposition}[The arithmetic inverse-Gram estimate]
\label{prop:gram-control}
Fix a primitive Dirichlet character $\chi$ of conductor $q$, and put
$R=\Lambda/q$ and $c=\Lambda R$. Let $G_\Lambda$ be the Gram matrix
of the theta images of a raw orthonormal basis of the selected space;
in the principal sector use the two-constraint space
$\mathcal R_\Lambda^0$. For every $B>0$ there are constants
$C_{\chi,B}$ and $c_{\chi,B}$ such that
\[
 \|G_\Lambda^{-1}\|\leq C_{\chi,B}c(\log c)^{-2B}
 \qquad(c\geq c_{\chi,B}).
\]
The constants are uniform in the raw vector and the choice of
orthonormal basis. The character is fixed; no assertion of uniformity
in growing conductor is made. The estimate uses the classical
zero-free-region input in \citet[Lemma~3.9(ii), pp.~46--47]{mstt2023},
but does not require RH or GRH.
\end{proposition}
\begin{proof}
We first recover a uniform amount of raw mass away from the origin.
Write $A=P_\Lambda B_RP_\Lambda$ on the selected space and set
$w=B_RA^{-1}\psi$. Lemma~\ref{lem:raw-estimates} gives
$P_\Lambda w=\psi$ and $\|w\|_2\leq2\|\psi\|_2$.
Fourier Cauchy--Schwarz on the band $[-R,R]$ therefore gives
\[
 \sup_u|w(u)|^2\leq C R\|\psi\|_2^2.
\]
Here and below the parity spaces have the positive-half-line norm,
which only changes the absolute constant. Choose an absolute $d>0$
small enough that $Cd\leq1/2$. With $a=d/R$ we obtain
\begin{equation}\label{eq:gram-raw-mass}
 \int_a^\Lambda|\psi(u)|^2\,du\geq\tfrac12\|\psi\|_2^2.
\end{equation}
The same conclusion holds on the principal constrained subspace.

For fixed $K\geq1$ and $B>0$, the cited arithmetic estimate implies
\begin{equation}\label{eq:gram-moebius-polynomial}
 \sup_{|\tau|\leq N^K}
 \left|\sum_{n\leq N}\frac{\mu(n)\chi(n)}{n^{1/2+i\tau}}\right|
 \leq C_{\chi,K,B}\sqrt N(\log N)^{-B}
\end{equation}
for sufficiently large $N$. To check the parameters, discard
$n\leq2\sqrt N$ at cost $O(N^{1/4})$ and partition the remaining
integers into dyadic intervals, allowing a shortened terminal
interval. On an interval contained in $[Y,2Y]$ with $Y\geq2\sqrt N$,
apply Lemma~3.9(ii) with its parameters $r=1$, $X=Y^{2K}$,
$\alpha=1/(2K)$, and $A=B$. Then $X^\alpha=Y$ and
$X\geq N^K$, while the fixed modulus satisfies $q\leq(\log X)^B$
for all sufficiently large $N$. The bound is
$C_{K,B}\sqrt Y(\log Y)^{-B}$. Since
$\log Y\geq\tfrac12\log N$ and the dyadic square roots sum to
$O(\sqrt N)$, summation proves \eqref{eq:gram-moebius-polynomial}.
Its trivial bound on the whole frequency line is $2\sqrt N$.

Put $N=\lceil\Lambda/a\rceil=\lceil c/d\rceil$,
$f=U\psi$, and $e=E_\chi\psi$. In every sector $e(t)=0$ for
$t>\log\Lambda$; in the principal sector this uses $I\psi=0$.
For $\log a\leq t\leq\log\Lambda$, finite M\"obius inversion gives
\begin{equation}\label{eq:gram-finite-inversion}
 f(t)=\sum_{n\leq N}\frac{\mu(n)\chi(n)}{\sqrt n}
                         e(t+\log n).
\end{equation}
Indeed the theta sum for each shifted argument is finite, and the
coefficient of $\sqrt{e^t}\,\psi(ke^t)$ is
$\chi(k)\sum_{n\mid k}\mu(n)$: every relevant divisor is at most
$k\leq\Lambda/e^t\leq N$. This is $1$ at $k=1$ and $0$ otherwise.
The identity holds almost everywhere and hence in local $L^2$;
no evaluation of an arbitrary $L^2$ representative is required.

Let $\mathcal B_N$ denote the finite translation operator in
\eqref{eq:gram-finite-inversion}. Its Fourier multiplier, with the
paper's convention, is precisely the polynomial in
\eqref{eq:gram-moebius-polynomial}. Split at $|\tau|=N^{16}$.
The low-frequency bound with $K=16$, and the trivial high-frequency
bound, give
\begin{align*}
 \|\mathcal B_Ne\|_2
 &\leq C_{\chi,B}\sqrt N(\log N)^{-B}\|e\|_2
          +2\sqrt N\,N^{-1}\|e\|_{H^{1/16}}\\
 &\leq C_{\chi,B}\sqrt N(\log N)^{-B}\|e\|_2
          +C_\chi c^{-1/8}\|\psi\|_2.
\end{align*}
In the last line Lemmas~\ref{lem:raw-estimates} and
\ref{lem:theta-identities} give
$\|e\|_{H^{1/16}}\leq C_\chi(1+c)^{3/8}\|\psi\|_2$, and
$N\asymp c$. On the other hand,
\eqref{eq:gram-raw-mass} and \eqref{eq:gram-finite-inversion} imply
$\|\mathcal B_Ne\|_2\geq2^{-1/2}\|\psi\|_2$.
For sufficiently large $c$ absorb the term
$C_\chi c^{-1/8}\|\psi\|_2$ into this lower bound. Squaring yields
\[
 \|E_\chi\psi\|_2^2
 \geq C_{\chi,B}^{-1}c^{-1}(\log c)^{2B}\|\psi\|_2^2.
\]
Applying this to all linear combinations of a raw orthonormal
basis proves the asserted least-eigenvalue bound for $G_\Lambda$.
\end{proof}

\begin{corollary}[Subpolynomial conditioning of the arithmetic Gram matrix]
\label{cor:gram-subpolynomial}
For every fixed primitive Dirichlet character $\chi$ and every
$\varepsilon>0$, the same Gram matrices satisfy
\[
 \|G_\Lambda\|+\|G_\Lambda^{-1}\|
       \leq C_{\chi,\varepsilon}c^{\varepsilon}
\]
for sufficiently large $c$. Their condition numbers likewise satisfy
$\|G_\Lambda\|\,\|G_\Lambda^{-1}\|
 \leq C_{\chi,\varepsilon}c^\varepsilon$.
This is unconditional after the RH and Dirichlet GRH theorem of
\citet{alpoge2026}; all constants here are for a fixed character.
\end{corollary}
\begin{proof}
We use the classical fixed-character consequences of RH and Dirichlet
GRH: for every $\eta>0$,
\[
 |L(1/2+i\tau,\chi)|\ll_{\chi,\eta}(2+|\tau|)^\eta,
 \qquad
 |L(1/2+\delta+i\tau,\chi)^{-1}|
       \ll_{\chi,\delta,\eta}(2+|\tau|)^\eta
\]
for fixed $\delta>0$. The reciprocal estimate is the immediate
fixed-strip form of \citet[Theorem~1, equations~(4)--(6), and
Corollaries~1--2, pp.~2--3]{simonic2023}; the first follows by
its usual functional-equation and Phragm\'en--Lindel\"of passage
to the critical line. Both are fixed-character bounds; no uniform constant in $q$ is asserted.

It is enough to prove the norm bounds for $0<\varepsilon\leq1$.
For the upper bound apply the first estimate with
$\eta=\varepsilon/4<1/2$ and Lemma~\ref{lem:raw-estimates}:
\[
 \|E_\chi\psi\|_2^2
 \ll_{\chi,\varepsilon}\|U\psi\|_{H^{\varepsilon/4}}^2
 \ll_{\chi,\varepsilon}c^{\varepsilon/2}\|\psi\|_2^2.
\]
This is stronger than the required upper bound.

For the lower bound put $\delta=\varepsilon/4$,
$\eta=\varepsilon/8$, $f_\delta(t)=e^{\delta t}U\psi(t)$ and
$e_\delta(t)=e^{\delta t}E_\chi\psi(t)$.
The upper support property gives
$\|e_\delta\|_2\leq\Lambda^\delta\|E_\chi\psi\|_2$.
Mellin summation on the line $\Re s=1/2+\delta<1$ gives
\[
 \widehat e_\delta(\tau)
       =L(1/2+\delta+i\tau,\chi)\widehat f_\delta(\tau).
\]
The mass estimate \eqref{eq:gram-raw-mass}, with
$a=d/R=d\Lambda/c$, gives
\[
 \|f_\delta\|_2\geq2^{-1/2}d^\delta
                    \Lambda^\delta c^{-\delta}\|\psi\|_2.
\]
For $s=3/8$, the same sharp-endpoint estimate used in
Lemma~\ref{lem:raw-estimates} gives
\[
 \|f_\delta\|_{H^s}
       \leq C_\delta\Lambda^\delta(1+c)^s\|\psi\|_2.
\]
For clarity, on $t<\log\Lambda$ the derivative is the sum of
$(\delta+1/2)e^{\delta t}U\psi$ and
$e^{(\delta+3/2)t}w'(e^t)$, where $w$ is the band extension.
Its $L^2$ norm is at most
$C_\delta\Lambda^\delta(1+c)\|\psi\|_2$.
Its value tends to zero at $-\infty$, and
$|f_\delta(\log\Lambda-)|^2\leq2\|f_\delta\|_2
\|f_\delta'\|_2$. Splitting the Fourier transform at $1+c$
therefore proves the displayed fractional estimate exactly as in
that lemma.

Now split the Fourier norm of $f_\delta$ at $|\tau|=c^2$.
The reciprocal bound on the lower frequencies and the preceding
Sobolev bound on the higher ones imply
\[
 \|f_\delta\|_2
 \leq C_{\chi,\varepsilon}c^{2\eta}\Lambda^\delta
                    \|E_\chi\psi\|_2
       +C_\delta\Lambda^\delta c^{-3/8}\|\psi\|_2.
\]
Since $\delta\leq1/4<3/8$, the last term is absorbed into
$2^{-1/2}d^\delta\Lambda^\delta c^{-\delta}\|\psi\|_2$
for sufficiently large $c$. It follows that
\[
 \|E_\chi\psi\|_2^2
 \geq C_{\chi,\varepsilon}^{-1}
        c^{-2\delta-4\eta}\|\psi\|_2^2
 =C_{\chi,\varepsilon}^{-1}c^{-\varepsilon}\|\psi\|_2^2.
\]
This proves the inverse bound. Apply both norm bounds with
$\varepsilon/2$ in place of $\varepsilon$ to obtain the asserted
condition-number bound.
\end{proof}

\section{The unconditional lower bound from all zero jets}

This section identifies the measure which every subsequential cutoff limit
must dominate.  The argument supposes nothing about the location of the zeros.
We state its analytic inputs explicitly.

Let $\chi$ be a fixed primitive Dirichlet character of conductor $q$.
Put $R=\Lambda/q$, $c=\Lambda R$, and $L=\log\Lambda$.
The raw Hilbert space is the parity-$\chi(-1)$ subspace of
$L^2(\mathbb R,du)$, normalized by its positive-half-line norm.
Write $P$ for time restriction to $[-\Lambda,\Lambda]$ and $B$ for
Fourier restriction to $[-R,R]$, with Fourier phase $e^{-2\pi iu\xi}$.
The selected raw space is spanned by the time-supported prolate
eigenfunctions of $PBP$ with the prescribed parity and full indices
$n\leq4c$.  Its projection is $\Pi_\Lambda$.
For the principal character intersect this space with
$\ker I\cap\ker\operatorname{ev}_0$, where
$I\psi=\int_0^\infty\psi(u)\,du$.

The theta map into $\mathcal H=L^2(\mathbb R,dt)$ is
\[
 E_\chi\psi(t)=e^{t/2}\sum_{n\geq1}\chi(n)\psi(ne^t)
 \quad(\chi\ne1),
\]
and in the principal sector it has the additional term
$-I\psi\,e^{-t/2}$.
Choose a raw orthonormal basis of the selected space, let $E_\Lambda$
be its theta column operator, and put
\[
 G_\Lambda=E_\Lambda^*E_\Lambda,\qquad
 Z_\Lambda=E_\Lambda G_\Lambda^{-1/2},\qquad
 Q_\Lambda=Z_\Lambda Z_\Lambda^*,\qquad
 S_L=1_{[-L,L]}.
\]
The vectors $z_i=Z_\Lambda e_i$ are orthonormal in $\mathcal H$.
We use $\widehat f(\tau)=\int f(t)e^{i\tau t}\,dt$, with Plancherel
measure $d\tau/(2\pi)$, and $C_a=\mathcal F^{-1}a\mathcal F$.
Set $D_L=S_L-S_LQ_\Lambda S_L$.

The required analytic inputs are the following.
First, the selected concentration eigenvalues have a common positive
lower bound $\nu$ for large $\Lambda$, by Lemma~\ref{lem:raw-estimates}.
Second, Proposition~\ref{prop:theta-control} gives, for large $\Lambda$ and every
selected $\psi$,
\begin{equation}\label{eq:alljet-gram-input}
 \|(1-P)W\psi\|\leq C\|E_\chi\psi\|,\qquad W\psi=B(PBP)^{-1}\psi.
\end{equation}
Third, Lemma~\ref{lem:theta-identities} gives the lower support gap for band
vectors, and Mellin summation gives
\[
 \int_{\mathbb R}E_\chi\psi(t)e^{(s-1/2)t}\,dt
 =L(s,\chi)\int_0^\infty\psi(u)u^{s-1}\,du
 \quad(0<\Re s<1),
\]
with the principal mean subtraction and constraints just stated.
The displayed integrals and their derivatives converge for each selected
vector.  Finally, when replacing the positive contraction by the
uncompressed projection, one uses
\begin{equation}\label{eq:alljet-trace-input}
 \operatorname{Tr}\bigl((Q_\Lambda-S_LQ_\Lambda S_L)V(h)\bigr)=o(1)
 \qquad(h\in C_c^\infty(\mathbb R)).
\end{equation}
Here $V(h)$ is logarithmic convolution; Section~\ref{sec:trace-transfer}
proves this last estimate. These are separate inputs;
the lower bound below only needs the first three until its last sentence.

\begin{theorem}\label{thm:allzero-lower}
Assume the analytic inputs above, with no hypothesis on zero location.
For a nontrivial zero $\rho=\beta+i\gamma$ write
$\alpha=\beta-1/2$ and let $m_\rho$ be its multiplicity.
Define the positive measure
\[
 d\mathfrak b_\chi(\tau)=
 \sum_{\alpha=0}m_\rho\,\delta_\gamma(d\tau)
 +\sum_{\alpha\ne0}m_\rho
 \frac{|\alpha|\,d\tau}{\pi((\tau-\gamma)^2+\alpha^2)}.
\]
The second sum is locally finite as a measure and is integrable against
every Schwartz function.  For every $a\in\mathcal S(\mathbb R)$,
\begin{equation}\label{eq:allzero-lower}
 \liminf_{\Lambda\to\infty}\operatorname{Tr}(D_LC_aC_a^*)
 \geq\int_{\mathbb R}|a(\tau)|^2\,d\mathfrak b_\chi(\tau).
\end{equation}
In particular every locally finite vague limit of the positive defect
measures dominates $\mathfrak b_\chi$.
If \eqref{eq:alljet-trace-input} also holds, the same inequality holds
for the corresponding uncompressed renormalized trace on convolution
squares of compactly supported smooth logarithmic functions.
\end{theorem}

\begin{proof}
Fix a zero $s_0=\beta+i\gamma$, and an integer $0\leq j<m_{s_0}$.
The lower theta-tail functional is
\[
 \ell_{s_0,j,\Lambda}(\psi)=
 \int_{-\infty}^{-L}E_\chi\psi(t)
 e^{(s_0-1/2)t}(t+L)^j\,dt.
\]
In a nonprincipal sector its raw kernel is
\[
 H_{s_0,j,\Lambda}(u)=
 u^{s_0-1}\sum_{n>\Lambda u}\chi(n)n^{-s_0}
                 \bigl(\log(\Lambda u/n)\bigr)^j.
\]
For $u<\Lambda^{-1}$ the zero and its first $j$ derivatives make this
kernel vanish.  For $u\geq\Lambda^{-1}$, bounded partial sums of
$\chi$ and one Abel summation give
\begin{equation}\label{eq:offaxis-tail-kernel}
 |H_{s_0,j,\Lambda}(u)|\leq C_{s_0,j,\chi}\Lambda^{-\beta}u^{-1}.
\end{equation}
Indeed the integral of the absolute derivative of
$v^{-s_0}(\log(\Lambda u/v))^j$ for $v>\Lambda u$ is
$O((\Lambda u)^{-\beta})$, and the endpoint has the same size.
The kernel calculation is justified first with a positive lower
cutoff on $e^t$; Abel summation bounds the omitted contribution by
$O(\varepsilon^\beta(1+|\log\varepsilon|)^{j+1})$ for a bounded
compact raw vector.  This tends to zero because $\beta>0$.

For the principal character the regularized kernel is instead
\[
 \left.(\partial_s+L)^j
 \left[u^{s-1}\left(\zeta(s)-\sum_{n\leq\Lambda u}n^{-s}\right)
             +\frac{\Lambda^{1-s}}{1-s}\right]\right|_{s=s_0}.
\]
Euler summation with the bounded discrepancy $\lfloor v\rfloor-v$
proves \eqref{eq:offaxis-tail-kernel} on $u\geq\Lambda^{-1}$.
On the remaining interval it is $O(\Lambda^{1-\beta})$.
Thus in both cases the functional is bounded on raw $L^2$ and
\[
 \|\ell_{s_0,j,\Lambda}(1-P)\|^2
                  \leq C_{s_0,j,\chi}\Lambda^{-2\beta-1}.
\]
The band support identity annihilates this functional on the band
range.  In the principal case the band extension must have value
zero at the origin.  For a constrained selected vector $\psi$, the
extension $w=W\psi$ satisfies $Pw=\psi$, hence $w(0)=0$.
Consequently, in either character type,
$\ell_{s_0,j,\Lambda}(\psi)=-\ell_{s_0,j,\Lambda}((1-P)W\psi)$, and
\eqref{eq:alljet-gram-input} gives
\[
 |\ell_{s_0,j,\Lambda}(\psi)|
   \leq C_{s_0,j,\chi}\Lambda^{-\beta-1/2}\|(1-P)W\psi\|
   \leq C_{s_0,j,\chi}'\Lambda^{-\beta-1/2}\|E_\chi\psi\|.
\]
The left side is the functional $\ell(z)=\int_{-\infty}^{-L}z(t)
e^{(s_0-1/2)t}(t+L)^jdt$ at $z=E_\chi\psi$, and the vectors $z_i$ are an
orthonormal basis of the theta image. So
\begin{equation}\label{eq:offaxis-tail-normalized}
 \sum_i|\ell(z_i)|^2
 \leq C_{s_0,j,\chi}\Lambda^{-2\beta-1}.
\end{equation}

The full differentiated Mellin integral at $s_0$ vanishes.
The upper target tail is zero, including in the constrained principal
sector.  Therefore each window integral is the negative of its lower
tail.  For $\alpha<0$ use the window vectors
\[
 v_{s_0,j,L}(t)=1_{[-L,L]}(t)
            e^{(\alpha-i\gamma)(t+L)}(t+L)^j.
\]
In this normalization the factor $\Lambda^{\alpha}$ appears, so
\eqref{eq:offaxis-tail-normalized} gives
$\|Q_\Lambda v_{s_0,j,L}\|^2=O(\Lambda^{2\alpha-2\beta-1})=O(\Lambda^{-2})$.
For $\alpha>0$ use
\[
 v_{s_0,j,L}(t)=1_{[-L,L]}(t)
            e^{(\alpha-i\gamma)(t-L)}(t-L)^j.
\]
Expanding $(t-L)^j=((t+L)-2L)^j$ gives
\[
 \|Q_\Lambda v_{s_0,j,L}\|^2
                  =O(\Lambda^{-4\alpha-2}L^{2j})=o(1).
\]
At $\alpha=0$ use the normalized vectors
\[
 v_{\gamma,j,L}(t)=1_{[-L,L]}(t)e^{-i\gamma t}
       \frac{((t+L)/(2L))^j}{\sqrt{2L}}.
\]
Equation \eqref{eq:offaxis-tail-normalized} again shows that their
$Q_\Lambda$-projections tend to zero, with squared norm $O(\Lambda^{-2}L^{-1})$.

Keep an arbitrary finite packet of zeros, including all their jets.
After translation of the upper endpoint to zero, the positive-$\alpha$
vectors converge in $L^2$ to
$1_{t\leq0}e^{(\alpha-i\gamma)t}t^j$.
The negative-$\alpha$ vectors converge similarly at the lower endpoint
to $1_{t\geq0}e^{(\alpha-i\gamma)t}t^j$.
Each finite endpoint Gram matrix is positive definite: a finite
exponential polynomial vanishing on an interval is identically zero,
and distinct exponents with their derivative orders are linearly
independent.  Opposite endpoints are asymptotically orthogonal.
Each endpoint packet has inner products $O(L^{-1/2})$ with a
critical-line packet, because the latter has bounded normalized
polynomial amplitude while an endpoint packet has an integrable
exponential envelope.
The critical-line Gram blocks converge to their nonsingular Hilbert
matrices, and distinct critical ordinates decouple by integration by
parts.  Thus the full finite Gram matrix has an invertible limit.
It follows that the orthogonal projection $P_{F,L}$ onto the finite
packet satisfies
\[
                    \|Q_\Lambda P_{F,L}\|_2=o(1).
\]

Since $0\leq D_L\leq S_L$, for every unit vector $u$ in the packet
\[
 \|(D_L^{1/2}-1)u\|^2
      \leq\langle u,(1-D_L)u\rangle=\|Q_\Lambda u\|^2.
\]
Applying the finite Bessel inequality to
$C_a^*D_L^{1/2}$ gives
\[
 \liminf\operatorname{Tr}(D_LC_aC_a^*)
 \geq\lim\operatorname{Tr}(P_{F,L}C_aC_a^*).
\]
The critical-line blocks contribute $m_\rho|a(\gamma)|^2$:
translation changes their slowly varying normalized polynomials by
$o(1)$, so $C_a^*$ acts asymptotically by the scalar
$\overline{a(\gamma)}$.
The endpoint blocks are finite Hardy model spaces.  An elementary
Malmquist orthonormal basis for a packet of upper-endpoint exponents
has Fourier transforms
\[
 \frac{\sqrt{2\alpha_j}}{\alpha_j+i(\tau-\gamma_j)}
 \prod_{k<j}\frac{\tau-\gamma_k+i\alpha_k}
                     {\tau-\gamma_k-i\alpha_k},
 \qquad\alpha_j>0,
\]
with each exponent repeated according to multiplicity.
The successive factors have modulus one on the real line.
Orthogonality follows by closing the rational inner-product integral
in the half-plane containing no pole after cancellation; completeness
follows from partial fractions and the dimension of the packet.
Reflection gives the lower-endpoint basis.
Their squared Fourier norms therefore sum to the Poisson kernels
in the statement, with multiplicity.  This proves the finite-packet
version of \eqref{eq:allzero-lower}.

To pass to all zeros, take increasing finite packets and use monotone
convergence.  This passage does not require a uniform Gram estimate
in the packet size.  For any Schwartz function $b$ and $0<a\leq1/2$,
split the Poisson integral at $|\tau-\gamma|=|\gamma|/2$ to obtain
\[
 \int P_a(\tau-\gamma)|b(\tau)|\,d\tau
                         \leq C_b(1+|\gamma|)^{-2}.
\]
The usual zero count $N_\chi(T)=O_\chi(T\log(2+T))$ makes the
right side summable over the zeros.  The critical-line part is
summable as well.  Compactly supported squared tests imply the
asserted domination for any vague subsequential limit.
Finally \eqref{eq:alljet-trace-input} transfers the inequality to
the uncompressed trace on the specified tests.
\end{proof}

\paragraph{What this proves.}
The result identifies the full unavoidable lower measure, including
the off-line zeros and every multiplicity.  It does not prove that
the defect measures are locally bounded, that they converge, or
that no extra positive measure remains.  Those are upper-bound
questions.

\begin{proposition}[A moving critical zero]\label{prop:movingzero}
Write $z=1/2+i\gamma$, $T=2+|\gamma|$, $L=\log\Lambda$.
For every primitive character of conductor $q$, every zero $z$ of
multiplicity greater than $j$, and $\Lambda^2\ge4qT$, one has
\[
 \left\|Q_{\chi,\Lambda}(t/L)^j e_{\gamma,L}\right\|^2
 \ll_j \frac{q\log^2(2q)}{\Lambda^2L}.
\]
Here the prolate selection is the one in Section~\ref{sec:introduction};
one may also use any fixed concentration threshold in $(0,1)$, with
a constant depending on it. The estimate assumes no zero-spacing
condition or location theorem for other zeros.
\end{proposition}
\begin{proof}
First take $c=\Lambda^2/q$ above the constant in
Proposition~\ref{prop:theta-control}. For a fixed concentration
threshold $\eta$, Theorem~\ref{thm:leakage} applies with
$\nu=\min(\eta,1-\eta)$, giving the same theta control.
For $x\ge4qT$ define
\[
 U_s(x)=L(s,\chi)-\sum_{n\le x}\chi(n)n^{-s}
               +1_{q=1}x^{1-s}/(1-s).
\]
For $0\le k\le j$ we claim
\[
 |\partial_s^k U_z(x)|\ll_j
 \sqrt q\log(2q)\,x^{-1/2}(1+\log x)^k .
\]
For $q>1$ the primitive Gauss expansion has at most $q-1$
nonconstant additive harmonics, each of amplitude at most $q^{-1/2}$.
In harmonic $h$, $1\le h<q$, the successive increments of
$hn/q-\gamma\log n/(2\pi)$ are monotone and lie between
$\lambda_h$ and $1-\lambda_h$, where
$\lambda_h=\min(h,q-h)/(2q)$. The partial sums of the corresponding
exponentials are $O(1/\lambda_h)$: telescope consecutive exponentials
after division by $1-e^{2\pi i\Delta}$, whose reciprocal has constant
real part and monotone imaginary part of total variation
$O(1/\lambda_h)$. Partial summation against
$n^{-1/2}(-\log n)^k$, whose endpoint value and total variation
are $O_j(x^{-1/2}(1+\log x)^k)$, and summation over $h$ prove the claim.
For $q=1$, Euler summation after removing the integral gives a boundary
term of this size and a multiple of
$s\int_x^\infty B_1(\{v\})v^{-s-1}dv$ with the bounded periodic
Bernoulli function. In harmonic $h\ne0$ integration by parts in
$2\pi hv-\gamma\log v$, whose derivative has modulus $\gg|h|$ and
monotone reciprocal, bounds the integral and its first $k$ differentiated
versions by $O_j(x^{-3/2}(1+\log x)^k/|h|)$. The Fourier coefficients
of $B_1$ are $O(1/|h|)$; apply bounded Fej\'er means and dominated
convergence. Since $|z|\le x$, the claim follows in this case too.

On the exterior raw interval $u>\Lambda$ the functional for the
window jet has kernel $L^{-j}\partial_s^j[u^{s-1}U_s(\Lambda u)]_{s=z}$
up to sign, before the plane wave normalization. This is the
differentiated window-tail identity in Theorem~\ref{thm:allzero-lower},
using the zero of order greater than $j$. The coordinate $x=\Lambda u$
gives squared norm at most a constant times
\[
 q\log^2(2q)\int_{\Lambda^2}^\infty
       \left(1+\frac{1+\log x}{L}\right)^{2j}\frac{dx}{x^2}
       \ll_j q\log^2(2q)\Lambda^{-2}.
\]
Indeed $x=\Lambda^2e^v$ leaves an exponentially integrable polynomial.
The functional annihilates the band extension by theta--Poisson; its
upper target tail vanishes by time support. In the principal sector
these steps use $\psi(0)=I\psi=0$. It therefore acts only on
$(1-P_\Lambda)W\psi$, whose norm is
$O(\|E_\chi\psi\|)$ uniformly by Proposition~\ref{prop:theta-control}.
Dividing by $\sqrt{2L}$ and taking the squared dual norm on the
theta image proves the estimate without a Gram inversion. If
$8\le c\le c_0$ then $q\asymp\Lambda^2$, so the asserted bound
also follows, after enlarging the constant, from the unit norm
bound for the projection and $|t/L|\le1$.
\end{proof}

\section{An endpoint criterion for local equality}

The following Hilbert-space argument explains how the off-line zero
spaces replace full half-line density in the cutoff computation.
It requires qualitative approximation at each fixed frequency window,
and makes no assertion uniform in the height of that window.

Let $\mathcal H=L^2(\mathbb R,dt)$, let
$(\tau_r f)(t)=f(t-r)$, and put
$\mathcal H_-=L^2(( -\infty,0])$ and
$\mathcal H_+=L^2([0,\infty))$.
Fix a bounded smooth compactly supported multiplier $a$, and write
$A_L=1_{[-L,L]}C_a$.  Let $Q_L$ be orthogonal projections.
For each sign choose a closed subspace
$M_+\subset\mathcal H_-$ and $M_-\subset\mathcal H_+$, and let
$K_+=\mathcal H_-\ominus M_+$ and
$K_-=\mathcal H_+\ominus M_-$.
The subscripts indicate the physical endpoint, not the sign of the
half-line.  Denote their orthogonal projections by $P_{K_\pm}$.

\begin{theorem}\label{thm:endpoint-local-criterion}
Suppose that the following conditions hold.

\begin{enumerate}
\item There are finite-rank orthogonal input projections $P_L$ such that
$\tau_{-L}P_L\tau_L$ and $\tau_LP_L\tau_{-L}$ converge strongly to zero,
and
\[
 \|(1-Q_L)A_LP_L\|_2^2\longrightarrow\sigma_a.
\]
\item There are fixed Hilbert--Schmidt operators $B_+,B_-$ whose ranges
lie respectively in $\mathcal H_-,\mathcal H_+$, operators $F_L$, and
Hilbert--Schmidt errors $r_L\to0$, such that
\begin{equation}\label{eq:endpoint-decomposition}
 A_L(1-P_L)=F_L+\tau_LB_+\tau_{-L}
                  +\tau_{-L}B_-\tau_L+r_L,
\end{equation}
with $\|(1-Q_L)F_L\|_2\to0$ and
$\|F_L\|_2\leq C(1+L)^d$ for some fixed $d$.
\item For every $v\in M_+$ and $v\in M_-$, respectively,
\[
 \|(1-Q_L)\tau_Lv\|\to0,\qquad
 \|(1-Q_L)\tau_{-L}v\|\to0.
\]
There are dense increasing unions of finite-dimensional subspaces
$K_{+,n}\subset K_+$ and $K_{-,n}\subset K_-$ for which, for every
fixed $n$ and every $N>0$,
\[
 \|Q_L\tau_LP_{K_{+,n}}\|=O_{n,N}(L^{-N}),\qquad
 \|Q_L\tau_{-L}P_{K_{-,n}}\|=O_{n,N}(L^{-N}).
\]
\item $P_{K_+}C_a$ and $P_{K_-}C_a$ are Hilbert--Schmidt.
\end{enumerate}
Then
\begin{equation}\label{eq:endpoint-local-conclusion}
 \lim_{L\to\infty}\|(1-Q_L)A_L\|_2^2
 =\sigma_a+\|P_{K_+}C_a\|_2^2+\|P_{K_-}C_a\|_2^2.
\end{equation}
\end{theorem}

\begin{proof}
Contractivity and density extend the stated convergence on finite
$K_{\pm,n}$ to every fixed vector in $K_\pm$.  Combining it with the
approximation on $M_\pm$ shows, on each corresponding half-line,
\[
 \tau_{-L}(1-Q_L)\tau_L\longrightarrow P_{K_+},\qquad
 \tau_L(1-Q_L)\tau_{-L}\longrightarrow P_{K_-}
\]
strongly.  Composition on the right by a fixed Hilbert--Schmidt
operator upgrades this to Hilbert--Schmidt convergence.  Indeed
first approximate that operator by a finite-rank operator and use
the uniform bound on the operators on the left.
Applying this observation to \eqref{eq:endpoint-decomposition} gives
\begin{equation}\label{eq:endpoint-residual}
 (1-Q_L)A_L(1-P_L)
 =\tau_LP_{K_+}B_+\tau_{-L}
  +\tau_{-L}P_{K_-}B_-\tau_L+o_{\mathcal S_2}(1).
\end{equation}

We next determine the two projected boundary operators; a bound on
their norms alone would not identify the limit.
Fix $n$ and translate \eqref{eq:endpoint-decomposition} to the upper
endpoint.  Apply $P_{K_{+,n}}$ on the left.  The bulk term tends to
zero in Hilbert--Schmidt norm, because
\[
 \begin{split}
 \|P_{K_{+,n}}\tau_{-L}F_L\tau_L\|_2
 &\leq\|Q_L\tau_LP_{K_{+,n}}\|\,\|F_L\|_2
          +\|(1-Q_L)F_L\|_2\longrightarrow0.
 \end{split}
\]
Choose $N>d$ in the finite-packet estimate for the first term.
The opposite boundary also vanishes after this finite output
projection.  To see this, choose an orthonormal basis $w_1,\ldots,w_m$
of $K_{+,n}$.  Its squared Hilbert--Schmidt norm is
\[
 \sum_{j=1}^m\|B_-^*\tau_{2L}w_j\|^2\longrightarrow0.
\]
Translations of a fixed $L^2$ vector converge weakly to zero, and
$B_-^*$ is compact.  The right input translation does not change
this norm.

The translated left side, after the finite output projection,
converges to $P_{K_{+,n}}C_a$ in Hilbert--Schmidt norm.
Indeed, put $S_L^+=1_{[-2L,0]}$ and $P_L^+=\tau_{-L}P_L\tau_L$.
The translated operator is $S_L^+C_a(1-P_L^+)$, whose adjoint is
$(1-P_L^+)C_a^*S_L^+$. For $w\in K_{+,n}\subset\mathcal H_-$,
$S_L^+w\to w$ and
\[
 P_L^+C_a^*S_L^+w
 =P_L^+C_a^*(S_L^+w-w)+P_L^+C_a^*w\longrightarrow0.
\]
The first term tends to zero by boundedness, and the second by strong
convergence on the fixed vector $C_a^*w$. Thus the adjoint tends to
$C_a^*$ on each vector of the finite output space. Summing over an
orthonormal basis gives the asserted Hilbert--Schmidt convergence.
We conclude that
\[
                 P_{K_{+,n}}B_+=P_{K_{+,n}}C_a.
\]
Letting $n\to\infty$ gives
$P_{K_+}B_+=P_{K_+}C_a$. The limit in $L$ has been taken for each
fixed packet before this exhaustion; no bound uniform in the packet
is being used. Strong convergence of the model projections
and the Hilbert--Schmidt hypothesis justify the passage in that
ideal norm as well.  The lower-endpoint argument is identical.

The two terms on the right of \eqref{eq:endpoint-residual} become
orthogonal in Hilbert--Schmidt inner product as $L\to\infty$.
For a direct proof, truncate the output of each fixed
Hilbert--Schmidt operator to a bounded interval.  Their translated
output intervals are disjoint for sufficiently large $L$.
The discarded Hilbert--Schmidt norms tend to zero uniformly in the
translations, which proves the assertion by Cauchy--Schwarz.
It follows that
\[
 \|(1-Q_L)A_L(1-P_L)\|_2^2\longrightarrow
       \|P_{K_+}C_a\|_2^2+\|P_{K_-}C_a\|_2^2.
\]
The input subspaces $P_L\mathcal H$ and $(1-P_L)\mathcal H$ are
orthogonal, so their squared Hilbert--Schmidt norms add exactly.
Adding the limit in condition 1 proves the theorem.
\end{proof}

\begin{lemma}[The critical window packet]
\label{lem:critical-window-packet}
Let $P_{0,L}$ project onto the fixed finite family of jets
\[
 v_{\gamma,j,L}(t)=(2L)^{-1/2}1_{[-L,L]}(t)e^{-i\gamma t}
              \left(\frac{t+L}{2L}\right)^j,
       \qquad 0\leq j<m_\gamma.
\]
For every $a\in C_c^\infty(\R)$,
$\|(C_a-a(\gamma))v_{\gamma,j,L}\|^2=O_{a,j}(L^{-1})$.
The projections $\tau_{\mp L}P_{0,L}\tau_{\pm L}$ tend strongly
to zero. If $\|Q_LP_{0,L}\|\to0$, then
\[
 \|(1-Q_L)S_LC_aP_{0,L}\|_2^2
                    \longrightarrow\sum_\gamma m_\gamma|a(\gamma)|^2.
\]
\end{lemma}
\begin{proof}
For $f_j(x)=1_{[0,1]}(x)x^j$, Fourier scaling gives
\[
 \widehat v_{\gamma,j,L}(\tau)
 =\sqrt{2L}\,e^{-iL(\tau-\gamma)}
                         \widehat f_j(2L(\tau-\gamma)).
\]
One integration by parts bounds $|\widehat f_j(\xi)|$ by
$C_j(1+|\xi|)^{-1}$. Boundedness and Lipschitz continuity of $a$
therefore give
\begin{align*}
 \|(C_a-a(\gamma))v_{\gamma,j,L}\|^2
 &=\int\left|a\left(\gamma+\frac\xi{2L}\right)-a(\gamma)\right|^2
                  |\widehat f_j(\xi)|^2\frac{d\xi}{2\pi}\\
 &\leq C\int\frac{\min(1,\xi^2/L^2)}{1+\xi^2}d\xi
 =O(L^{-1}).
\end{align*}
Let $V_L$ be the finite column operator of these jets and
$G_L=V_L^*V_L$. Its same-ordinate block is exactly
$(1/(j+k+1))_{j,k}$; distinct-ordinate entries are $O(L^{-1})$
by integration by parts. Thus $G_L$ tends to a positive definite
block diagonal matrix $G_\infty$ and its inverse stays bounded.
If $D_a$ is the diagonal matrix with $a(\gamma)$ repeated
$m_\gamma$ times, the preceding estimate and $S_LV_L=V_L$ give
\[
 (1-Q_L)S_LC_aV_L=V_LD_a+o_{\mathcal S_2}(1).
\]
Since $V_LG_L^{-1/2}$ is an orthonormal column, the desired squared
norm is
\[
 \Tr(G_L^{-1/2}D_a^*G_LD_aG_L^{-1/2})+o(1)
             \longrightarrow\sum_\gamma m_\gamma|a(\gamma)|^2.
\]
Here $D_a$ is scalar on each block of $G_\infty$; no exact
commutation with the finite projection was used. Finally each
translated column has amplitude $O(L^{-1/2})$ on a fixed compact set.
The bounded inverse Gram matrix shows that its projection tends to
zero on every compactly supported $L^2$ vector. Density and
contractivity extend this to strong convergence on all of $L^2$.
\end{proof}

\paragraph{The arithmetic application.}
For a fixed compact frequency support, the input projection $P_L$
is the span of the finitely many critical-line zero jets in a
slightly larger interval.  Its scalar contribution is
$\sigma_a=\sum_{\Re\rho=1/2}m_\rho|a(\Im\rho)|^2$.
The finite-pole inverse of $a(\tau)/L(1/2+i\tau,\chi)$, with a fixed
boundary prescription at its real poles, has a Schwartz positive
tail and a finite exponential-polynomial negative tail plus a
Schwartz remainder.  This assertion concerns only its real poles;
zeros away from the real frequency axis do not require an RH
assumption here.  The real jet constraints cancel the polynomial
tail exactly.  Smooth raw time and frequency cutoffs then give
\eqref{eq:endpoint-decomposition}; the additional term
$S_LC_a(1-S_L)$ must be included among the endpoint operators.
Omitting this term would replace $P_KC_a$ by only one input-half-line
compression and give the wrong answer.

The bulk has polynomial growth in $L$: the finite-pole inverse has
that bound in every fixed logarithmic Sobolev norm, while smooth
time and band multipliers are uniformly bounded on these norms.
The interior prolate approximation gives its Hilbert--Schmidt
distance to the finite theta image tending to zero.
The finite-packet estimates in condition 3 are precisely the
off-line estimates in the preceding section, which decrease like a
power of $\Lambda=e^L$.

Burnol's half-line closure theorem identifies $M_+$ with a Hardy
space multiplied by the Blaschke product of the zeros to the right
of the critical line.  The lower space is obtained by the exact
theta--Fourier identity and the dual character.
His number-field proof fixes the standard finite local vectors and
varies smooth archimedean profiles with support in $(0,1)$, which
is the family required by the finite prolate approximation.
In the principal sector one must first justify the corresponding
two-constraint closure: profiles of the form
$\psi=(u\partial_u+1)\phi$, with $\phi\in C_c^\infty((0,1))$,
have zero mean and value, and Mellin multiplier
$(1-s)\zeta(s)\mathcal M\phi(s)$.
The pole at $s=1$ cancels and adds no inner zero.
The same inner-factor argument then gives the required closure,
provided its no-singular-factor and no-delay steps are carried out
for this family.

Finally, the model-space trace is the sum of its Poisson kernels,
with multiplicity.  The usual zero count makes it finite for
compact $a$.  Thus the theorem supplies local equality once these
explicit arithmetic facts have been verified.  It does not supply
a bound uniform in frequency height, and therefore alone does not
give the limit for all original compact norm tests.
Lemma~\ref{lem:local-halfline-closure} and
Theorem~\ref{thm:rational-local-limit} verify the closure and
compact-frequency approximation in the next section.

\section{The local prolate limit over the rational field}

This section proves the fixed-frequency comparison which connects the
Hardy model spaces to the finite arithmetic prolate images.
The analytic estimates needed from the cutoff are precisely the
concentration bound, theta control, and theta identities
listed before Theorem~\ref{thm:allzero-lower}, together with the
elementary critical-line bound
\begin{equation}\label{eq:local-theta-graph}
 \|E_\chi f\|_{L^2(dt)}\leq C_\chi\|f\|_{H_D^{5/16}}.
\end{equation}
Here $H_D^s$ denotes ordinary $H^s(\mathbb R)$ after the unitary
$(Uf)(t)=e^{t/2}f(e^t)$.  The closed theta map is its Mellin multiplier
$L(1/2+i\tau,\chi)$, corrected by the principal polar subtraction.
None of these inputs supposes anything about the location of the nontrivial zeros.
Write $(-1)^\epsilon=\chi(-1)$ and let $\mathcal F_\epsilon$
be the raw Fourier transform restricted to this parity space.
When importing the abstract endpoint notation, put
$Q_L=Q_{\chi,e^L}$.

\begin{lemma}\label{lem:local-prolate-interior}
Let $p\in C_c^\infty((-1,1))$ be even, equal to one near zero, and
$0\leq p\leq1$. Set
\[
 P^p=p(u/\Lambda),\qquad
 B^p=\mathcal F_\epsilon^{-1}p(\xi/R)\mathcal F_\epsilon.
\]
For every $A>0$ there is a constant, depending only on
$\chi,p,A$, such that
\[
 \|E_\chi(1-\Pi_\Lambda)P^pB^pP^p\|_{L^2(du)\to L^2(dt)}
                                    \leq C_{\chi,p,A}c^{-A}.
\]
In particular, if $T_L$ is a raw Hilbert--Schmidt column operator with
$\|T_L\|_2=O((1+L)^d)$, then for every fixed $A>0$,
\[
 \|E_\chi(1-\Pi_\Lambda)P^pB^pP^pT_L\|_2=O(c^{-A}).
\]
The same graph approximation holds for each fixed finite family of
smooth profiles supported strictly inside the unit raw time interval,
dilated to radius $\Lambda$, and for its Fourier-dual family dilated
to frequency radius $R$.
\end{lemma}

\begin{proof}
Choose $b<1$ containing the support of $p$.
Abbreviate $P=P_\Lambda$ and $B=B_R$.
The Fourier kernel of $P^p$ is
$\Lambda\widehat p(\Lambda(\xi-\eta))$.
Between $|\eta|\leq bR$ and $|\xi|>R$ its arguments are separated
by at least $(1-b)c$.  Schur's test and the Schwartz decay of
$\widehat p$ give a band-tail operator norm $O_N(c^{-N})$ for every N.
The time tail of $P^pB^pP^p$ is zero.
The spectral theorem for the prolate concentration operator, using a
fixed upper bound below one for the first omitted eigenvalue, gives
\[
 \|(1-\Pi_\Lambda)f\|^2
   \leq C\bigl(\|(1-P)f\|^2+\|(1-B)f\|^2\bigr).
\]
Thus the raw projection error has every polynomial rate, also after
summing squared column norms. All constants at this stage belong
to the raw operator estimate and are independent of the number
or choice of columns.

For $0<s<1/2$, the selected prolate vectors satisfy
$\|\Pi_\Lambda f\|_{H_D^s}\leq C_s(1+c)^s\|f\|$.
One proof differentiates the band extension in the time interval,
whose logarithmic derivative costs at most $C(1+c)$, then uses the
fractional Sobolev estimate for extension by zero across a single
endpoint.  That estimate follows by integrating by parts in the
Fourier transform and integrating its boundary term
$|\tau|^{2s-2}$, which is integrable exactly for $s<1/2$.
The smooth-cutoff vector has the same coarse bound, since its raw
band derivative costs at most $2\pi R$ and $u\leq\Lambda$ on its
time support.  Interpolating raw smallness with the $H_D^{3/8}$
bound gives smallness in $H_D^{5/16}$, and
\eqref{eq:local-theta-graph} proves the assertion.
For fixed profiles the complementary raw tail is Schwartz at the
scale c, and the same reasoning applies.  Raw Fourier transformation
reverses the logarithmic dilation generator and preserves its
Sobolev norms, giving the dual assertion.
\end{proof}

Here $H^2$ is the Hardy space on $\Re s>1/2$, with norm
\[
 \|F\|_{H^2}^2=\sup_{\sigma>1/2}
       \int_\R|F(\sigma+i\tau)|^2\frac{d\tau}{2\pi}<\infty.
\]
Boundary values on $s=1/2+i\tau$ identify it with the Fourier
transforms of $\mathcal H_-$. The inverse Fourier notation below
uses these boundary values.

\begin{lemma}\label{lem:local-halfline-closure}
In a nonprincipal sector the closure of theta images of smooth raw
profiles supported in $0<u<1$ is
$M_+=\mathcal F^{-1}(B_\chi H^2)$ inside $\mathcal H_-$, where
$B_\chi$ is the Blaschke product of the zeros of $L(s,\chi)$ in
$\Re s>1/2$.  The same assertion holds in the principal sector
when both raw mean and value at zero are required to vanish.
The Fourier-dual family has the reflected closure $M_-$ at the
opposite endpoint. Its complementary model space records the
left-half-strip zeros of the original character.
\end{lemma}

\begin{proof}
The nonprincipal statement is Burnol's closure theorem; its
number-field proof uses the fixed standard finite local vectors and
arbitrary smooth archimedean profiles supported in $(0,1)$.
It can also be seen directly by the invariant-subspace argument
which clarifies the principal condition.
The closed image is invariant under contractions of raw scale and
is supported in the target half-line.  The Beurling theorem identifies
it with an inner multiple of the half-line Hardy space.
For the nonprincipal family its Mellin transforms are
$L(s,\chi)\mathcal M\phi(s)$.
For the principal family take
$\psi=(u\partial_u+1)\phi$, where $\phi$ is smooth and compactly
supported in $(0,1)$.  Then $I\psi=\psi(0)=0$, and the transform is
$(1-s)\zeta(s)\mathcal M\phi(s)$.
At any prescribed point one may choose a sufficiently narrow bump
$\phi$ with nonzero Mellin transform.  Hence the common zeros in
the Hardy half-plane are exactly the indicated nontrivial zeros;
the principal factor is regular and nonzero at $s=1$ after pole
cancellation.  Each generator continues analytically across the
finite boundary line, so a common singular inner measure there is
impossible.  A common exponential inner factor would force all
target functions to vanish on a fixed interval immediately below
zero in logarithmic coordinates.  This is impossible: choose raw
profiles supported arbitrarily close to $u=1$; for $x>1/2$ their
theta sum has only its $n=1$ term.  In the principal case the
differentiated bump still has mean zero and is nonzero arbitrarily
close to that endpoint.  There is therefore no common delay.
This identifies the inner factor exactly.
The primitive theta--Fourier identity, with $R=\Lambda/q$, puts the
dual endpoint at $1/(qR)=\Lambda^{-1}$ and exchanges the character
with its conjugate.  The functional equation identifies its
right-hand zeros with the original left-hand zeros, with their
multiplicities.  Reflection proves the last assertion.
\end{proof}

\begin{theorem}\label{thm:rational-local-limit}
For each fixed
primitive Dirichlet character, including the constrained principal
sector, and every $a\in C_c^\infty(\mathbb R)$,
\[
 \lim_{\Lambda\to\infty}\operatorname{Tr}(D_LC_aC_a^*)
                   =\int |a(\tau)|^2\,d\mathfrak b_\chi(\tau).
\]
No hypothesis on the location or multiplicity of the zeros is used.
The positive defect measures consequently converge vaguely to
$\mathfrak b_\chi$.  This theorem by itself asserts no convergence
against noncompact frequency tests.
\end{theorem}

\begin{proof}
Choose a fixed compact interval whose interior contains
$\operatorname{supp}a$ and whose endpoints are not ordinates of
critical-line zeros.  Let $P_{0,L}$ project onto the finite span of
the window jets of the critical-line zeros in this interval, and set
$W_L=S_L-P_{0,L}$.  A pole outside the support of a has zero coefficient
and causes no difficulty.  Define the compactly supported distribution
\[
 b(\tau)=\frac{a(\tau)}{L(1/2+i\tau,\chi)}
\]
by prescribing $(\tau-\gamma-i0)^{-j}$ at each real pole.
Its inverse Fourier transform $\kappa$ is smooth.  At $+\infty$ it
and all its derivatives decrease faster than every power; at
$-\infty$ it is a finite exponential polynomial, of degree below
the corresponding zero multiplicities, plus a Schwartz remainder.
Indeed subtract each principal part with a compact smooth cutoff.
The remaining distribution is a smooth compactly supported function.
The inverse transform of a prescribed pole is a constant times
$1_{t<0}t^{j-1}e^{-i\gamma t}$; convolving with the Schwartz inverse
transform of its cutoff gives precisely those two tail descriptions.
Off-line zeros do not create real distributional poles and require
no modification of this argument.

Put $T_L=U^{-1}C_bW_L$.  The zero-jet conditions cancel every
exponential-polynomial term in the output tail below $-L$.
The other tail is Schwartz.  On the middle interval the kernel and
each fixed derivative have polynomial growth in L.
Integrating the squared kernel on these three regions proves
\[
 \|UT_L\|_{\mathcal S_2(\mathcal H,H^j)}=O_j((1+L)^{d_j})
 \quad(j\geq0),\qquad E_\chi T_L=C_aW_L.
\]
The last identity follows by cancellation of each distributional
pole in multiplication by the analytic L-factor and the closed
multiplier realization.

The ordinary raw Fourier transform has an equally useful expression.
Write $\epsilon\in\{0,1\}$ for the parity of $\chi$,
$\tau(\chi)=\sum_{a\bmod q}\chi(a)e^{2\pi ia/q}$, and
$(J_qf)(t)=f(-t-\log q)$. With the Fourier convention fixed above,
Poisson summation gives the exact identities
\[
 E_\chi=\frac{\tau(\chi)}{\sqrt q}J_qE_{\bar\chi}\mathcal F,
 \qquad
 E_\chi\mathcal F
   =\frac{(-1)^\epsilon\tau(\chi)}{\sqrt q}J_qE_{\bar\chi}.
\]
The second follows from the first and
$\mathcal F^2=(-1)^\epsilon$ on the parity space. Thus the
reflected inverse multiplier, with
$\kappa_{\bar\chi}=(-1)^\epsilon\tau(\bar\chi)/\sqrt q$, is
\[
 b^\#(\tau)=\kappa_{\bar\chi}q^{-i\tau}
                 \frac{a(-\tau)}{L(1/2+i\tau,\bar\chi)}.
\]
This is compactly supported as a distribution. Changing its real
pole prescriptions back to the negative-time prescriptions adds
only delta derivatives, which vanish on the reflected $W_L$.
Consequently $\mathcal FT_L$ has the same kernel description,
polynomial bounds, and one-sided Schwartz tail, with the fixed
translation $\log q$. No condition on off-line zeros enters here.

Use $P^p,B^p$ from Lemma~\ref{lem:local-prolate-interior}.
After moving the raw upper endpoint to zero and the input endpoint
to zero, $(1-P^p)T_L$ has, before the finite jet correction, kernel
\[
       (1-p(e^t))\kappa(t-s)1_{[-2L,0]}(s).
\]
Its output coordinate is bounded below by a fixed number, and its
input coordinate is nonpositive.  The positive Schwartz tail of
$\kappa$ therefore makes this kernel converge in Hilbert--Schmidt
norm, with any fixed output logarithmic derivative, to the same
kernel with $1_{(-\infty,0]}(s)$.
Ordinary raw derivatives insert factors $e^{-t}$, bounded on this
output support, so the same conclusion holds for them.
The finite jet correction tends to zero in these norms: each
normalized translated jet has size $O(L^{-1/2})$ times a fixed-degree
polynomial in $s/L$, and the quadrant kernel has all integrable
moments in s.  The Fourier-dual upper tail has the identical
convergence, with only the fixed translation $\log q$ in its kernel.

These derivative bounds also imply
\[
 \|(1-B^p)(1-P^p)T_L\|_{2,H_D^j}
 +\|(1-P^p)(1-B^p)T_L\|_{2,H_D^j}=O_{j,N}(c^{-N})
\]
for arbitrary fixed $j,N$.  For the first term, the rescaled
time-boundary kernel has every ordinary raw derivative bounded in
Hilbert--Schmidt norm, so its Fourier tail above frequency c has
every polynomial decay rate.  The dual argument gives the second.
Derivatives of the smooth logarithmic cutoffs remain uniformly
bounded, so the estimate also holds in the displayed graph norms.

In a nonprincipal sector, raw time support and the primitive Poisson
identity imply the exact decomposition
\[
 \begin{split}
 S_LE_\chi T_L-E_\chi P^pB^pP^pT_L
 ={}&S_LE_\chi(1-P^p)T_L
     +S_LE_\chi(1-B^p)P^pT_L\\
    &+1_{t\leq L}E_\chi(1-P^p)B^pP^pT_L.
 \end{split}
\]
For verification, expand the first raw time cutoff and then the
band cutoff.  The band image has no target component below $-L$,
whereas the final time-supported image has none above L; these
two support statements give exactly the last term.
The cross estimates permit replacing $P^pT_L$ by $T_L$ in the
second term and $B^pP^pT_L$ by $P^pT_L$ in the last, with
$o_{\mathcal S_2}(1)$ error after applying the theta map.
The first and last terms then have fixed translated upper-endpoint
Hilbert--Schmidt limits; the second has a lower-endpoint limit by
the theta--Fourier identity.  The far opposite target cutoff tends
strongly to the identity on each fixed Hilbert--Schmidt limit.

There is also the input contribution $S_LC_a(1-S_L)$.
Its kernel is Schwartz.  Splitting the input above L and below $-L$
gives two quadrant kernels, each converging after translation to a
fixed Hilbert--Schmidt operator on the appropriate half-line.
Combining these with the previous boundaries yields
\eqref{eq:endpoint-decomposition}, with input projection $P_{0,L}$
and bulk $F_L=E_\chi P^pB^pP^pT_L$.
The bulk has polynomial Hilbert--Schmidt norm because smooth raw
time and frequency multipliers are uniformly bounded on every
fixed logarithmic Sobolev space.  Its distance to the finite theta
image tends to zero by Lemma~\ref{lem:local-prolate-interior}.

The principal sector requires an explicit correction, which we now
describe.  Choose a smooth even $\beta$ supported in
$1/4<|u|<1/2$, with $I\beta=1$.  Put
\[
 b_{\Lambda,+}=D_\Lambda\beta,\qquad
 b_{\Lambda,-}=\tfrac12\mathcal F D_\Lambda\beta,
 \qquad (D_r f)(u)=r^{-1/2}f(u/r).
\]
For the normalized functionals $I/\sqrt\Lambda$ and
$\operatorname{ev}_0/\sqrt\Lambda$, this pair has identity
constraint matrix.  If $A_L=P^pB^pP^pT_L$, let
$r_+=I(A_L)/\sqrt\Lambda$, $r_-=A_L(0)/\sqrt\Lambda$, and
$A_L^0=A_L-b_{\Lambda,+}r_+-b_{\Lambda,-}r_-$.
Its two constraints vanish.
The upper polar tail of a raw time-supported vector is
$-I\psi\,e^{-t/2}$, and the lower tail of a band vector is
$-\psi(0)e^{t/2}/2$. To see the cancellation explicitly, write
$A=P^p$, $B=B^p$, $g=ABA T_L$, and $P_+=1_{t\leq L}$.
Let $R_0$ denote the three-term residual displayed above. Expansion gives
\[
 R_0=S_LE_1T_L+(P_+-S_L)E_1BAT_L-P_+E_1g,
\]
and hence
\[
 S_LE_1T_L-E_1g
 =R_0+Ig\,e^{-t/2}1_{t>L}
       +\tfrac12g(0)e^{t/2}1_{t<-L}.
\]
Here $(BAT_L)(0)=g(0)$ because the time multiplier equals one
near zero. The constraints of $b_{\Lambda,+}$ and
$b_{\Lambda,-}$ show that their upper and lower tails,
respectively, cancel precisely these two terms. Thus
$S_LE_1T_L-E_1A_L^0$ is $R_0$ plus
\[
 1_{t\leq L}E_1 b_{\Lambda,+}r_+
       +1_{t\geq-L}E_1 b_{\Lambda,-}r_-.
\]

Both rows have fixed translated $L^2$ limits.
For $r_+$, moving $B^p-1$ to the normalized smooth integration
test shows that it differs by every polynomially small raw error
from $\Lambda^{-1/2}I((P^p)^2T_L)$.
After scaling, this is integration of $\kappa(t-s)$ against
$e^{t/2}p(e^t)^2$, for $s\leq0$.
The weight has an exponential negative tail and bounded upper
support; the same quadrant argument proves the unprojected row's
weighted bounds and the projected row's unweighted $L^2$ convergence.
No uniform polynomial moment is asserted after input projection.
For $r_-$, evaluate the band convolution at
zero and use the dual kernel, with weight $e^{t/2}p(e^t)$.
The two output polar profiles are fixed after translation and lie
in $L^2$ on their indicated half-lines.  Hence the extra terms are
fixed Hilbert--Schmidt boundaries of exactly the required type.
The corrected bulk is approximated by the constrained selected
space as follows. The projection $\Pi_\Lambda$ here is the
unconstrained projection. Project its two correction profiles; their
normalized constraint matrix tends to the identity by the graph
approximation, the compact-support mean estimate, and the local
Sobolev estimate for value at zero, justified as follows. For the
projection error $F$, raw $L^2$ smallness has every polynomial
rate, while the ordinary derivative on $(-1,1)$ has polynomial
growth by the band extension. The inequality
\[
 |f(0)|^2\leq C\|f\|_{L^2(-1,1)}
 (\|f'\|_{L^2(-1,1)}+\|f\|_{L^2(-1,1)})
\]
and Cauchy--Schwarz over columns give the required smallness
of the evaluation row. No evaluation claim is made for a
fractional dilation Sobolev space alone. Subtract the two projected
profiles multiplied by the inverse constraint matrix.  This restores
both constraints exactly at a theta graph cost tending to zero.
Thus the same endpoint decomposition holds in the principal sector.

It remains to check the abstract endpoint hypotheses.
The critical jet Gram computation gives
$\|(1-Q_L)S_LC_aP_{0,L}\|_2^2\to\sigma_a$ and the translated
input projections tend strongly to zero.
Lemma~\ref{lem:local-halfline-closure} and the fixed-profile graph
approximation show that every vector in $M_\pm$ is approximated at
its endpoint by the finite theta images.
The finite off-line packet estimates of
Theorem~\ref{thm:allzero-lower} show that the complementary model
vectors are asymptotically annihilated by $Q_L$.
Those packet spans are dense in the Blaschke model spaces: finite
Blaschke products give their reproducing kernels with derivatives,
and the increasing products exhaust the model space.
The model traces of $C_aC_a^*$ are finite by the Poisson-kernel
summability already proved.  The endpoint criterion therefore gives
\[
 \sigma_a+\|P_{K_+}C_a\|_2^2+\|P_{K_-}C_a\|_2^2
                 =\int|a|^2\,d\mathfrak b_\chi.
\]
This proves the asserted local limit.  Polarization gives convergence
against smooth compact frequency tests.  A smooth squared test equal
to one on any given compact set bounds its masses uniformly; uniform
approximation by smooth tests then gives vague convergence.
\end{proof}

The same proof gives more than the limit of a trace.
\begin{theorem}[The defect as an operator]\label{thm:operator-form}
Let $a\in C_c^\infty(\R)$. Let $I$ be a compact interval with $\operatorname{supp}a$ in its interior whose endpoints are not
ordinates of zeros on the critical line, $P_{0,L}$ the projection onto the span of the window jets
$1_{[-L,L]}t^je^{-i\gamma t}$, $0\leq j<m_\gamma$, of the zeros $\frac12+i\gamma$ with $\gamma\in I$, and $K_+$, $K_-$ the orthogonal complements, in
$L^2(-\infty,0]$ and in $L^2[0,\infty)$, of the closures $M_+$, $M_-$ of the theta images at the upper and at the lower endpoint, as in the last proof; $(\tau_rf)(t)=f(t-r)$. Then
\begin{equation}\label{eq:operator-form}
 \bigl\|C_a^*\bigl(D_L-P_{0,L}-\tau_LP_{K_+}\tau_{-L}-\tau_{-L}P_{K_-}\tau_L\bigr)C_a\bigr\|_1\longrightarrow0 .
\end{equation}
All nontrivial zeros are on the critical line if and only if $\|C_a^*(D_L-P_{0,L})C_a\|_1\to0$ for every $a$. In that case, which is the
actual one by Alp\"oge's theorem, the eigenvalues of the trace class operators $C_a^*D_LC_a$, in decreasing order, converge to the
numbers $|a(\gamma)|^2$, each taken $m_\gamma$ times, followed by zeros.
\end{theorem}
\begin{proof}
Let $X$ consist of the zeros on the line with ordinate in $I$ and of finitely many zeros off the line, and let $P_X$ be the projection onto the span of
their window vectors as in Theorem~\ref{thm:allzero-lower}. By the proof of that theorem $\|Q_{\chi,\Lambda}P_X\|\to0$, hence
$\|D_LP_X-P_X\|\to0$, and
\[
 D_L=P_X+R_L+o(1),\qquad R_L=(1-P_X)D_L(1-P_X)\geq0,
\]
where the error has a rank at most $2\dim P_X$, so that it is small in trace norm too. By Theorem~\ref{thm:rational-local-limit} and
Theorem~\ref{thm:finite-packet}, applied to $|a|^2$,
\[
 \|C_a^*R_LC_a\|_1=\Tr(C_a^*R_LC_a)\longrightarrow\varepsilon(X):=\sum_{\rho\notin X}m_\rho\int|a|^2d\mu_{\alpha_\rho,\gamma_\rho}.
\]
The vectors of the zeros on the line, normalized, and those of the zeros to the right and to the left of it, moved to their ends of the window,
converge to independent families, and the inner products between vectors of different kinds tend to zero. So $P_X$ differs by
an operator of bounded rank and of norm tending to zero from
\[
 P_{0,L}+\tau_LP_{K_{+,X}}\tau_{-L}+\tau_{-L}P_{K_{-,X}}\tau_L ,
\]
where
$K_{\pm,X}\subset K_\pm$ are the finite model spaces. Moreover
$\|C_a^*(P_{K_\pm}-P_{K_{\pm,X}})C_a\|_1$ is the sum of the integrals in $\varepsilon(X)$ over the zeros off the line and not in $X$ on that side. Hence the limes superior of the left side of
\eqref{eq:operator-form} is at most $2\varepsilon(X)$, and $\varepsilon(X)\to0$ as $X$ grows; the zeros on the line outside $I$ contribute nothing to it.

If all zeros are on the line, $K_\pm=0$. Conversely, if $\|C_a^*(D_L-P_{0,L})C_a\|_1\to0$ for every $a$, the limits of the traces agree, and $\sum_{\alpha_\rho\ne0}m_\rho\int|a|^2d\mu_{\alpha_\rho,\gamma_\rho}=0$.
The normalized vectors $e_{\gamma,L}$, and an orthonormal basis of the jets of one zero, become orthonormal for different zeros, and $\|C_af-a(\gamma)f\|\to0$ for them, because their Fourier transforms concentrate at
$\gamma$. So the eigenvalues of $C_a^*P_{0,L}C_a$ converge as stated, and those of $C_a^*D_LC_a$ with them.
\end{proof}

\begin{corollary}[Absorption]\label{cor:absorption}
Let $e_{\tau,L}=(2L)^{-1/2}1_{[-L,L]}e^{-i\tau t}$ for $\tau\in\R$. If $\frac12+i\tau$ is a nontrivial zero of $L(s,\chi)$, then
$\|Q_{\chi,\Lambda}e_{\tau,L}\|^2=O(\Lambda^{-2}(\log\Lambda)^{-1})$, with a constant which depends on the zero. Otherwise $\|Q_{\chi,\Lambda}e_{\tau,L}\|\to1$.
If $m$ is the multiplicity of the zero $\frac12+i\gamma$ and $x\in\R$, then $\|Q_{\chi,\Lambda}e_{\gamma+x/L,L}\|^2\to1-\sum_{j<m}(2j+1)\,\mathrm j_j(x)^2$.
\end{corollary}
\begin{proof}
The proof of Theorem~\ref{thm:allzero-lower}, with $j=0$, gives
$|\int_{-L}^LE_\chi\psi(t)e^{i\gamma t}dt|\leq C\Lambda^{-1}\|E_\chi\psi\|$ for a zero $\frac12+i\gamma$ and all selected $\psi$, with the two constraints if $\chi=1$. As
$E_\chi\psi$ runs over the range of $Q_{\chi,\Lambda}$, this is the first statement. Let $\frac12+i\tau$ not be a zero, $a\in C_c^\infty(\R)$ with $0\leq a\leq1$ and $a=1$ on $[\tau-1,\tau+1]$. Then
$\|e_{\tau,L}-C_ae_{\tau,L}\|^2\leq\frac1{2\pi}\int_{|\sigma-\tau|\geq1}\frac{2\sin^2L(\sigma-\tau)}{L(\sigma-\tau)^2}d\sigma=O(L^{-1})$. By \eqref{eq:operator-form}
\[
 1-\|Q_{\chi,\Lambda}e_{\tau,L}\|^2=\langle D_Le_{\tau,L},e_{\tau,L}\rangle=\|P_{0,L}e_{\tau,L}\|^2+\|P_{K_+}C_a\tau_{-L}e_{\tau,L}\|^2+\|P_{K_-}C_a\tau_Le_{\tau,L}\|^2+o(1).
\]
The first term tends to zero, since the normalized jets of the finitely many zeros with ordinates $\gamma\in I$, $\gamma\ne\tau$, have inner products $O(L^{-1})$ with $e_{\tau,L}$. The vectors
$\tau_{\mp L}e_{\tau,L}$ tend weakly to zero, and $P_{K_\pm}C_a$ is Hilbert--Schmidt, hence compact; so the other two terms tend to zero as well.
For the last statement let $I$ contain $\gamma$ in its interior, $a=1$ near $\gamma$ and $\tau=\gamma+x/L$; the same three terms occur, and the last two tend to zero for the same reason. The jets of the other zeros in $I$ have inner products
$O(L^{-1})$ with $e_{\tau,L}$. In the variable $s=t/L$ an orthonormal basis of the jets of $\gamma$ is $(\frac{2j+1}{2L})^{1/2}P_j(s)e^{-i\gamma t}$, $0\leq j<m$, with the Legendre polynomials $P_j$; its inner products with
$e_{\tau,L}$ have the absolute values $\frac{(2j+1)^{1/2}}2\bigl|\int_{-1}^1P_j(s)e^{ixs}ds\bigr|=(2j+1)^{1/2}|\mathrm j_j(x)|$.
\end{proof}
\begin{corollary}[Area and width of an individual absorption line]\label{cor:actual-line}
Let $1/2+i\gamma$ be a zero of multiplicity $m$. Set
$p_L(\tau)=1-\|Q_{\chi,\Lambda}e_{\tau,L}\|^2$,
$F_L(x)=p_L(\gamma+x/L)$ and
$B_m(x)=\sum_{j<m}(2j+1)\mathrm j_j(x)^2$.
If $r_L\downarrow0$ and $Lr_L\to\infty$, then
\[
 \int_{\gamma-r_L}^{\gamma+r_L}p_L(\tau)\,d\tau
       =\frac{\pi}{L}(m+o(1)),\qquad
 \|1_{[-Lr_L,Lr_L]}F_L-B_m\|_{L^1(\R)}\to0 .
\]
For $Lr_L\to b<\infty$, the same integral multiplied by $L/\pi$
tends to $\pi^{-1}\int_{-b}^b B_m(x)\,dx$.
For every fixed integer $k\ge0$,
$\sup_{|x|\le Lr_L}|F_L^{(k)}(x)-B_m^{(k)}(x)|\to0$.
At a simple zero the full width at half the limiting peak height is
$2b_{1/2}/L+o(L^{-1})$, where $b_{1/2}\in(0,\pi)$ solves
$(\sin b/b)^2=1/2$. These statements also apply to the periodic
data of Theorem~\ref{thm:periodic}.
\end{corollary}
\begin{proof}
By \eqref{eq:intro-defect-measure},
$d\mu_{\chi,\Lambda}=(L/\pi)p_L(\tau)d\tau$.
The profile limit in Corollary~\ref{cor:absorption} and $0\le F_L\le1$
give the assertion for finite $b$ by dominated convergence.
Plancherel applied to $\sqrt{(2j+1)/2}\,P_j1_{[-1,1]}$ gives
$\int_\R(2j+1)\mathrm j_j(x)^2\,dx=\pi$.
For $Lr_L\to\infty$, exhaustion by finite $b$ bounds the lower
limit of the normalized mass by $m$. For the upper limit, enclose
the shrinking interval in $[\gamma-d,\gamma+d]$ and majorize its
indicator by compactly supported continuous functions. Vague
convergence and then $d\downarrow0$ bound the upper limit by the
atom at $\gamma$, namely $m$. The positive sum of the off-line
harmonic measures has no atom there. The trimmed $F_L$ thus converge
pointwise to $B_m$ and their integrals converge to its integral.
Integrating their minimum with $B_m$ proves the asserted $L^1$ convergence.

Use the inner product linear in its first argument. The entire extension
\[
 F_L(z)=\langle D_L e_{\gamma+z/L,L},e_{\gamma+\bar z/L,L}\rangle
\]
has $|F_L(z)|\le e^{2|\Im z|}$, by $\|D_L\|\le1$.
Normal families and the identity theorem upgrade its real pointwise
limit to uniform convergence on compact complex sets, including
all derivatives by Cauchy's formula. If $|x_L|\to\infty$ and
$|x_L|\le Lr_L$, every fixed real interval centered at $x_L$ lies
inside the window of radius $2Lr_L$ eventually. The $L^1$ assertion
on that larger window and integrability of $B_m$ imply that the mass
there tends to zero. Every normal limit of $F_L(x_L+z)$ is nonnegative
on the real line and has zero integral on each bounded real interval.
It vanishes identically. Hence all its derivatives tend locally to zero
as well. The derivatives of $B_m$ tend to zero at real infinity:
the Fourier integrals for $\mathrm j_j$ and their derivatives have
integrable compactly supported polynomial densities. Separating bounded
and escaping sequences proves the uniform derivative assertion
(the bounded-window case is already local uniform convergence).
For $m=1$ the sinc square decreases strictly on $(0,\pi)$, crosses
$1/2$ transversely and is at most $\pi^{-2}$ for $|x|\ge\pi$.
Uniform convergence and local uniform convergence of first derivatives
give precisely two half-height crossings in a window with $Lr_L\to\infty$.
Their scaled coordinates tend to $\pm b_{1/2}$. The periodic case uses
the same positive measure, fixed line profiles and locally finite limit.
\end{proof}

\begin{corollary}[The center of a multiple line]\label{cor:linecenter}
At a fixed critical zero $1/2+i\gamma$ of a primitive character,
put $\epsilon_L=\Lambda^{-1}/\sqrt L$ and let $m$ be its multiplicity.
For real $x_L\to0$ with $\epsilon_L=o(|x_L|^m)$,
\[
 \|Q_{\chi,\Lambda} e_{\gamma+x_L/L,L}\|^2
 \sim \frac{2m+1}{((2m+1)!!)^2}\,x_L^{2m}.
\]
\end{corollary}
\begin{proof}
Write $V_L(x)=Q_{\chi,\Lambda}e_{\gamma+x/L,L}$.
Its $j$th derivative on the real axis is obtained by inserting
$(-it/L)^j$ and has norm at most one. At zero these derivatives
have norm $O_{\gamma,j,\chi}(\epsilon_L)$ through order $m-1$,
by \eqref{eq:offaxis-tail-normalized} and changing the polynomial
basis from $(t+L)/(2L)$ to $t/L$. Expand the plane wave in the
orthonormal Legendre basis on $[-1,1]$. Parseval gives
$1-B_m(x)=\sum_{j\ge m}(2j+1)\mathrm j_j(x)^2$ on the real axis.
Its coefficient of degree $2m$ is
$c_m=(2m+1)/((2m+1)!!)^2$. Indeed the projection of the Taylor
series of $e^{-ixs}$ perpendicular to the polynomials of degree
less than $m$ starts in degree $m$, with only its Legendre component
of degree $m$ at that order, and
$\mathrm j_m(x)=x^m/(2m+1)!!+O(x^{m+2})$ by the Legendre
integral and Rodrigues' formula. By Corollary~\ref{cor:actual-line}
the $2m$th derivative of $\|V_L(x)\|^2$ at zero tends to
$(2m)!c_m$. In its Leibniz expansion all terms except the middle
one contain a derivative of order less than $m$ and tend to zero.
Thus $\|V_L^{(m)}(0)/m!\|^2\to c_m$. Taylor's formula in the
Hilbert space gives
$V_L(x)=x^m V_L^{(m)}(0)/m!+O(\epsilon_L+|x|^{m+1})$ in norm for
$|x|\le1$, which proves the equivalent.
\end{proof}

\begin{corollary}[The zeros as limits of eigenvalues]\label{cor:eigenvalues}
Let $0<a<b$ not be ordinates of zeros of $L(s,\chi)$, and let $C$ be the Fourier multiplier by the function which is $\tau$ on $[a,b]$ and $0$ elsewhere, the generator of the scaling restricted
to the frequencies in $[a,b]$. The eigenvalues of the positive trace class operators $D_L^{1/2}CD_L^{1/2}$, in decreasing order, converge to the ordinates $\gamma\in[a,b]$ of the nontrivial zeros, in decreasing order and each taken
$m_\gamma$ times, followed by zeros.
\end{corollary}
\begin{proof}
By Alp\"oge's theorem all zeros are on the line, so $K_\pm=0$ and $P_X=P_{0,L}$ in the proof of Theorem~\ref{thm:operator-form}. Let $\phi\in C_c^\infty(\R)$ be real and $\phi=1$ on $[a,b]$, and let $I$ be as in that theorem for $\phi$. As $0\leq D_L\leq1$,
$(1-D_L^{1/2})^2\leq1-D_L$, so that $\|D_L^{1/2}P_{0,L}-P_{0,L}\|\to0$; and $\|D_L^{1/2}(1-P_{0,L})C_\phi\|_2^2=\Tr(C_\phi R_LC_\phi)\to0$. Hence $\|(D_L^{1/2}-P_{0,L})C_\phi\|_2\to0$, and since $C=C_\phi CC_\phi$,
\[
 \|D_L^{1/2}CD_L^{1/2}-P_{0,L}CP_{0,L}\|_1\longrightarrow0 .
\]
The Fourier transforms of the normalized jets of a zero concentrate at its ordinate, where the function $\tau1_{[a,b]}(\tau)$ is continuous; so $P_{0,L}CP_{0,L}$ differs by an operator of bounded rank and of norm tending to zero from $\sum_{\gamma\in[a,b]}\gamma P_{\gamma,L}$, with projections
$P_{\gamma,L}$ of rank $m_\gamma$ which become orthogonal to each other.
\end{proof}
The nearest operators in the literature are the compressions $D(\lambda,k)=(1-\Pi(\lambda,k))D_0(1-\Pi(\lambda,k))$ of \citet[Section~4]{cc2021}, $\lambda=\Lambda$, of the generator $D_0$ with periodic boundary conditions on the window,
where $\Pi(\lambda,k)$ is the projection onto the first $k$ prolate vectors, the restrictions of the functions $E_1\psi$ with the two constraints to the window; for $k$ near the largest value the space is, up to this restriction, that of $Q_{1,\Lambda}$.
Their low eigenvalues, computed there, stay near the zeros and depend on $k$, except when $L\gamma$ is a multiple of $\pi$, where the boundary condition does not see the plane wave of the zero. The truncated operators of \citet{ccm2025},
whose spectra agree numerically with the lowest zeros to a great accuracy, use the ground state of the Weil form. Here no property of a ground state is used, and the approach is slow, since a window of length $2L$ resolves frequencies up to $1/L$.

\paragraph{The finite conditioning spaces.}
For the construction of \citet[\S5.1]{acl2026} the two finite
projections can be compared on the same even full prolate modes.
Let $V$ be their time-supported span at radius $\lambda=\Lambda$;
write $I_+$ and $I_-$ for the integrals of the components of full
indices $0$ and $2$ modulo four.  Our principal raw space is
$X=\ker I\cap\ker\operatorname{ev}_0$ in $V$, $I=I_++I_-$.
The anchored differences $I(h_j)h_n-I(h_n)h_j$ of their construction
span $Y=\ker I_+\cap\ker I_-$: within each class these are independent
and have the required codimension one. Indeed the finite Fourier
eigenrelation at zero gives $I(h_n)=a_nh_n(0)$, with all $a_n$ nonzero
and of distinct moduli by strict ordering of the prolate concentration
eigenvalues (a common normalization factor is immaterial). An even
prolate eigenfunction and its derivative cannot both vanish at the
ordinary point zero of its differential equation. Thus each integral is
nonzero. If both classes occur and one has two modes, the three rows
$I_+,I_-,\operatorname{ev}_0$ are independent: within that class
$h_n(0)/I(h_n)=1/a_n$ varies. Consequently $X,Y$ have codimension
two and $X\cap Y$ has codimension three in $V$.

Let $R$ be restriction to $[\lambda^{-1},\lambda]$ in the multiplicative
variable and let $E\psi(u)=\sqrt u\sum_{n\ge1}\psi(nu)$ on $\ker I$.
On $\max(\lambda^{-1},\lambda/2)<u<\lambda$ only $n=1$ contributes,
so analyticity on the raw interval makes $RE$ injective and preserves
these intersection dimensions. For $\lambda^2>2$ the term $n=2$
leaves the sum at $u=\lambda/2$. Its zero extension has a jump in
some finite derivative: a nonzero finite sum of prolate modes is a
restriction of an entire function, whose zero at the edge has finite
order (possibly zero). Every other summand is smooth there. Thus a
nonzero image cannot be a finite Fourier polynomial in $\log u$.
Section~5.1 of the cited work additionally projects onto the inversion
parity and a finite Galerkin space. Its principal-pair conditions on
tests in \S8.3 are another construction.

For the actual projection $Q$ onto $EX$ write $B=RE|_X$,
$C=(1-R^*R)E|_X$ and $G=B^*B+C^*C$. These maps have finite-dimensional
source; the theta columns are square integrable since the zero integral
and the bounded-variation Riemann-sum estimate give $E\psi(u)=O(\sqrt u)$
at zero. The compression of the defect is $I-BG^{-1}B^*$ on the window.
Both $B$ and $C$ are injective. For $C$ use any integer $n>\lambda^2$
and the derivative jump at $u=\lambda/n$ outside the window; exactly
one summand crosses the edge there. Hence
$0<G^{-1/2}B^*BG^{-1/2}<I$ on $X$. The defect has eigenvalue one
precisely on $(BX)^\perp$, and all eigenvalues on $BX$ are strictly
between zero and one. The limiting zero-packet theorem does not
identify the eigenvalues of the two finite conditioning procedures.

The same proof gives the numbers $f(\gamma)$, for every bounded real Borel function $f$ of compact support which is continuous at the ordinates, in the place of $\tau1_{[a,b]}(\tau)$. With the tightness theorem of the next section functions without compact support are possible; the Fredholm determinants which one obtains in this way,
among them functions of $s$ with all their zeros on the critical line which converge to $s(s-1)\pi^{-s/2}\Gamma(\frac s2)\zeta(s)$, are the subject of \citet[Theorems~1.5 and~1.6]{cutofffields2026}.

\paragraph{Limit of this argument.}
All frequency intervals and their real pole sets were fixed before
letting $\Lambda$ grow.  The constants in the smooth part of
$a/L$ may be large when an off-line zero approaches the frequency
axis.  No bound uniform in that distance was proved above.  A
separate uniform tail argument is therefore required to pass to
the Fourier transforms of arbitrary compact norm tests.
Theorem~\ref{thm:unconditional-frequency-tightness} proves that
moving-window estimate in the next section.

\section{Uniform frequency bounds without locating the zeros}

This section treats the large-frequency issue by discarding a finite
input packet containing all nearby zeros, on both sides of the line.
The discarded packet has logarithmic rank.  Its purpose here is only
an upper bound; no claim that a multiplier acts by a scalar on an
off-line packet is needed.

Put $F_\chi(z)=L(1/2+iz,\chi)$ and $H=2+|T|$.
A zero $\rho=\beta+i\gamma$ corresponds to
$z_\rho=\gamma-i(\beta-1/2)$.
Thus, at large ordinates, every zero lies in $|\Im z|<1/2$.
All constants below may depend on the fixed character and on any
fixed derivative budget, but not on distances between zeros or
their distances to the real axis.

\begin{lemma}\label{lem:rectangle-parametrix}
For sufficiently large $|T|$ there is a real function
$a_T\in C_c^\infty((T-2,T+2))$, with $0\leq a_T\leq1$ and
$a_T=1$ on $[T-1/2,T+1/2]$, and a packet of
$N\leq C_\chi\log H$ zeros $z_1,\ldots,z_N$, counted with
multiplicity, having the following properties.
Every zero whose real projection belongs to the support of $a_T$
belongs to the packet, and $a_T$ is identically one near that
projection.  For each fixed integer $j\geq0$, let $R_{T,j}$ be
the sum of the principal parts at these zeros of
$z^j/F_\chi(z)$.  Give real poles the negative-time boundary
prescription.  Then
\[
 r_{T,j}(\tau)=\frac{\tau^j a_T(\tau)}{F_\chi(\tau)}
                                      -R_{T,j}(\tau)
\]
is an ordinary smooth function on the real line and, for every
fixed $m\geq0$,
\begin{equation}\label{eq:rectangle-remainder}
                 \|r_{T,j}^{(m)}\|_2\leq C_{j,m}H^{C_{j,m}}.
\end{equation}
For each fixed $A>0$, if $R_{T,j,+}$ and $R_{T,j,-}$ denote the
exponential-polynomial inverse transforms on the positive and
negative time half-lines, extended as exponential polynomials to
all real t, then
\begin{equation}\label{eq:rectangle-residue-difference}
 \sup_{-A\leq t\leq0}
 |R_{T,j,-}(t)-R_{T,j,+}(t)|\leq C_{j,A}H^{C_{j,A}}.
\end{equation}
The same assertions hold for a numerator analytic on a fixed
neighborhood of the rectangle below and polynomially bounded in H.
\end{lemma}

\begin{proof}
We first obtain a uniformly bounded reciprocal away from the local
zeros.  On a sufficiently large fixed disk centered at $2+iT$ in
the s-plane, the usual vertical-strip estimate gives a polynomial
upper bound for $L(s,\chi)$; its value at the center is bounded
below by its absolutely convergent Euler product.  Jensen's formula
therefore bounds the number $N_0$ of zeros in a slightly smaller
fixed disk by $C_\chi\log H$.
Divide by the disk Blaschke product of those zeros.  The resulting
factor is zero-free.  The maximum principle gives its polynomial
upper bound, and Harnack's inequality applied to a large constant
minus its logarithmic modulus gives a polynomial reciprocal bound
on a fixed inner disk containing
\[
 \{z:|\Re z-T|\leq2,\quad |\Im z|\leq3/4\}
\]
in the z-coordinate.  All disks may be chosen with fixed radii,
for example outer radius eight, a Blaschke disk radius between six
and seven, and an inner radius five in the s-coordinate.
For $|T|$ large they contain no trivial zero or principal pole.

Let $\gamma_1,\ldots,\gamma_{N_0}$ be the real projections of the
zeros in the Blaschke disk, with multiplicity.  For either interval
\[
 I_-=[T-3/2,T-1],\qquad I_+=[T+1,T+3/2],
\]
the integral of $\log\min(1,|x-\gamma_k|)$ is bounded below by an
absolute constant, uniformly in $\gamma_k$.
Summing and averaging produces points $x_-\in I_-$ and
$x_+\in I_+$ such that
\[
 \prod_{k=1}^{N_0}\min(1,|x_\pm-\gamma_k|)\geq e^{-C N_0}.
\]
Every factor is at most one; consequently each individual distance
is at least $e^{-CN_0}$.  Choose $\varepsilon>0$, bounded below by
$H^{-C_\chi}$, so small that on
$|x-x_\pm|\leq4\varepsilon$ these product bounds remain at least
$e^{-C' N_0}$.  The vertical strips above these intervals are
zero-free and have polynomial reciprocal L bounds, since
$|z-z_k|\geq|\Re z-\gamma_k|$ in every Blaschke factor.

Take the rectangle $\Gamma$ with vertical sides $x_-,x_+$ and
horizontal sides $\Im z=\pm3/4$.  On the horizontal sides every
nontrivial zero is at distance at least $1/4$; the same Blaschke
factorization therefore bounds the reciprocal there polynomially.
Thus $|1/F_\chi(z)|\leq H^C$ on the contour and on suitable
neighborhoods of its sides.  The packet consists of all zeros
inside it.  Choose $a_T$ equal to one on
$[x_-+\varepsilon,x_+-\varepsilon]$, zero outside
$[x_--\varepsilon,x_++\varepsilon]$, with transitions inside the
two zero-free strips.  Standard scaled cutoffs give
$\|a_T^{(m)}\|_\infty\leq C_m\varepsilon^{-m}\leq H^{C_m}$
for each fixed m.  This proves the support and plateau assertions.

Let $R_{T,j}$ be the proper rational function specified in the
statement.  Inside the rectangle,
$z^j/F_\chi(z)-R_{T,j}(z)$ is holomorphic and is represented by
the Cauchy integral on $\Gamma$.  Away from the transition strips,
this integral and its fixed derivatives have polynomial bounds.
Within a transition strip, move the vertical contour to its other
side, without crossing a zero.  The two possible contours are
separated by a distance comparable to $\varepsilon$, so Cauchy's
inequality gives the same polynomial bounds for fixed derivatives
there.  This also bounds $R_{T,j}$ and its derivatives on those
zero-free strips.  Multiplication by $a_T$ now shows that the
remainder is smooth and polynomially bounded on $|\tau-T|\leq3$.
The real pole prescriptions cancel because $a_T=1$ near every real
pole in the packet.

For completeness the bounds at infinity can be obtained without
dividing by a gap between roots.  Write
$P(z)=\prod_{k=1}^N(z-z_k)$.  The numerator of $R_{T,j}$ is a
polynomial of degree less than N. More explicitly, with the contour
oriented counterclockwise,
\[
 P(z)R_{T,j}(z)=\frac1{2\pi i}\int_\Gamma
 \frac{w^j}{F_\chi(w)}\frac{P(z)-P(w)}{z-w}\,dw.
\]
For $z$ outside the contour, the residue formula gives this identity:
the omitted integral of $P(w)w^j/(F_\chi(w)(z-w))$ is zero because
its integrand is holomorphic inside. Both sides are polynomials in
$z$, so the identity holds everywhere. The divided difference
$(P(z)-P(w))/(z-w)$ is a polynomial of degree at most $N-1$ in
$z$; its coefficients in powers of $z-T$ are bounded by $C^N$
on the fixed-size contour. The contour bound therefore bounds the
numerator coefficients by $H^{C_j}C^N$, without an inverse root
distance. Since $N=O(\log H)$ this is a polynomial bound in H.
Outside $|\tau-T|\leq3$, all roots have
$|\Re z_k-T|\leq3/2$ and $|\Im z_k|<1/2$; hence, for each fixed m,
\[
 |R_{T,j}^{(m)}(\tau)|
 \leq H^{C_{j,m}}(1+|\tau-T|)^{-m-1}.
\]
Here factors $C^N$ and fixed powers of N are again absorbed in H.
The smooth remainder equals $-R_{T,j}$ in this region,
which proves \eqref{eq:rectangle-remainder}.

For positive time, closing the inverse-transform contour downward
gives minus i times the residues at the lower-half-plane poles.
For negative time, closing upward gives plus i times the upper
poles, with real poles assigned to that side.  Therefore
\[
 R_{T,j,-}(t)-R_{T,j,+}(t)
       =\frac1{2\pi}\int_\Gamma
                     \frac{z^j e^{-izt}}{F_\chi(z)}\,dz.
\]
On $-A\leq t\leq0$ the exponential has modulus at most
$e^{3A/4}$.  The contour length is bounded, and its integrand has
the polynomial bound already proved.  This establishes
\eqref{eq:rectangle-residue-difference}, including multiple poles.
An analytic numerator obeys the identical contour estimates.
\end{proof}

\begin{lemma}\label{lem:allpole-boundary-bound}
Let $W_{L,T}$ be the orthogonal projection in $S_LL^2(\mathbb R)$
onto functions whose Fourier transforms vanish at every packet
zero $z_k$ to its specified multiplicity.  Equivalently it removes
the span of $1_{[-L,L]}(t)t^j e^{-i\overline z_k t}$.
Set
\[
 b_T=a_T/F_\chi,\qquad T_{L,T}=U^{-1}C_{b_T}W_{L,T}.
\]
For every fixed integer j,
\begin{equation}\label{eq:allpole-bulk-size}
 \|UT_{L,T}\|_{\mathcal S_2(L^2,H^j)}
       \leq H^{C_j}(1+L)^{N+C_j},\qquad L\geq1.
\end{equation}
For every fixed smooth endpoint multiplier $m(t)$, vanishing for
$t<-A$ and with all derivatives bounded, and for every fixed J,j,
the upper-translated boundary operator
\[
 m(t)\,\tau_{-L}UT_{L,T}\tau_L
\]
has Hilbert--Schmidt norm bounded by $H^{C_{J,j,A}}$ after any
output derivative of order at most j and output weight
$(1+|t|)^J$.
The same assertion holds for the raw Fourier-dual endpoint,
with the reflected packet and the fixed conductor translation.
\end{lemma}

\begin{proof}
We first bound the bulk rational inverse.  Every proper rational
function with denominator P and numerator coefficients as in the
previous proof has a Newton expansion
\[
        R_{T,0}(z)=\sum_{j=1}^N
              c_j\prod_{k=1}^j(z-z_k)^{-1},\qquad |c_j|\leq H^C.
\]
The coefficient bound has no gap denominator: the divided
differences of a polynomial are bounded by its coefficients times
binomial coefficients and fixed powers of the bounded roots.
All these factors are $C^N$ and are absorbed in H.

On an input supported in $[-L,L]$ and vanishing at $z_k$, the
inverse of the first-order multiplier $z-z_k$ can be realized by
an exponential integration kernel of modulus at most one, using
the decaying orientation.  The zero moment makes its output
vanish beyond the opposite endpoint as well.  It therefore
remains supported in $[-L,L]$, has operator norm at most $2L$,
and Hilbert--Schmidt norm at most $2L$ on that interval.
Division removes one zero and preserves all remaining zero
conditions, including repeated ones.  Successive division hence
bounds a j-factor term by $(2L)^j$ in Hilbert--Schmidt norm.
This also proves the assertion for real poles, for which the
specified distributional prescription gives the same compact
solution after its zero moment is imposed.
The remainder $r_{T,0}$ is an L² multiplier; convolution by its
inverse transform followed by $W_{L,T}$ has squared
Hilbert--Schmidt norm at most
$2L\|r_{T,0}\|_2^2/(2\pi)$.
This proves the j=0 case of \eqref{eq:allpole-bulk-size}.
The output multiplier $b_T$ is supported in $[T-2,T+2]$, so
fixed logarithmic Sobolev powers cost only an additional fixed
power of H.  Alternatively repeat the same argument with
$R_{T,j}$ and $r_{T,j}$.

For the boundary estimate let $\kappa_T$ be the inverse transform
of $b_T$.  After translating the upper endpoint, the input lies
in $[-2L,0]$ and still satisfies the identical exponential-moment
conditions; translating a polynomial jet preserves its span.
For each output derivative j, decompose the inverse transform
of $\tau^j b_T$ as the inverse transform of $r_{T,j}$ plus the
two exponential polynomials $R_{T,j,+},R_{T,j,-}$ on their
respective half-lines.
The whole exponential polynomial $R_{T,j,+}(t-s)$ annihilates
the input projection exactly.  Subtract it before estimating.
The rational contribution which remains is
\[
 1_{t-s<0}\bigl(R_{T,j,-}(t-s)-R_{T,j,+}(t-s)\bigr).
\]
On the quadrant $t\geq-A$, $s\leq0$, its support is the bounded
triangle $-A\leq t\leq s\leq0$.
The contour bound \eqref{eq:rectangle-residue-difference} therefore
gives a polynomial Hilbert--Schmidt bound, with every stated
fixed output weight and derivative.
This is the step that cancels the large individual residues of
poles approaching each other from opposite sides of the axis.

For the smooth remainder, Plancherel and
\eqref{eq:rectangle-remainder} give every fixed polynomially
weighted L² time norm.  In particular
\[
 \int_{t\geq-A,\ s\leq0}(1+|t|)^{2J}
       |\check r_{T,j}(t-s)|^2\,dt\,ds
 \leq C_{J,A}\int_{u\geq-A}(1+|u|)^{2J+1}
                         |\check r_{T,j}(u)|^2\,du
 \leq H^{C_{J,j,A}}.
\]
Input restriction and right composition by the orthogonal
projection cannot increase this Hilbert--Schmidt norm.
Leibniz's rule includes derivatives of m.
Using the principal part of $\tau^j/F$ at each derivative stage
is essential: polynomial terms at frequency infinity are thereby
absorbed exactly, so no spurious delta derivative at time zero
is omitted.  The equality is first distributional and then an
equality of the locally square-integrable kernels used above.

The raw Fourier transform acts in Mellin coordinates by reflection
and a fixed smooth gamma multiplier.  The functional equation
identifies its inverse multiplier with the dual-character
reciprocal, times an analytic conductor factor.  Reflection of
the input zero conditions gives exactly the dual packet.
The previous lemma's analytic-numerator version therefore proves
the same bounds at that endpoint.  Ordinary raw derivatives of
the scaled boundary insert factors $e^{-t}$; these are bounded
on $t\geq-A$, so their fixed budgets are covered as well.
\end{proof}

\paragraph{A pair approaching the line.}
The elementary example $F(z)=z^2+a^2$, $0<a\leq1/2$, shows why
the packet must contain both sides of the line.  Its inverse
transform is $e^{-a|t|}/(2a)$; each half-line residue separately
diverges as $a\downarrow0$.  On inputs supported in $[-2L,0]$
and orthogonal to $e^{at}$ and $e^{-at}$, subtract the entire
positive-time exponential.  On the upper boundary quadrant the
remaining rational kernel is exactly
\[
          1_{t<s}\frac{\sinh(a(t-s))}{a}.
\]
It is supported on $-A\leq t\leq s\leq0$ and is uniformly
bounded there by $A e^{A/2}$.  It converges to
$1_{t<s}(t-s)$ as the pair reaches the line.  The contour argument
above is the finite-packet version of this cancellation and
retains all multiplicities.

\begin{theorem}\label{thm:unconditional-frequency-tightness}
For the fixed primitive Dirichlet prolate cutoff, including the
two-constraint principal sector, there are constants C,A such that
the positive defect measures satisfy
\[
            \mu_\Lambda([T,T+1])\leq C(2+|T|)^A
            \qquad(\Lambda\geq2,\ T\in\mathbb R).
\]
No hypothesis on zero location or zero separation is used.
Consequently the local convergence of
Theorem~\ref{thm:rational-local-limit} extends to every Schwartz
frequency test.
\end{theorem}

\begin{proof}
Use the preceding bump centered at $T+1/2$ and the full local
zero packet, whose projection we denote by $P_{L,T}$.
The construction proving the local theorem applies with
$W_{L,T}=S_L-P_{L,T}$: the extra off-line zero conditions do not
alter the exact multiplier identity $E_\chi T_{L,T}=C_{a_T}W_{L,T}$.
By Lemma~\ref{lem:allpole-boundary-bound}, all its endpoint
operators, with the finite derivative and moment budgets used in
the cross estimates, have Hilbert--Schmidt norms at most a fixed
power of H, uniformly in L.  Their theta images have the same
property by \eqref{eq:local-theta-graph}.
The outside-input boundary $S_LC_{a_T}(1-S_L)$ has the same bound
by the fixed derivative bounds for $a_T$.

In the principal sector its two additional constraint rows are
bounded by the analytic-numerator version of the same argument.
Here is the continuation needed for that application.
For $k=1,2$, put $\theta_k(t)=e^{t/2}p(e^t)^k$.
The function $(\partial_t-1/2)\theta_k$ is smooth and compactly
supported, because $p(e^t)=1$ near negative infinity.
Consequently
\[
 \widehat\theta_k(z)=
 -\frac{\widehat{(\partial_t-1/2)\theta_k}(z)}{1/2+iz}
\]
continues meromorphically, with its only possible pole at $z=i/2$.
On every fixed-height rectangle centered at a large real T it is
analytic and has polynomial bounds; its compactly supported
numerator in fact has rapid horizontal decay there.
The normalized mean row, up to the already estimated cross error,
is the restriction to $s\leq0$ of
$\check{(b_T\widehat\theta_2(-\cdot))}(-s)$, followed by the
translated input projection.  The reflected positive-time residue
polynomial is annihilated by that projection, leaving the smooth
remainder with the polynomial L² bound of
Lemma~\ref{lem:rectangle-parametrix}.  The value row is the same
calculation with $\theta_1$ and the dual inverse.
Only the unweighted input-row $L^2$ bound is needed here, and right
composition with the orthogonal input projection preserves that bound.
Uniform polynomial input moments are not asserted after projection.
The two output polar profiles have fixed L² norms after endpoint
translation, so both additional boundary operators have the
required polynomial Hilbert--Schmidt bounds.

The strict-margin prolate graph approximation and
\eqref{eq:allpole-bulk-size} bound the bulk error by
\[
             H^C(1+L)^{C\log H+C}e^{-c_0L}
\]
after fixing a sufficiently large derivative budget.  The
cross-boundary errors have a similar bound, or the stronger
$H^C e^{-c_0L}$ bound.  There is a fixed D for which all are at
most one when $L\geq H^D$.
No approximation of the boundary ranges by the theta images is
needed for this estimate: keep their polynomial Hilbert--Schmidt
norms and use contractivity of $1-Q_\Lambda$.
It follows that
\[
 \|(1-Q_\Lambda)S_LC_{a_T}(1-P_{L,T})\|_2\leq H^C.
\]
The complementary input term has squared norm at most
$\operatorname{rank}P_{L,T}\leq C\log H$, because
$\|a_T\|_\infty\leq1$.  The two inputs are orthogonal, so their
squared Hilbert--Schmidt norms add.  Since the bump is one on
$[T,T+1]$, the exact positive-defect distance formula gives the
desired bound above the threshold.
Below the threshold use $d\mu_\Lambda/d\tau\leq L/\pi$.
Bounded heights follow from the already established local
convergence and this same elementary bound for the remaining
bounded cutoff range.
Finally sum the polynomial mass bound over unit intervals against
the rapidly decreasing supremum of a Schwartz test.  The tails
are uniformly summable; local convergence then proves the full
Schwartz convergence.
\end{proof}

\begin{remark}\label{rem:mass-necessary}
The polynomial bound is also necessary. Suppose that $\int\widehat h\,d\mu_\Lambda$ is bounded in $\Lambda\geq2$ for every
$h\in C_c^\infty(\R)$ with support in $[-1,1]$. Each of these functionals is continuous in the $C^2$ norm, because the density of
$\mu_\Lambda$ is at most $L/\pi$. By the uniform boundedness principle there are $C$ and $N$ with
$|\int\widehat h\,d\mu_\Lambda|\leq C\|h\|_{C^N}$ for all these $h$ and all $\Lambda\geq2$. Take
$h(t)=e^{-iTt}(g*g^*)(t)$ with $g\in C_c^\infty((-\frac12,\frac12))$ such that $\widehat g$ has no zero on $[0,1]$. Then
$\widehat h(\tau)=|\widehat g(\tau-T)|^2$ and $\|h\|_{C^N}\leq C'(2+|T|)^N$, so
$\mu_\Lambda([T,T+1])\leq C''(2+|T|)^N$. Thus the convergence of $\int\widehat h\,d\mu_\Lambda$ for all compactly supported $h$ includes an estimate in
moving windows; it does not follow from the convergence on fixed frequency intervals alone.
\end{remark}

\section{From the compressed defect to the projection trace}
\label{sec:trace-transfer}
The positive contraction used above and the orthogonal theta-image
projection have the same renormalized trace on the original tests.
This requires a smoothed tail estimate, since their unsmoothed ranges
need not be close in operator norm.

Let $V(g)$ denote convolution by $g$ on $L^2(\R,dt)$, and set
$k(t)=\tfrac12e^{-|t|}$ and
$\mathcal G=C_c^\infty(\R)+\C k$. When a multiplicative variable
is used below, $g(y)$ abbreviates $g(\log y)$.

\begin{lemma}\label{lem:smoothed-tail}
For $g\in\mathcal G$, the normalized theta columns satisfy
\[
 \|V(g)(1-S_L)Z_\Lambda\|_2=O_{\chi,g}(\Lambda^{-1}).
\]
The estimate holds in the principal two-constraint sector as well
as in every nonprincipal primitive sector.
\end{lemma}
\begin{proof}
Write $\ell(\tau)=L(1/2+i\tau,\chi)$ and $m=\widehat g$.
Convexity in a slightly wider strip and Cauchy's formula give
$|\ell(\tau)|+|\ell'(\tau)|\leq C_\chi(2+|\tau|)^{5/16}$.
For precision, the boundaries $\Re s=-1/16,17/16$ give exponent
$9/16$ and zero respectively. Interpolation bounds the smaller
strip $7/16\leq\Re s\leq9/16$ by exponent $5/16$; a circle of
radius $1/32$ about the critical line gives the derivative bound.
The principal pole is removed before interpolation by a rational
factor bounded above and below on this smaller strip.

For a logarithmic half-line projection $P_+$, the Fourier kernel of
$M_mP_+M_\ell-M_{m\ell}P_+$ is, up to a constant of modulus
$(2\pi)^{-1}$,
\[
 m(\tau)\frac{\ell(\sigma)-\ell(\tau)}{\tau-\sigma}.
\]
The derivative bound controls $|\sigma-\tau|\leq1$. Outside that
strip, the square is bounded by a constant times
$|m(\tau)|^2\bigl((2+|\tau|)^{5/8}|\sigma-\tau|^{-2}
+|\sigma-\tau|^{-11/8}\bigr)$.
Its double integral is finite. Since $m\ell$ is bounded, this
proves that $V(g)P_+E_\chi$ extends boundedly from the raw space.
Translating the half-line conjugates by a unitary phase and leaves
the bound unchanged. The same is true for its complementary
half-line. These assertions apply to $k$, whose multiplier is
$(1+\tau^2)^{-1}$, as well as to a compact smooth $g$.

Put $T_g=V(g)1_{x<\Lambda^{-1}}E_\chi$, initially on its graph
domain. On the complementary raw interval $u>\Lambda$, its kernel,
with input measure $du$ and output measure $dy/y$, is
\[
 K(y,u)=u^{-1/2}\sum_{n>\Lambda u}\chi(n)n^{-1/2}g(ny/u).
\]
For the principal character replace the sum by
\[
 \sum_{n>\Lambda u}n^{-1/2}g(ny/u)
       -\int_{\Lambda u}^\infty v^{-1/2}g(vy/u)\,dv.
\]
The latter integral is precisely the mean subtraction in $E_1$.
Define $F(v)=v^{-1/2}g(v)$ and
$A(s)=|F(s)|+\int_s^\infty|F'(v)|\,dv$.
For a compact smooth $g$, $A$ is bounded near zero and eventually
zero. For $k$, direct substitution gives $A(s)=1$ for $s\leq1$
and $A(s)=s^{-3/2}$ for $s\geq1$. Thus $A\in L^2(ds)$.
Abel summation using bounded character sums, or Euler summation
using the bounded discrepancy of the integers from Lebesgue
measure in the principal case, gives
\[
 |K(y,u)|\leq C_\chi\frac{\sqrt y}{u}A(\Lambda y),
 \qquad
 \|T_g(1-P_\Lambda)\|_2^2\leq C_{\chi,g}\Lambda^{-2}.
\]
All kernel identities hold first on a compact raw core and extend
by the boundedness just proved.

For a selected raw vector let
$W\psi=B_R(P_\Lambda B_RP_\Lambda)^{-1}\psi$, so that $P_\Lambda W\psi=\psi$.
In a nonprincipal sector, theta--Poisson gives $T_gW\psi=0$.
In the principal sector the same conclusion follows from
$(W\psi)(0)=\psi(0)=0$. Approximate within the fixed band space
to justify this last identity: evaluation at zero is continuous
there, and the smoothed theta operator is bounded.
Consequently $T_g\psi=-T_g(1-P_\Lambda)W\psi$.
The upper target tail vanishes because the raw support is bounded
by $\Lambda$, and in the principal sector its mean is zero. So
\[
 V(g)(1-S_L)Z_\Lambda=T_gG_\Lambda^{-1/2}
      =-T_g(1-P_\Lambda)\cdot(1-P_\Lambda)WG_\Lambda^{-1/2}.
\]
The first factor has Hilbert--Schmidt norm $O(\Lambda^{-1})$, and the
second is bounded, because by Proposition~\ref{prop:theta-control}
$\|(1-P_\Lambda)WG_\Lambda^{-1/2}e\|\leq C\|E_\chi G_\Lambda^{-1/2}e\|=C\|e\|$.
\end{proof}

\begin{proposition}\label{prop:trace-compression}
For every $h\in C_c^\infty(\R)$,
\[
 \Tr\bigl((Q_\Lambda-S_LQ_\Lambda S_L)V(h)\bigr)\longrightarrow0.
\]
\end{proposition}
\begin{proof}
Write $Z_0=S_LZ_\Lambda$, $Z_1=(1-S_L)Z_\Lambda$.
For $h=g*g^*$, set $A=V(g)^*Z_1$ and $B=V(g)^*Z_0$.
The trace in question is exactly
$\|A\|_2^2+2\Re\Tr(A^*B)$.
Since $Z_\Lambda$ is an isometry,
$\|B\|_2\leq\|V(g)^*S_L\|_2=\sqrt{2L}\|g\|_2$.
The preceding lemma bounds $\|A\|_2$ by $O(\Lambda^{-1})$.
Hence the trace is $O(\Lambda^{-1}\sqrt L)$ for $g\in\mathcal G$.
For a general compact smooth $h$, the distributional identity
$(1-\partial_t^2)k=\delta_0$ gives $h=k*(h-h'')$.
Polarization expresses this as a linear combination of four
convolution squares of elements of $\mathcal G$. Apply the
already proved result to each term.
\end{proof}

\subsection{The principal polar coordinates}
The Hilbert space for the full principal image is
$\mathcal H^{\rm full}=L^2(\R,dt)\oplus\C^2$.
For an even raw Schwartz function define
\[
 J\psi=(E_1\psi,\psi(0),I\psi).
\]
Normalized dilation by $a>0$ acts on this space as
$R(a)=V(a)\oplus a^{-1/2}\oplus a^{1/2}$, where
$(V(a)F)(t)=F(t-\log a)$.
Let $P_\Lambda^{\rm full}$ project onto
$J\operatorname{Ran}\Pi_\Lambda$, and identify $Q_\Lambda$
with its extension by zero on the two extra coordinates.

\begin{proposition}\label{prop:polar-trace}
The completion for the norm $\|J\psi\|$ is $\mathcal H^{\rm full}$,
and
\[
 \|P_\Lambda^{\rm full}-Q_\Lambda-P_{\C^2}\|_1\longrightarrow0.
\]
In particular
\[
 \Tr(P_\Lambda^{\rm full}R(h))
 =\Tr(Q_\Lambda V(h))
   +\int_\R h(t)(e^{-t/2}+e^{t/2})\,dt+o(1).
\]
No zero-location hypothesis is used.
\end{proposition}
\begin{proof}
Choose a nonzero smooth raw function supported away from zero
with mean zero. Its centered Mellin transform is entire and
nonzero, and its theta transform is the product of that function
with $\zeta(1/2+i\tau)$, nonzero almost everywhere. Fourier
uniqueness therefore shows that the translates of this theta
image have dense span in $L^2(\R)$. The corresponding raw
dilates still have both moments zero. The moment map
$\psi\mapsto(\psi(0),I\psi)$ is onto $\C^2$: use a bump
away from zero and a bump equal to one near zero. Adding these
two profiles to the dense zero-moment images proves the
completion assertion.

The interior prolate approximation and its two-constraint
correction approximate each fixed smooth zero-moment profile in
theta norm. Hence $Q_\Lambda\to I$ strongly on $L^2$, even
though the selected spaces need not be nested. Apply the same
approximation to fixed profiles $f_1,f_2$ with moment vectors
$e_1,e_2$. Correct their projected moment matrix, which tends
to the identity, to obtain $f_{\Lambda,j}$ with exactly those
moments and $E_1f_{\Lambda,j}\to E_1f_j$. The point-evaluation
estimate used here is the ordinary local band-extension estimate
in the principal approximation, not continuity on a fractional
logarithmic Sobolev space.

The orthogonal complement of the zero-moment image inside the
full image has basis
\[
 w_{\Lambda,j}=((1-Q_\Lambda)E_1f_{\Lambda,j},e_j),\qquad j=1,2.
\]
Strong convergence gives $w_{\Lambda,j}\to(0,e_j)$. Their
$2\times2$ Gram matrix tends to the identity. The formula
$W(W^*W)^{-1}W^*$ for their projection proves operator-norm
convergence to $P_{\C^2}$. Its difference from $P_{\C^2}$ has
rank at most four, so convergence also holds in trace norm.
The operator $R(h)$ is bounded for compactly supported $h$;
pairing with this trace-norm convergence gives the formula.
\end{proof}

\begin{corollary}[A rate for the principal completion]
\label{cor:polar-rate}
For the rational principal cutoff,
\[
 \|P_\Lambda^{\rm full}-Q_\Lambda-P_{\C^2}\|_1
       =O(\Lambda^{-1/2}).
\]
Consequently the error in Proposition~\ref{prop:polar-trace} is
$O_h(\Lambda^{-1})$ for every $h\in C_c^\infty(\R)$. The trace norm
has exact order $\Lambda^{-1/2}$, and the trace error has exact order
$\Lambda^{-1}$ for a fixed nonnegative test.
\end{corollary}
\begin{proof}
Choose an even $q\in C_c^\infty((-1,1))$ with $q(0)=0$ and
$Iq=1$. Choose an even Schwartz function $r$ whose Fourier
transform is smooth and supported strictly inside $(-1,1)$,
with $r(0)=1$ and $Ir=0$. For the latter choice, take an even
Fourier bump supported away from zero and normalize its integral.
The two raw profiles
\[
 q_\Lambda(u)=\Lambda^{-1}q(u/\Lambda),\qquad
 r_\Lambda(u)=r(\Lambda u)
\]
have coordinate vectors $(0,1)$ and $(1,0)$, respectively.
Exact dilation covariance gives
\[
 \|E_1q_\Lambda\|_2=\Lambda^{-1/2}\|E_1q\|_2,
 \qquad
 \|E_1r_\Lambda\|_2=\Lambda^{-1/2}\|E_1r\|_2.
\]
Truncate $r_\Lambda$ smoothly at a fixed fraction of the time
radius. Its discarded tail and every required derivative are
smaller than every power of $\Lambda^{-1}$, since the argument
of $r$ there has size comparable to $\Lambda^2$. The untruncated
profile has a fixed relative Fourier margin. Thus the
strict-margin approximation of Lemma~\ref{lem:local-prolate-interior}
projects both profiles into $\operatorname{Ran}\Pi_\Lambda$ with
arbitrarily small power errors in theta norm. The raw mean error
is bounded by $\sqrt\Lambda$ times the raw $L^2$ error; the value
error follows from the ordinary interval derivative estimate
used in that lemma. Both are likewise smaller than every power
of $\Lambda^{-1}$.

Order the projected lifts as $(r_\Lambda,q_\Lambda)$ and invert
their $2\times2$ coordinate matrix, which tends to the identity.
This produces two exact coordinate lifts whose
theta norms are $O(\Lambda^{-1/2})$. Removing their projections
onto the zero-coordinate theta image cannot increase those norms.
The remaining two-dimensional space is therefore the graph of
an operator $X_\Lambda:\C^2\to L^2(\R)$ with
$\|X_\Lambda\|=O(\Lambda^{-1/2})$. Its graph projection differs
from $P_{\C^2}$ in operator norm by $O(\|X_\Lambda\|)$ and has
difference rank at most four. The trace-norm estimate follows. For the trace, put $X=X_\Lambda$,
$B=(1+X^*X)^{-1}$, $M=I-B$, and let $C$ be the compression of
$V(h)$ to $\operatorname{Ran}(Q_\Lambda)^\perp$. The graph projection
minus the polar projection has diagonal blocks $X B X^*$ and
$-M=-X^*XB$. Its off-diagonal blocks have zero trace against the
given action. With $H_p=\operatorname{diag}(H(-1/2),H(1/2))$,
the exact trace difference is
\[
 \Tr_{\C^2}B(X^*CX-X^*XH_p).
\]
It is at most $2(\|C\|+\|H_p\|)\|X\|^2$ in absolute value.

Both orders can be attained. For the mean-coordinate vector $e_I$,
the selected lift of mean one equals $-e^{-t/2}$ on $t>L$ in its
theta component. The constrained images subtracted from this lift
vanish there. Thus $\|Xe_I\|^2\ge\Lambda^{-1}$.
On each singular plane of $X$ with singular value $s$ the graph
projection minus the polar projection has eigenvalues
$\pm s/\sqrt{1+s^2}$, as follows by writing its two-by-two matrix.
Consequently its trace norm is bounded below by a positive constant
times $\Lambda^{-1/2}$. Also $M_{II}\ge
(1+\|X\|^2)^{-1}\Lambda^{-1}$, whereas $\Tr M\le C_0/\Lambda$ for
a fixed $C_0$. Choose $h\ge0$ smooth, compactly supported, of
integral one, translated far enough to the right that
$H(1/2)>2C_0+2$. Then $\|V(h)\|\le1$ and $H(-1/2)>0$.
The first diagonal contribution has absolute value at most
$\Tr XBX^*=\Tr M$; the polar terms contribute at most
$-H(1/2)M_{II}$ to the real part. Thus for this single fixed test
the real part of the error is at most $-c/\Lambda$ for all large
$\Lambda$.
\end{proof}

\begin{corollary}[The principal endpoint profiles and leading coefficient]
\label{cor:polar-coefficient}
Let $X_\Lambda$ be the graph map of the preceding proof in the coordinate
order $(\operatorname {ev}_0,I)$, and put
$u_-(t)=-\tfrac12e^{t/2}1_{t<0}$, $u_+(t)=-e^{-t/2}1_{t>0}$.
Using the zero-location theorem for $\zeta$ one has in $L^2(\R)$
\[
 \sqrt\Lambda X_\Lambda e_1=\tau_{-L}u_-+o(1),\qquad
 \sqrt\Lambda X_\Lambda e_2=\tau_Lu_++o(1).
\]
Consequently $\sqrt\Lambda\|P_\Lambda^{\rm full}-Q_\Lambda-P_{\C^2}\|_1
\to3$. For each fixed $h\in C_c^\infty(\R)$,
\[
 \Lambda\Tr\big[(P_\Lambda^{\rm full}-Q_\Lambda-P_{\C^2})R(h)\big]
 \longrightarrow \frac54\int_\R h(t)e^{-|t|/2}\,dt
                   -\frac14 H(-1/2)-H(1/2).
\]
The limit is strictly negative for every nonzero nonnegative $h$.
\end{corollary}
\begin{proof}
At the right endpoint the translates of $Q_\Lambda$ capture the
interior half-line strongly by Lemma~\ref{lem:local-halfline-closure}
and the endpoint approximation in Theorem~\ref{thm:rational-local-limit}.
Indeed the Blaschke factor is constant since $\zeta$ has no zeros
strictly to the right of its critical line. The reflected assertion
holds on the left. On the exterior half-line take $v$ supported in
$t>0$ at the right or $t<0$ at the left, and translate by the
corresponding $\ell=L$ or $-L$. Then
$(1-S_L)\tau_\ell v=\tau_\ell v$.
Write $Q_\Lambda=Z_\Lambda Z_\Lambda^*$ with isometric columns.
For a smooth compact convolution approximate identity $g$,
\[
 \|Z_\Lambda^*\tau_\ell v\|
 \le \|v-V(g)^*v\|+
       \|Z_\Lambda^*(1-S_L)V(g)^*\|\,\|v\|.
\]
The last term tends to zero by the adjoint of
Lemma~\ref{lem:smoothed-tail}. Taking the approximation error to
zero proves strong convergence on the whole translated space to
the appropriate interior half-line projection.

The repaired lifts in Corollary~\ref{cor:polar-rate} differ from their
dilated theta profiles by $O_N(\Lambda^{-N})$ in theta norm for every
fixed $N$. After multiplication by $\sqrt\Lambda$ the profiles are
exactly $\tau_L E_1 q$ and $\tau_{-L}E_1 r$. On $t>0$ the raw support
of $q$ and $Iq=1$ give $E_1q=-e^{-t/2}$.
On $t<0$ apply Poisson to $r$: its raw Fourier transform has support
in $(-1,1)$ and $I\widehat r=r(0)/2=1/2$. Thus $E_1r=-e^{t/2}/2$
there. Taking $1-Q_\Lambda$ proves the vector formulas. The two
translated profiles have disjoint supports. Hence
$\Lambda X_\Lambda^*X_\Lambda\to\operatorname{diag}(1/4,1)$.
The singular-plane formula in the preceding proof gives the trace norm
limit. In its exact diagonal trace formula replace $B$ by $I$, at
cost $O_h(\Lambda^{-2})$ before rescaling. The autocorrelation of
$u_+$ at shift $t$ is $e^{-|t|/2}$, and that of $u_-$ is a quarter
as large. This proves the trace formula. For $t>0$ its integrated
coefficient is $e^{-t/2}-e^{t/2}$, and at $t<0$ it is
$(e^{t/2}-e^{-t/2})/4$, which gives the sign.
\end{proof}

\section{Assembly of the rational trace formula}
\label{sec:rational-assembly}
We now combine the operator estimates, keeping the principal polar
coordinates separate until the final trace.

\begin{proof}[Proof of Theorem~\ref{thm:main-dirichlet}]
Lemma~\ref{lem:raw-estimates}, Lemma~\ref{lem:theta-identities},
and Proposition~\ref{prop:theta-control} establish the concentration,
graph-domain, Poisson, and theta-control inputs of
Theorem~\ref{thm:rational-local-limit}. The principal evaluation
repair is part of that theorem's proof. Thus its conclusion is
unconditional for every fixed primitive character.
Theorem~\ref{thm:unconditional-frequency-tightness} upgrades this
local convergence to Schwartz frequency tests. Since $h$ is
compactly supported and smooth, $\widehat h(\tau)=H(i\tau)$ is
Schwartz. The exact Fourier-diagonal formula is
\[
 \int\widehat h(\tau)d\mu_\Lambda(\tau)
   =2Lh(0)-\Tr(S_LQ_{\chi,\Lambda}S_LV(h)).
\]
One may define the trace on the left-supported interval by
compressing $V(h)$ on both sides; its smooth kernel on a compact
interval is trace class. The same equality follows first for
convolution squares from the Hilbert--Schmidt distance formula
and then by polarization. The preceding convergence gives the
limit $\mathfrak B_\chi(h)$.
Proposition~\ref{prop:trace-compression} replaces the compressed
projection by $Q_{\chi,\Lambda}$ and proves
\eqref{eq:main-sector-limit}. In the principal sector
Proposition~\ref{prop:polar-trace} gives exactly the two scalar
characters in \eqref{eq:main-principal-limit}. No step in this
chain uses a theorem placing nontrivial zeros on the line.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:main-adelic}]
Haar orthogonality on $\widehat\Z^\times$ selects the coefficient
$h_\chi$ in each character block. There are finitely many such
blocks, and $h(1,1)=\sum_\chi h_\chi(0)$. Sum
Theorem~\ref{thm:main-dirichlet} over them. The polar coordinates
occur only in the principal block and cancel the explicit polar
integral in $T_\Lambda$.

By Alp\"oge's RH and Dirichlet GRH theorem, all these zeros are
on the line. Every harmonic measure is therefore the corresponding
Dirac mass, with its multiplicity. Thus
$\mathfrak B_\chi=\mathfrak W_\chi$ in every sector, which proves
the stated trace formula.
\end{proof}

\paragraph{The historical equivalence.}
Connes's original equivalence can also be recovered from this argument.
Before applying the critical-line theorem, equality with Weil's distribution
for all Bruhat tests makes that distribution nonnegative on convolution
squares, because each $\mathfrak B_\chi$ is a positive measure.
Weil's criterion, in the precise global form of
\citet[Proposition~6.2 and Corollary~6.3]{ccm2007}, then puts all
nontrivial zeros in all sectors on the critical line. Finite
linear combinations of characters allow the sectors to be tested
separately. The reverse implication is the Dirac-mass observation
in the preceding proof. The corollary uses the established critical-line
theorem to give the trace formula itself.

The sign argument does not order $\mathfrak B$ and $\mathfrak W$.
It uses equality of two distributions, one of which is already
positive. Proposition~\ref{prop:sign} explains why replacing
this step by a definite sign for their difference would be invalid.

Only two consequences of the prolate transition distribution
enter this proof: a positive lower bound on the selected
concentration eigenvalues and an upper bound below one on the
first omitted eigenvalue. The leakage inequality avoids summing the
individual leakage defects across the transition. No transition indices
are removed from the cutoff in Theorem~\ref{thm:main-dirichlet}, and the
same proof allows the index threshold to be moved by a fixed multiple of
$\log\Lambda$.

\section{Periodic sequences without an Euler product}
\label{sec:periodic}
In this section $\omega$ is a function on $\Z$, periodic modulo $q$, with
$\omega(-n)=(-1)^\epsilon\omega(n)$,
\[
 \widehat\omega(m)=q^{-1/2}\sum_{n\bmod q}\omega(n)e^{2\pi imn/q},\qquad
 L(s,\omega)=\sum_{n\geq1}\omega(n)n^{-s},
\]
and we suppose
\begin{equation}\label{eq:periodic-hypotheses}
 \omega(0)=\widehat\omega(0)=0,\qquad
 \omega(1)\ne0,\quad\widehat\omega(1)\ne0 .
\end{equation}
For odd $\omega$ the first two equations hold by themselves. Put
$E_\omega\psi(t)=e^{t/2}\sum_{n\geq1}\omega(n)\psi(ne^t)$ on raw functions
of parity $\epsilon$, and let $Q_{\omega,\Lambda}$ be the orthogonal
projection onto $E_\omega\operatorname{Ran}\Pi_\Lambda$, where $\Pi_\Lambda$
selects, as before, the parity $\epsilon$ among the indices
$n\leq\lfloor4\Lambda^2/q\rfloor$ for time $\Lambda$ and frequency
$R=\Lambda/q$. The nontrivial zeros of $L(\cdot,\omega)$ are the zeros of
\[
 \xi(s,\omega)=(q/\pi)^{s/2}\Gamma\bigl((s+\epsilon)/2\bigr)L(s,\omega).
\]
Nonprincipal primitive characters are the case of Theorem~\ref{thm:main-dirichlet}. In
general $L(s,\omega)$ is a combination of $L$-functions of different characters, with
no Euler product and no Riemann hypothesis: the function
of \citet{davenportheilbronn1936} is the case
\begin{equation}\label{eq:davenport-heilbronn}
 q=5,\quad(\omega(1),\ldots,\omega(4))=(1,\theta,-\theta,-1),\quad
 \theta=\frac{\sqrt{10-2\sqrt5}-2}{\sqrt5-1},\quad
 \widehat\omega=i\,\omega ,
\end{equation}
which has infinitely many zeros off the line, among them zeros with
$\Re s>1$.

\begin{theorem}\label{thm:periodic}
Under \eqref{eq:periodic-hypotheses} the assertions of
Theorem~\ref{thm:main-dirichlet} on \eqref{eq:main-sector-limit} and on the defect
measures hold for $E_\omega$ and $Q_{\omega,\Lambda}$: the measures converge,
against every Schwartz test and with a common polynomial bound for the
local masses, to $\sum_\rho m_\rho\mu_{\alpha_\rho,\gamma_\rho}$, where
$\rho=\frac12+\alpha_\rho+i\gamma_\rho$ runs over all zeros of
$\xi(\cdot,\omega)$.
\end{theorem}
\begin{proof}
We go through Sections~\ref{sec:cutoff-estimates}
to~\ref{sec:trace-transfer} and name each point where a property of a
primitive character was used.

\emph{Functional equation and zeros.} Expansion on residue classes and
Poisson summation, as in Lemma~\ref{lem:theta-identities}, give
\[
 E_\omega\psi(x)=E_{\widehat\omega}\widehat\psi\bigl((qx)^{-1}\bigr),
 \qquad E_\omega=J_qE_{\widehat\omega}\mathcal F,\qquad
 E_\omega\mathcal F=(-1)^\epsilon J_qE_{\widehat\omega};
\]
the terms $n=0$ and $m=0$ of the Poisson formula vanish by
\eqref{eq:periodic-hypotheses}. So the theta images of band functions
vanish for $t<-L$, those of time-supported functions for $t>L$, and
$\xi(s,\omega)$ is entire and equal, up to a constant of modulus one, to
$\xi(1-s,\widehat\omega)$. Since $\omega(1)\widehat\omega(1)\ne0$, there is
$\sigma_0\geq2$ such that $|L(s,\omega)|\geq|\omega(1)|/2$ and
$|L(s,\widehat\omega)|\geq|\widehat\omega(1)|/2$ for $\Re s\geq\sigma_0$.
The nontrivial zeros lie in $1-\sigma_0<\Re s<\sigma_0$, and Jensen's
formula on discs about $\sigma_0+iT$ bounds their number with
$|\gamma-T|\leq1$ by $C_\omega\log(2+|T|)$. The convexity bound
$|L(1/2+i\tau,\omega)|\leq C_\omega(2+|\tau|)^{5/16}$ holds as before.

\emph{Theta control.} The proof of Proposition~\ref{prop:theta-control},
with $\sigma_0$ for $2$, $|\omega(1)|/2$ for $\zeta(4)/\zeta(2)$ and
$\kappa=2\sigma_0-1$ in Theorem~\ref{thm:leakage}, gives
$\|(1-P_\Lambda)W\psi\|\leq C_\omega\|E_\omega\psi\|$.

\emph{Zero jets.} Let $s_0$ be a zero of $\xi(\cdot,\omega)$ of multiplicity
$m$, with any real part $\beta$, and $0\leq j<m$. For a raw function $\psi$
with support in $[0,\Lambda]$ the window integral is
\begin{align*}
 \int_{-L}^LE_\omega\psi(t)e^{(s_0-1/2)t}(t+L)^jdt
   &=\int_0^\infty\psi(u)H(u)du,\\
 H(u)&=u^{s_0-1}\sum_{n<\Lambda u}\omega(n)n^{-s_0}
                        \bigl(\log(\Lambda u/n)\bigr)^j ,
\end{align*}
and $H(u)=0$ for $u<\Lambda^{-1}$. Since $\omega$ has mean zero, repeated
partial summation gives, for every $s$,
$\sum_{n\leq x}\omega(n)n^{-s}=L(s,\omega)+x^{-s}e(x,s)$ with $e$ bounded on
$x\geq1$ and analytic in $s$, uniformly for $s$ in compact sets. Since
$(\partial_s+\log x)(x^{-s}e)=x^{-s}\partial_se$ and
$(\partial_s+\log x)n^{-s}=\log(x/n)\,n^{-s}$, applying
$(\partial_s+\log x)^j$ gives
\[
 \sum_{n\leq x}\omega(n)n^{-s}(\log(x/n))^j
   =(\partial_s+\log x)^jL(s,\omega)+x^{-s}\partial_s^je(x,s).
\]
At $s_0$ the first term vanishes, so $|H(u)|\leq C\Lambda^{-\beta}u^{-1}$.
For a Schwartz function $w$ in the range of $B_R$,
$\int_0^\infty wH\,du=\int_{t>-L}E_\omega w(t)e^{(s_0-1/2)t}(t+L)^jdt$;
$E_\omega w$ vanishes for $t<-L$ and decreases rapidly at $+\infty$, and its
transform in $s$ is the entire function
$\xi(s,\omega)\cdot(q/\pi)^{-s/2}\mathcal Mw(s)/\Gamma((s+\epsilon)/2)$,
whose second factor is entire because the poles of $\mathcal Mw$ are simple
and lie at $-\epsilon,-\epsilon-2,\ldots$. Hence $\int wH=0$, and this holds
on the whole range of $B_R$, since $H\in L^2$. For selected $\psi$ the window
integral is therefore $-\int_{u>\Lambda}W\psi\,H\,du$, at most
$C\Lambda^{-\beta-1/2}\|(1-P_\Lambda)W\psi\|\leq
C'\Lambda^{-\beta-1/2}\|E_\omega\psi\|$. The rest of the proof of
Theorem~\ref{thm:allzero-lower} is unchanged.

\emph{Capture and closure.} Lemma~\ref{lem:local-prolate-interior} uses only
the convexity bound. In Lemma~\ref{lem:local-halfline-closure} the family
$L(s,\omega)\mathcal M\phi(s)$, $\phi\in C_c^\infty((0,1))$, has in
$\Re s>1/2$ exactly the common zeros of $\xi(\cdot,\omega)$; it continues
analytically across the line; and there is no common delay because
$\omega(1)\ne0$. The dual family has $\widehat\omega$ for $\bar\chi$, and
$\widehat\omega(1)\ne0$. In Theorem~\ref{thm:rational-local-limit} the
reciprocal of $L(1/2+i\tau,\omega)$ has only real poles, and the reflected
multiplier has the reciprocal of $L(1/2+i\tau,\widehat\omega)$.

\emph{Moving windows.} In Lemma~\ref{lem:rectangle-parametrix} take a
rectangle of half height $\sigma_0$ for $3/4$ and discs about
$\sigma_0+iT$ with fixed radii depending on $\sigma_0$; the centre value is
bounded below by $|\omega(1)|/2$, and for large $|T|$ the discs contain no
trivial zero. The zeros in the strip $|\Im z|<\sigma_0-1/2$ are inside, at
distance at least $1/2$ from the horizontal sides. The rest, and
Theorem~\ref{thm:unconditional-frequency-tightness}, are unchanged.

\emph{Trace.} Section~\ref{sec:trace-transfer} uses the convexity bound,
bounded partial sums, and the theta control.
\end{proof}

Theorem~\ref{thm:operator-form} and Corollary~\ref{cor:absorption} hold under the same hypotheses, with the same proofs.

\begin{corollary}\label{cor:davenport-heilbronn}
Let $\omega$ be as in \eqref{eq:periodic-hypotheses}. The following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item The limit of $2\log\Lambda\,h(0)-\Tr(Q_{\omega,\Lambda}V(h))$ is
$\sum_\rho m_\rho H(\rho-\frac12)$ for every $h\in C_c^\infty(\R)$.
\item All nontrivial zeros of $L(\cdot,\omega)$ are on the critical line.
\item $L(s,\omega)=P(s)L(s,\chi)$ with a primitive character $\chi$ and a Dirichlet polynomial
$P$, and all zeros of $P$ are on the critical line, except for simple zeros at $0$ and $1$ if
$\chi=1$.
\end{enumerate}
For the function \eqref{eq:davenport-heilbronn} of Davenport and Heilbronn they do not hold: the
limit exists for every $h$ and differs from the sum for some $h$.
\end{corollary}
\begin{proof}
(i) and (ii). By Theorem~\ref{thm:periodic} the limit is $\mathfrak B(h)=\int H(i\tau)d\mathfrak b(\tau)$, with
the sum $\mathfrak b$ of the harmonic measures, and it is the stated sum when all zeros are on the line. Conversely,
suppose that the two are equal for every $h$. Fix $h$ and put $h_t(r)=h(r-t)$, so that $H_t(z)=e^{zt}H(z)$.
Then $\mathfrak B(h_t)$ is bounded in $t\in\R$ by $\int|H(i\tau)|d\mathfrak b(\tau)$,
while the other side is $\sum_\rho m_\rho H(\rho-\frac12)e^{(\rho-1/2)t}$. For $\Re s$ large the Laplace transform of the
latter over $t>0$ is $\sum_\rho m_\rho H(\rho-\frac12)(s-\rho+\frac12)^{-1}$,
which is meromorphic, with residue $m_\rho H(\rho-\frac12)$ at
$\rho-\frac12$. The Laplace transform of a bounded function is analytic in
$\Re s>0$. So $H(\rho-\frac12)=0$ for every zero with $\Re\rho>\frac12$ and every $h$, which is
impossible; there is no such zero. The same argument on $t<0$ excludes
$\Re\rho<\frac12$.

(ii) and (iii). Write $L(s,\omega)=\sum_\psi P_\psi(s)L(s,\psi)$ with primitive characters $\psi$ and
Dirichlet polynomials $P_\psi$, in the unique way of \citet[Theorem PDCB, p.~335; equation~(2), p.~337]{saiasweingartner2009}.
If at least two of the $P_\psi$ are not zero, $L(s,\omega)$ has zeros in $\Re s>\frac12$ \citep[Theorem, pp.~335--336]{saiasweingartner2009};
they are zeros of $\xi(\cdot,\omega)$, and (ii) does not hold. If only $P=P_\chi$ is not zero, $\chi$ has the parity
$\epsilon$ and, with the conductor $m$ of $\chi$,
\[
 \xi(s,\omega)=(q/m)^{s/2}P(s)\cdot(m/\pi)^{s/2}\Gamma\bigl((s+\epsilon)/2\bigr)L(s,\chi).
\]
For $\chi\ne1$ the second factor is entire, and its zeros are the nontrivial zeros of $L(s,\chi)$. For $\chi=1$ it
is the completed zeta function, with simple poles at $0$ and $1$ and no others, and $P$ vanishes at these two
points because $\xi(\cdot,\omega)$ is entire. By Alp\"oge's theorem the zeros of the second factor are on the line. So (ii) is the
condition on the zeros of $P$ in (iii).
\end{proof}
The Euler product enters neither the limit of the defect nor its equality with Weil's distribution: in (iii), for $\chi\ne1$, the polynomial may
be $1\pm p^{1/2-s}$, for instance. If $\omega$ is an imprimitive character induced by a primitive $\chi\ne1$ modulo $m$, with $q/m$ squarefree and prime to $m$, the zeros of
$\prod_{p\mid q/m}(1-\chi(p)p^{-s})$, on $\Re s=0$, enter the limit with harmonic measures of half-width $\frac12$.

The implication from (i) to (ii) uses (i) only for the translates of one $h$ with $H(\rho-\frac12)\ne0$ at every zero off the
line; after a dilation, every $h\ne0$ has this property. The same argument proves the historical converse discussed after the proof of
Corollary~\ref{cor:main-adelic} directly, from the translates of one test in each sector.

\begin{remark}\label{rem:relaxed}
The hypotheses \eqref{eq:periodic-hypotheses} can be relaxed. If $\omega$ is even and
$\widehat\omega(0)$ or $\omega(0)$ is not zero, put
\[
 E_\omega\psi(t)=e^{t/2}\sum_{n\geq1}\omega(n)\psi(ne^t)
                    -q^{-1/2}\widehat\omega(0)\,I\psi\,e^{-t/2};
\]
the Poisson formula is again $E_\omega\psi(x)=E_{\widehat\omega}\widehat\psi((qx)^{-1})$, because
$I\widehat\psi=\psi(0)/2$, and the constraint $I\psi=0$ is imposed when $\widehat\omega(0)\ne0$, the constraint $\psi(0)=0$ when
$\omega(0)\ne0$, as in the principal sector. If the first index at which $\omega$, or
$\widehat\omega$, is not zero is larger than one, the raw window, or the raw band, is enlarged by
that factor.
\end{remark}

\section{Numerical illustrations}
\label{sec:numerics}
We distinguish the Fourier numerator of the whole theta projection from that
of the positive window defect \eqref{eq:intro-defect-measure}. Both use the
Gram matrix of the full theta functions. The tables are floating-point
approximations. The direct calculations and the finite zero lists have
different truncation errors.

The limit in Theorem~\ref{thm:main-dirichlet} is approached slowly, because a
window of length $2\log\Lambda$ separates ordinates only at the scale
$1/\log\Lambda$. There is a natural finite comparison. Let $P_\Lambda^{\rm zero}$
be the orthogonal projection of $L^2(-L,L)$, $L=\log\Lambda$, onto the span of
$e^{-i\gamma t}$ for the ordinates $\gamma$ of the zeros with
$|\gamma|\le2\pi\Lambda^2/q$. Near this height the density
$\frac1{2\pi}\log\frac{q|\gamma|}{2\pi}$ of the zeros reaches the density $L/\pi$
of the window. This density comparison specifies the numerical truncation. The theorem says in
particular that the image is asymptotically orthogonal to each fixed part of this
packet. The table gives
\[
 \mathrm{Def}=2\log\Lambda\,h(0)-\Tr(Q_{\chi,\Lambda}V(h)),\qquad
 \mathrm{Zer}=\Tr(P_\Lambda^{\rm zero}V(h)),\qquad
 h(t)=e^{-t^2/(2\sigma^2)},
\]
the first computed from the prolate functions, the theta map and the Gram matrix
alone, the second from the zeros alone. The last line of each block estimates the limiting theta defect
$\sum_\gamma m_\gamma\widehat h(\gamma)$. To justify the Gaussian
time test in the uncompressed trace, factor $h=g*g^*$ with $g$ Gaussian.
Its Fourier transform decreases rapidly and
$F(v)=v^{-1/2}g(\log v)$ and $F'$ vanish faster than every power at
both ends. Thus
$|F(s)|+\int_s^\infty|F'(v)|dv$ belongs to $L^2(ds)$, and the
commutator and raw-kernel estimates in Lemma~\ref{lem:smoothed-tail}
hold unchanged. The omitted smoothed column has Hilbert--Schmidt norm
$O(\Lambda^{-1})$; its trace cross term is
$O(\sqrt L/\Lambda)$ by $\|V(g)S_L\|_2=\sqrt{2L}\|g\|_2$.
The same argument works for a modulated Gaussian.

For a bounded continuous nonnegative multiplier, every fixed finite
critical packet contributes its partial zero sum by
Theorem~\ref{thm:finite-packet}. Including its $m_\gamma$ polynomial
jets counts multiplicity. If a growing packet eventually contains
every such fixed packet, positivity of the multiplier bounds its
lower limiting trace by the full zero sum. The displayed finite
comparison uses bare exponentials, which count each distinct ordinate
once even if it is repeated. No upper bound for the Fourier leakage
of its escaping ordinates follows from the fixed-packet theorem.
\begin{center}
\small
\begin{tabular}{llrrrrr}
\toprule
character & $\Lambda$ & & $\sigma=0.25$ & $0.2$ & $0.15$ & $0.1$\\
\midrule
trivial & 3 & Def & 0.0391 & 0.0581 & 0.1241 & 0.3003\\
        &   & Zer & 0.0367 & 0.0557 & 0.1217 & 0.2978\\
        & 4 & Def & 0.0387 & 0.0572 & 0.1236 & 0.3007\\
        &   & Zer & 0.0354 & 0.0539 & 0.1202 & 0.2973\\
        & 5 & Def & 0.0342 & 0.0523 & 0.1186 & 0.2967\\
        &   & Zer & 0.0319 & 0.0499 & 0.1162 & 0.2944\\
        & $\infty$ & & 0.0024 & 0.0186 & 0.0853 & 0.2693\\
\midrule
$(\frac{-4}{\cdot})$ & 4 & Def & 0.5528 & 0.7223 & 0.9549 & 1.3014\\
        &   & Zer & 0.5320 & 0.7020 & 0.9344 & 1.2425\\
        & 6 & Def & 0.5364 & 0.7143 & 0.9548 & 1.3108\\
        &   & Zer & 0.5276 & 0.7053 & 0.9458 & 1.3017\\
        & 8 & Def & 0.5333 & 0.7103 & 0.9509 & 1.3112\\
        &   & Zer & 0.5251 & 0.7021 & 0.9429 & 1.3035\\
        & 10 & Def & 0.5194 & 0.7002 & 0.9454 & 1.3086\\
        &   & Zer & 0.5150 & 0.6958 & 0.9409 & 1.3039\\
        & $\infty$ & & 0.4577 & 0.6490 & 0.9050 & 1.2788\\
\bottomrule
\end{tabular}
\end{center}
The computation is in floating point, with the images cut at $-L-4$ (the omitted
part carries about one percent of the norm of a transition vector); it is an
illustration, not part of the proof. At these cutoffs the distance of both values
from the displayed zero sum reflects both the finite window and the
finite list. For example the second block at $\Lambda=4$ uses zeros
only up to $8\pi$.

\paragraph{Zeros off the line.}
For the function \eqref{eq:davenport-heilbronn} of Davenport and Heilbronn the
first zeros off the line are $\rho_0=0.808517\ldots+85.699348\ldots i$ and
$1-\bar\rho_0$. Write $\gamma_0$ for their ordinate. The table compares
\[
  \mathrm{Full}=\int e^{-(\tau-\gamma_0)^2/(2w^2)}
 \left(2L-\sum_j|\widehat z_j(\tau)|^2\right)\frac{d\tau}{2\pi}
\]
with the integral of the same Gaussian against the Fourier-diagonal density of
three projections of $L^2(-L,L)$: onto the span of the functions
$e^{\bar zt}$, $z=\rho-\frac12$, for all nontrivial zeros with $|\Im\rho|\leq2\pi\Lambda^2/5$
(``packet''); onto the span obtained by replacing that pair by two critical-line
exponentials at $\gamma_0\pm0.004$ (nearby); and without the pair (``none''). The zeros were found by Newton's
method: for $\Lambda=28$ there are $832$ on the line and $28$ pairs off it with $0<\Im\rho\leq985.2$, $888$ in all, in agreement with
the main term $888.3$ of their number; this is a consistency check, not a proof that no zero was missed. The last column truncates the limiting measure to the computed zeros, with the
harmonic measure of $\rho_0$, of half-width $0.3085$.
\begin{center}
\small
\begin{tabular}{rrrrrrr}
\toprule
$\Lambda$ & $w$ & Full & packet & nearby & none & zero sum\\
\midrule
11 & $0.4$ & 0.7395 & 0.7392 & 0.7486 & 0.0616 & 1.1864\\
 & $0.8$ & 1.3638 & 1.3621 & 1.3846 & 0.2088 & 1.5647\\
 & $1.6$ & 2.5936 & 2.5879 & 2.6164 & 1.0456 & 2.6108\\
14 & $0.4$ & 0.8009 & 0.8007 & 0.8150 & 0.0578 & 1.1865\\
 & $0.8$ & 1.4203 & 1.4193 & 1.4497 & 0.1999 & 1.5648\\
 & $1.6$ & 2.6130 & 2.6104 & 2.6427 & 1.0390 & 2.6110\\
20 & $0.4$ & 0.8815 & 0.8814 & 0.9066 & 0.0539 & 1.1865\\
 & $0.8$ & 1.4838 & 1.4833 & 1.5296 & 0.1859 & 1.5648\\
 & $1.6$ & 2.6480 & 2.6469 & 2.6921 & 1.0251 & 2.6110\\
28 & $0.4$ & 0.9413 & 0.9412 & 0.9807 & 0.0455 & 1.1865\\
 & $0.8$ & 1.5070 & 1.5068 & 1.5664 & 0.1678 & 1.5648\\
 & $1.6$ & 2.6479 & 2.6475 & 2.6988 & 1.0072 & 2.6111\\
\bottomrule
\end{tabular}
\end{center}
Here $z_j$ are orthonormal on the entire log line. The numerator used
for the positive defect replaces $\widehat z_j$ by
$\widehat{S_Lz_j}$, a sinc convolution. At a critical zero the full
numerator vanishes by Mellin multiplication; clipping the integral to
$[-L,L]$ removes that exact identity. For $\Lambda=11$, quadrature
from the raw theta sum, split at the discontinuities $u=11/n$, gives
\[
\begin{array}{c|ccc}
w&0.4&0.8&1.6\\\hline
\text{full numerator}&0.73945339&1.36381230&2.59359301\\
\text{window numerator}&0.73938756&1.36383999&2.59397389
\end{array}
\]
with the same full Gram matrix. Simultaneously increasing the Gram
height, refining the frequency mesh and increasing the window quadrature
order changes the second row by less than $9\cdot10^{-7}$.
A literal double zero contributes $e^{-i\gamma_0t}$ and
$t e^{-i\gamma_0t}$. The nearby comparison in the table uses two
distinct columns, a finite divided-difference proxy for these jets.
The packet with the zeros off the line agrees with Full to $0.006$ at $\Lambda=11$ and
to $0.0004$ at $\Lambda=28$; with the nearby pair on the line the difference is up to $0.06$,
and it does not decrease. The computation is in the frequency
variable: the theta images are the products of $L(\frac12+i\tau,\omega)$ with the Mellin transforms of the
prolate functions, computed from their Legendre expansions, and the Gram matrix is an
integral over $\tau$; for the characters of the first table the same program
reproduces the values of $\mathrm{Def}$ there to one unit of the last digit. For the odd sequence modulo
$7$ with $\omega(1),\omega(2),\omega(3)=1,\,0.5+0.3i,\,-0.7$, whose zeros have no
symmetry, the $200$ computed zeros with $|\Im\rho|\leq151.7$ are off the line, $68$ to the right and
$132$ to the left; at $\Lambda=13$ the packet of these zeros agrees with the full-numerator trace, for
$w=0.4$ and centres $-30,-10,5,20,35$, to within $0.002$, while the same ordinates on the line
differ from it by up to $0.09$. For the imprimitive character modulo $6$ induced by the one modulo $3$,
$L(s,\omega)=(1+2^{-s})L(s,\chi_{-3})$, the zeros off the line are exactly $i\pi(2k+1)/\log2$. The program of the first table gives at $\Lambda=9$, for the
Gaussians of width $w=0.4$, $0.8$, $1.6$ about the first positive ordinate, $4.532$, $\mathrm{Full}=0.4427$, $0.6721$, $0.9687$; the packet gives $0.4416$, $0.6698$, $0.9641$,
the same ordinates on the line $0.5700$, $0.8010$, $1.0496$, and the limit is $0.4679$, $0.6597$, $0.9104$.

The three limiting values in this example use the entire periodic string
of Euler zeros. Put $A=2\pi/\log2$ and center at $A/2$. Poisson summation
for the Gaussian against the periodized kernel $P_{1/2}$ gives their
contribution at width $w$ as
\[
 \frac{w\sqrt{2\pi}}{A}\!
 \left(1+2\sum_{n\ge1}
       \exp\{-\tfrac12 w^2 n^2\log^2 2-\tfrac12 n\log2\}\right).
\]
The remaining terms are the Gaussian sum at the ordinates of
$L(s,\chi_{-3})$. Direct time-panel quadrature of the full theta trace
at two lower log cutoffs, $-L-2.5$ and $-L-3.25$, changes the three
values labelled Full by less than $2.1\cdot10^{-5}$.

\paragraph{Absorption.}
For the zeta function, with the even $\psi_n$, $n\leq4\Lambda^2$, and the two constraints, the theta images were summed from their definition
and orthonormalized. A separate full Mellin Gram and clipped plane-wave numerator reproduce the off-zero entries within $6\cdot10^{-4}$ and the small projection values at zeros within $9\cdot10^{-5}$ in absolute value. The table gives $\|Q_{1,\Lambda}e_{\tau,L}\|^2$ at zeros ($\gamma_1=14.135$, $\gamma_5=32.935$, $\gamma_{10}=49.774$) and elsewhere; $17.58$, $31.68$ and $48.89$ are
the midpoints of $(\gamma_1,\gamma_2)$, $(\gamma_4,\gamma_5)$ and $(\gamma_9,\gamma_{10})$, whose spacings are $6.89$, $2.51$ and $1.77$, while the first null of the limiting simple line is at detuning $\pi/L$. The selected raw dimension precedes imposition of the two constraints.
\begin{center}
\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrrrrrrrrrr}
\toprule
$\Lambda$ & raw rank & $\pi/L$ & $\gamma_1$ & $\gamma_5$ & $\gamma_{10}$ & $0$ & $5$ & $10$ & $17.58$ & $31.68$ & $48.89$\\
\midrule
$3$ & $19$ & $2.86$ & $1.38\cdot10^{-3}$ & $1.88\cdot10^{-3}$ & $3.75\cdot10^{-3}$ & $0.980$ & $0.980$ & $0.938$ & $0.932$ & $0.080$ & $0.008$\\
$4$ & $33$ & $2.27$ & $4.26\cdot10^{-4}$ & $4.64\cdot10^{-4}$ & $5.42\cdot10^{-4}$ & $0.989$ & $0.989$ & $0.975$ & $0.891$ & $0.248$ & $0.044$\\
$6$ & $73$ & $1.75$ & $1.01\cdot10^{-4}$ & $1.02\cdot10^{-4}$ & $1.05\cdot10^{-4}$ & $0.995$ & $0.992$ & $0.976$ & $0.989$ & $0.644$ & $0.157$\\
$8$ & $129$ & $1.51$ & $4.14\cdot10^{-5}$ & $4.16\cdot10^{-5}$ & $4.19\cdot10^{-5}$ & $0.994$ & $0.994$ & $0.985$ & $0.973$ & $0.885$ & $0.315$\\
\bottomrule
\end{tabular}
\end{center}
The shape of a line: the next table gives $1-\|Q_{1,\Lambda}e_{\tau,L}\|^2$ for $\Lambda=8$ and $\tau=\gamma+x/L$, with the limit $(\sin x/x)^2$ and with the squared norm of the projection of $e_{\tau,L}$ onto the span of the
window plane waves of the first $79$ zeros and their conjugates, which is a finite comparator at this aperture. Theorem~\ref{thm:operator-form}
places its quantifiers on a fixed compact frequency interval.
\begin{center}
\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrrrrrr}
\toprule
 & $x=0.5$ & $1$ & $\pi/2$ & $2$ & $2.5$ & $\pi$ & $-\pi$\\
\midrule
$\gamma_1$ & $0.9207$ & $0.7130$ & $0.4157$ & $0.2209$ & $0.0740$ & $0.0153$ & $0.0095$\\
finite packet & $0.9205$ & $0.7122$ & $0.4142$ & $0.2191$ & $0.0723$ & $0.0141$ & $0.0083$\\
$\gamma_4$ & $0.9241$ & $0.7198$ & $0.4197$ & $0.2280$ & $0.1178$ & $0.2074$ & $0.0390$\\
finite packet & $0.9240$ & $0.7191$ & $0.4184$ & $0.2263$ & $0.1159$ & $0.2055$ & $0.0377$\\
$(\sin x/x)^2$ & $0.9194$ & $0.7081$ & $0.4053$ & $0.2067$ & $0.0573$ & $0$ & $0$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Leakage.}
The largest value of the quotient of the two sides of \eqref{eq:leakage}, for the selection of
Lemma~\ref{lem:raw-estimates}, is the largest eigenvalue of a matrix of the size of the selected space:
\begin{center}
\small
\begin{tabular}{lrrrrrr}
\toprule
 & $c=4$ & $8$ & $16$ & $32$ & $64$ & $128$\\
\midrule
even, $\kappa=1$ & 3.14 & 2.81 & 2.57 & 2.38 & 2.23 & 2.12\\
even, $\kappa=2$ & 4.64 & 4.03 & 3.59 & 3.26 & 3.00 & 2.79\\
even, $\kappa=3.8$ & 9.43 & 7.92 & 6.81 & 5.98 & 5.34 & 4.85\\
even, $\kappa=6$ & 22.72 & 18.86 & 15.81 & 13.49 & 11.74 & 10.40\\
odd, $\kappa=1$ & 0.68 & 0.71 & 0.74 & 0.76 & 0.77 & 0.79\\
odd, $\kappa=2$ & 0.98 & 1.01 & 1.02 & 1.03 & 1.03 & 1.04\\
odd, $\kappa=3.8$ & 1.88 & 1.90 & 1.89 & 1.86 & 1.82 & 1.79\\
odd, $\kappa=6$ & 4.10 & 4.26 & 4.22 & 4.09 & 3.94 & 3.80\\
\bottomrule
\end{tabular}
\end{center}

\section{What the theorem does not contain}
The trace theorem fixes the character. Proposition~\ref{prop:movingzero}
also gives a uniform estimate for a moving critical zero with
$4q(2+|\gamma|)\le\Lambda^2$. All heights at
$q\le\Lambda^{2-\kappa}$, specified moving sets of primes and confluent critical packets
are treated in a longer study of ours, which will be posted on Hexagon with our other
studies of Connes's programme; its signed estimates for nonprincipal characters and its
averaged estimates for general prime masks have different scopes, and an averaged
principal estimate alone does not yield an unrestricted principal trace. At high frequency the
individual vector can be absorbed even away from zeros. The
fixed-frequency converse therefore carries no unrestricted moving
analogue. Theorem~\ref{thm:operator-form} concerns the defect in a fixed
frequency window; the ground state of the localized Weil form, its simplicity and its
approximation by prolate functions are questions about a whole form, and nothing here
gives a bound for them. Finally the positivity of the harmonic zero
measure permits repeated zeros; simplicity is a separate question. The corresponding
theorems over every number field, and for the $L$-functions of $\mathrm{GL}_n$, are in \citet{cutofffields2026}.

\section*{Note on method}
\emph{The original theorems.} The original theorems and proofs were found and written by GPT-6 Astra (OpenAI, ChatGPT Pro
mode) in November 2026, in a run on Connes's cutoff formula after the proof of the Riemann
hypothesis. Separate instances of the same model made targeted proof checks of every
step of the chain and re-proved parts of it from the statements; their attempts at a
complete independent proof stopped at the local upper bound and the uniform mass
estimate.

\emph{Checks of the first form.} An earlier conditional form of the Gram, leakage and trace-comparison
arguments was checked by Claude Fable~5.2 (Anthropic) at effort max, and the local upper
bound, the uniform mass bound and the assembly by Claude Opus~5.5 (Anthropic) at effort
high.

\emph{The paper and its first version.} Claude Opus~5.5 at effort max then cut the present paper out of the
run's longer text, read every proof, and wrote the first part of Section~\ref{sec:numerics} and its
programs from the definitions of Section~\ref{sec:introduction}. The run's proof used an estimate of the
inverse Gram matrix by M\"obius sums and the classical zero-free region.
The first version retained that route in Remark~\ref{rem:moebius} without
its operator proof; the present version supplies the proof in
Proposition~\ref{prop:gram-control}.

\emph{Independent readings, and what they added.} A second instance of
Claude Opus~5.5 at effort max, asked for an independent reading, read every proof, recomputed the numerical
comparison by another method, found Theorem~\ref{thm:leakage} and Proposition~\ref{prop:theta-control},
which replace that estimate, and wrote Section~\ref{sec:periodic} and the computation with zeros off the
line. The first instance then read the whole again and recomputed the rows $\kappa=2$ and $\kappa=6$ of the table of leakage
quotients in fifty to seventy digits by a program of its own; a third instance read Theorem~\ref{thm:leakage} and
Proposition~\ref{prop:theta-control} without having seen the other readings and tested the inequality by
another program. The first instance added part (iii) of Corollary~\ref{cor:davenport-heilbronn} and
Remark~\ref{rem:mass-necessary}, the latter from another run of GPT-6 Astra (ChatGPT Pro mode), and it found Theorem~\ref{thm:operator-form} and
Corollary~\ref{cor:absorption}; Corollary~\ref{cor:eigenvalues} is by the second instance. A fourth instance read these three and their proofs without the other readings.

\emph{Referees.} Two readers in a run of GPT-6 Astra (OpenAI,
ChatGPT Pro mode) refereed this text on 1 December; they found no mathematical error, and their three requests on it (Remark~\ref{rem:moebius},
the bound on the coefficients of a polynomial in the proof of Theorem~\ref{thm:leakage}, and the zero count in Section~\ref{sec:numerics})
are taken in.

\emph{Version 2.} For version 2 on 2 December 2026, separate instances of GPT-6 Astra
(OpenAI), ChatGPT Pro mode, reopened the
original arithmetic Gram proof, its analytic inputs, the replacement leakage
and theta-control proofs, and the original rational proof chain. The complete
arithmetic argument in Proposition~\ref{prop:gram-control} and the weighted-Mellin
proof of Corollary~\ref{cor:gram-subpolynomial} each received a targeted check
by an instance which did not write that proof. The fixed-character analytic
input of the latter is classical, and its primary source was reopened.
The revision also states the rational Weil formula in its unconditional form,
corrects the uses of the critical-line theorem and the published
Saias--Weingartner locators, and records the exact arithmetic dependence of
the original route. The inherited numerical tables were retained and were
not recomputed in this revision. These checks are targeted proof checks;
no new human review, complete independent re-proof, or formal verification
of the cutoff arguments is claimed.

\emph{Version 3.} Version 3 was written on 3 December 2026 by GPT-6 Astra (OpenAI),
ChatGPT Pro mode. It proves the area, derivatives and central asymptotic
of the observed lines, a uniform estimate for moving jets, the
finite prolate comparison and the two principal endpoint profiles and their sharp polar trace coefficient, and
identifies the two numerical Fourier numerators. On 5 December 2026 Claude Fable~5.2 (Anthropic) at effort max rewrote the abstract,
the opening of Section~\ref{sec:introduction} and this note, and Claude Opus~5.5 (Anthropic) at effort max checked the new sentences
against the statements; no statement or proof was changed. Before posting, Claude Opus~5.5 (Anthropic) at effort max read the review of version~2, its referee report, the change note and the whole difference from version~2, with the proofs of the new statements through their stated steps. No human has checked the paper.

\emph{Records.} Numerical records
are in the \href{\workbenchurl}{workbench}, indexed by the
\href{\recordurl}{permanent records}.
To the extent that any rights exist in this text, they are dedicated to the
public domain under CC0~1.0.

\end{document}